\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.4in,textheight=8.6in,left=0.8in,marginparsep=0.2in,marginparwidth=1.3in]{geometry}
\usepackage{xcolor,microtype,caption,booktabs,tabularx,needspace,enumitem,tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={On the planes of Cartan's cubics and the missing seven},pdfauthor={Robert R. MacGregor}}
 \newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\numberwithin{equation}{section}
\usepackage{leannote}
\leannotekind{route}{Formalized, different route.}
\leannotekind{stronger}{Formalized, stronger.}
\leannotekind{part}{Formalized in part.}
\leannotekind{details}{Formalized, details in Lean.}
\newcommand*\leanrepourl{}
\newcommand*\leancommit{}
\makeatletter
\newcommand\leanref[3]{\ifx\leanrepourl\@empty\leandecl{#3}\else
  \href{\leanrepourl/blob/\leancommit/#1\#L#2}{\leandecl{#3}}\fi}
\makeatother
\usepackage[titles]{tocloft}

\newcommand{\leanrepo}{\href{https://github.com/macgregor-sudo/cartan-cubic-planes}{\nolinkurl{github.com/macgregor-sudo/cartan-cubic-planes}}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\KK}{\mathbb{K}}                 \newcommand{\FF}{\mathbb{F}}
\newcommand{\Herm}[1]{H_3(#1)}               \newcommand{\Hz}[1]{H_3^0(#1)}               \newcommand{\Alb}{H_3(\OO)}                  \newcommand{\Ffour}{F_4}
\newcommand{\jp}{\circ}                      \newcommand{\ip}[2]{\langle #1,#2\rangle}    \newcommand{\norm}[1]{\lvert #1\rvert}       \newcommand{\Dc}{D}                          \newcommand{\Mc}{M}                          \newcommand{\sh}{s}                          

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}          \newcommand{\re}{\operatorname{Re}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\card}[1]{\lvert #1\rvert}
\providecommand{\PG}{\mathrm{PG}}

\providecommand{\SU}{\mathrm{SU}}

\providecommand{\Sp}{\mathrm{Sp}}

\newcommand{\su}{\mathfrak{su}}
\newcommand{\spl}{\mathfrak{sp}}
\newcommand{\ffour}{\mathfrak{f}_4}

\theoremstyle{plain}
\newtheorem{quotedbase}[theorem]{Theorem}
\newenvironment{quoted}[1][]{\def\PFqnote{#1}\ifx\PFqnote\empty\def\PFqnote{quoted}\else\def\PFqnote{#1; quoted}\fi
  \begin{quotedbase}[\PFqnote]}{\end{quotedbase}}
\newcommand{\jb}{\bullet}                                                                                \providecommand{\jb}{\bullet}                                                  \providecommand{\Fhat}{\mathsf F}                \providecommand{\Dg}{\operatorname{diag}}

\providecommand{\Der}{\operatorname{Der}}

\providecommand{\so}{\mathfrak{so}}

                                                                                     \providecommand{\Tc}{\mathrm{T}}                               
 \makeatletter
\providecommand{\introlabel}[2]{\phantomsection\protected@edef\@currentlabel{#1}\label{#2}}
\@ifundefined{theoremA}{\theoremstyle{plain}\newtheorem*{theoremA}{Theorem A}}{}
\makeatother
\makeatletter
\@ifundefined{theoremB}{\theoremstyle{plain}\newtheorem*{theoremB}{Theorem B}}{}
\makeatother
 \providecommand{\Vm}{V_{-1}}            \providecommand{\Vh}{V_{1/2}}            \usepackage[final]{proofnote-cover}
\newcommand{\coverhead}[1]{{\normalfont\bfseries\scshape #1}\par\vspace{-0.25\baselineskip}}
\usepackage{etoolbox}
\makeatletter
\newcommand{\PFdefshort}[2]{\csgdef{PFshort@#1}{#2}}
\PFdefshort{RongSu2019}{Rong and Su, ``Bootstrapping the $\mathcal N=1$ Wess--Zumino models''}
\PFdefshort{LiendoRong2021}{Liendo and Rong, ``Seeking SUSY fixed points''}
\PFdefshort{FeiGiombiKlebanovTarnopolsky2016}{Fei, Giombi, Klebanov and Tarnopolsky, ``Yukawa CFTs and emergent supersymmetry''}
\PFdefshort{ElduqueKochetov2010Weyl}{Elduque and Kochetov, ``Weyl groups of fine gradings''}
\PFdefshort{DraperMartinGonzalez2009}{Draper and Mart\'in Gonz\'alez, ``Gradings on the Albert algebra and on $\mathfrak f_4$''}
\PFdefshort{Alekseevskii1974}{Alekseevskii, ``Finite commutative Jordan subgroups''}
\PFdefshort{Griess1990}{Griess, ``A Moufang loop, the exceptional Jordan algebra, and a cubic form in 27 variables''}
\PFdefshort{Griess1991}{Griess, ``Elementary abelian $p$-subgroups''}
\PFdefshort{AnDietrichLitterick2023}{An, Dietrich and Litterick, ``Elementary abelian subgroups''}
\PFdefshort{ElduqueKochetov2010F4}{Elduque and Kochetov, ``Gradings on the exceptional Lie algebras $F_4$ and $G_2$ revisited''}
\PFdefshort{BoykinSitharamTiepWocjan2007}{Boykin, Sitharam, Tiep and Wocjan, ``Mutually unbiased bases and orthogonal decompositions''}
\PFdefshort{KostrikinTiep1994}{Kostrikin and Tiep, \emph{Orthogonal decompositions}}
\PFdefshort{CohnKumarMinton2013}{Cohn, Kumar and Minton, ``Optimal simplices and codes''}
\PFdefshort{MacGregor2026tight}{Earlier AI-generated work, ``On the local geometry of the tight 39-point code''}
\PFdefshort{BaezFindsIV}{Baez, \emph{This Week's Finds in Mathematical Physics}, Weeks 151 to 200}
\PFdefshort{Burichenko1991}{Burichenko, ``On a special loop, the Dickson form, and the lattice connected with $O_7(3)$''}
\PFdefshort{Elduque2011}{Elduque, ``The Albert algebra as a twisted group algebra''}
\PFdefshort{McCrimmon1969}{McCrimmon, ``The Freudenthal--Springer--Tits constructions of exceptional Jordan algebras''}
\PFdefshort{MacGregor2026four}{Later AI-generated work, ``At most four mutually unbiased bases in quaternionic dimension three''}
\PFdefshort{Baez2001}{Baez, ``The octonions''}
\PFdefshort{Cvitanovic2008}{Cvitanovi\'c, \emph{Group Theory}}

\PFdefshort{NTVBook2014}{Nadirashvili, Tkachev and Vl\u{a}du\c{t}, \emph{Nonlinear elliptic equations and nonassociative algebras}}
\PFdefshort{Fox2019Hessian}{Fox, ``Harmonic cubic homogeneous polynomials''}
\PFdefshort{JackOsborn1990}{Jack and Osborn, ``Analogs of the $c$-theorem''}
\PFdefshort{Jacobson1968}{Jacobson, \emph{Structure and representations of Jordan algebras}}
\PFdefshort{MoranPumplun2024}{Moran and Pumpl\"un, ``A generalization of the first Tits construction''}
\PFdefshort{JackOsbornSteudtner2023}{Jack, Osborn and Steudtner, ``Explorations in scalar fermion theories''}
\PFdefshort{Schafer1966}{Schafer, \emph{An introduction to nonassociative algebras}}

\PFdefshort{OsbornStergiou2018}{Osborn and Stergiou, ``Seeking fixed points in multiple coupling scalar theories''}
\PFdefshort{Cartan1939Isoparametric}{Cartan, ``Sur des familles remarquables d'hypersurfaces isoparam\'etriques''}
\PFdefshort{Tkachev2010Eiconal}{Tkachev, ``A generalization of Cartan's theorem''}
\PFdefshort{JackJones2026Gradient}{Jack and Jones, ``The $a$-function in fractional dimensions''}
\PFdefshort{Tkachev2012JordanEiconal}{Tkachev, ``A Jordan algebra approach to the cubic eiconal equation''}
\PFdefshort{HarribeyPannellStergiou2024Cubic}{Harribey, Pannell and Stergiou, Multiscalar critical models}
\PFdefshort{HogervorstToldo2020Bounds}{Hogervorst and Toldo, Bounds on multiscalar CFTs}
\PFdefshort{PannellRonayneStergiou2025}{Pannell, Ronayne and Stergiou, ``Gradient RG flow in scalar-fermion QFTs''}

\PFdefshort{Yokota2009Exceptional}{Yokota, ``Exceptional Lie groups''}
\PFdefshort{OpenAI2026MUB6}{OpenAI, ``The maximum number of mutually unbiased bases in dimension six''}
 \PFdefshort{Tkachev2026Hsiang}{Tkachev, ``Hsiang cubics as spherical Chebyshev polynomials''}
\PFdefshort{Fox2022Steiner}{Fox, ``Killing metrized commutative nonassociative algebras associated with Steiner triple systems''}
\PFdefshort{Fox2020Exact}{Fox, ``Commutative algebras with nondegenerate invariant trace form''}
\PFdefshort{BrierleyWeigertBengtsson2009}{Brierley, Weigert and Bengtsson, ``All mutually unbiased bases in dimensions two to five''}
\PFdefshort{Haagerup1996}{Haagerup, ``Orthogonal maximal abelian $*$-subalgebras''}
\PFdefshort{Ivanovic1981}{Ivanovi\'c, ``Geometrical description of quantal state determination''}
\PFdefshort{WoottersFields1989}{Wootters and Fields, ``Optimal state-determination by mutually unbiased measurements''}
\PFdefshort{AdamsLaxPhillips1965}{Adams, Lax and Phillips, ``On matrices whose real linear combinations are nonsingular''}
 \PFdefshort{Zhang1997}{Zhang, ``Quaternions and matrices of quaternions''}
\PFdefshort{Levenshtein1982}{Levenshtein, ``Bounds on the maximal cardinality of a code''}
\PFdefshort{BoyvalenkovDanev1998}{Boyvalenkov and Danev, ``On linear programming bounds''}
\PFdefshort{Weiner2013}{Weiner, ``A gap for the maximum number of mutually unbiased bases''}
\PFdefshort{McNultyWeigert2024}{McNulty and Weigert, ``Mutually unbiased bases in composite dimensions''}
\PFdefshort{Helgason1978}{Helgason, \emph{Differential geometry, Lie groups, and symmetric spaces}}
\PFdefshort{BaezPumplun2026}{Baez and Pumpl\"un, ``Three-dimensional geometry in exceptional mathematics''}
\PFdefshort{Hesse1844}{Hesse, ``\"Uber die Wendepunkte der Curven dritter Ordnung''}
\PFdefshort{Hughston2007}{Hughston, ``$d=3$ SIC-POVMs and elliptic curves''}
\PFdefshort{Bengtsson2010}{Bengtsson, ``From SICs and MUBs to Eddington''}
\PFdefshort{DangBlanchfieldBengtssonAppleby2013}{Dang, Blanchfield, Bengtsson and Appleby, ``Linear dependencies in Weyl--Heisenberg orbits''}
\PFdefshort{TabiaAppleby2013}{Tabia and Appleby, ``Exploring the geometry of qutrit state space''}
\PFdefshort{Stacey2014}{Stacey, ``SIC-POVMs and compatibility among quantum states''}
\PFdefshort{Hall1986}{Hall, \emph{Combinatorial theory}}
\PFdefshort{HughesPiper1973}{Hughes and Piper, \emph{Projective planes}}
\PFdefshort{Rodman2014}{Rodman, \emph{Topics in quaternion linear algebra}}
 \PFdefshort{ThielWilliams2018}{Thiel and Williams, ``Strange expectations and the Winnie-the-Pooh problem''}
\PFdefshort{Kramer2023}{Kramer, ``A note on commutators in compact semisimple Lie algebras''}
\PFdefshort{Tiep1989}{Tiep, ``Irreducible orthogonal decompositions in Lie algebras''}
\PFdefshort{Torstensson2000}{Torstensson, ``On the existence of orthogonal decompositions''}
\PFdefshort{KantorNote}{Kantor, ``Note on Lie algebras, finite groups and finite geometries''}
\PFdefshort{Burichenko1988}{Burichenko, ``Transitive orthogonal decompositions''}
\PFdefshort{Borovik1989}{Borovik, ``Jordan subgroups and orthogonal decompositions''}
\PFdefshort{Elduque2009}{Elduque, ``Jordan gradings on exceptional simple Lie algebras''}
\PFdefshort{CohenTiep1997}{Cohen and Tiep, ``Splitting fields for Jordan subgroups''}
\PFdefshort{CalderonDraperMartin2010}{Calder\'on, Draper and Mart\'in, ``Gradings on the real forms of the Albert algebra''}
\PFdefshort{Knapp1997Structure}{Knapp, ``Structure theory of semisimple Lie groups''}
\PFdefshort{Hohn2026}{H\"ohn, ``The unique extremal threemodular lattice of rank 26''}
\PFdefshort{Deligne1996}{Deligne, ``La s\'erie exceptionnelle''}
\PFdefshort{ChevalleySchafer1950}{Chevalley and Schafer, ``The exceptional simple Lie algebras $F_4$ and $E_6$''}
 \PFdefshort{Bargmann1964}{Bargmann, ``Note on Wigner's theorem''}
 \PFdefshort{Bengtsson2006}{Bengtsson, ``Three ways to look at mutually unbiased bases''}
\PFdefshort{ChterentalDokovic2007}{Chterental and {\DJ}okovi\'c, ``On orthostochastic, unistochastic and qustochastic matrices''}

\PFdefshort{BuckleyWaldron2025}{Buckley and Waldron, ``Quaternionic MUBs in $\mathbb H^2$''}
\PFdefshort{Cui2026}{Cui, ``Laplacian algebras and subcalibrations for minimal hypercones''}
\PFdefshort{Hoggar1982}{Hoggar, ``$t$-designs in projective spaces''}
\PFdefshort{PengXiao1993}{Peng and Xiao, ``On the classification of cubic minimal cones''}
 \PFdefshort{Hurwitz1898}{Hurwitz, ``\"Uber die Composition der quadratischen Formen''}
\PFdefshort{SpringerVeldkamp2000}{Springer and Veldkamp, \emph{Octonions, Jordan algebras and exceptional groups}}
 \PFdefshort{deMouraUllrich2021}{de~Moura and Ullrich, ``The Lean~4 theorem prover''}
\PFdefshort{Mathlib2020}{The mathlib Community, ``The Lean mathematical library''}
\PFdefshort{MacGregor2026sequential}{Earlier AI-generated work, ``On sequential ideal measurements''}
\PFdefshort{MacGregor2026sequentiallean}{Earlier AI-generated work, \texttt{albert-sequential-measurements}}
\PFdefshort{MacGregor2026recognition}{Earlier AI-generated work, ``Finite observations and recognition of the compact Albert algebra''}
\PFdefshort{Ehrlich2026composition}{Ehrlich, \texttt{composition-algebras}}
\PFdefshort{MacGregor2026split}{Earlier AI-generated work, ``Rational invariants of three frames in the split Albert algebra''}
\PFdefshort{TauCeti2026}{TauCeti}
\PFdefshort{MacGregor2026tightlean}{Earlier AI-generated work, \texttt{tight-39-code}}
\PFdefshort{Albert1947}{Albert, ``Absolute valued real algebras''}
\PFdefshort{Albert1950}{Albert, ``A note on the exceptional Jordan algebra''}
\PFdefshort{FultonHarris1991}{Fulton and Harris, \emph{Representation Theory}}
\PFdefshort{KKU1981}{Kostrikin, Kostrikin and Ufnarovskii, ``Orthogonal decompositions of simple Lie algebras''}
\PFdefshort{Loring2012}{Loring, ``Factorization of matrices of quaternions''}
\PFdefshort{OpenAI2026Fourier}{OpenAI, ``Exact Fourier certificates''}
\PFdefshort{Petersson2012}{Petersson, ``Albert algebras''}
 \def\PFbib@key{}
\long\def\PFbib@grab#1\PFbib@nil{\csgdef{PFref@\PFbib@key}{#1}}
\def\PFbib@entry#1{\def\PFbib@key{#1}\@ifnextchar[\PFbib@grab\PFbib@grab}
\long\def\PFbib@first#1#2\PFbib@nil{\let\PFbib@next\relax
  \ifx#1\bibitem\def\PFbib@next{\PFbib@entry#2\PFbib@nil}\else
  \ifx#1\end\global\PFbib@donetrue\fi\fi\PFbib@next}
\newif\ifPFbib@on\newif\ifPFbib@done
\newread\PFbib@in
\edef\PFbib@begin{\string\begin\detokenize{{thebibliography}{999}}}
\begingroup
\openin\PFbib@in=\jobname.tex\relax
\loop
  \ifeof\PFbib@in\global\PFbib@donetrue\fi
  \unless\ifPFbib@done
  \ifPFbib@on
    \read\PFbib@in to\PFbib@line
    \expandafter\PFbib@first\PFbib@line\PFbib@nil
  \else
    {\endlinechar=-1 \global\readline\PFbib@in to\PFbib@line}\ifx\PFbib@line\PFbib@begin\global\PFbib@ontrue\fi
  \fi
\repeat
\closein\PFbib@in
\endgroup
\newcommand{\PFbib@aux}[2]{\ifcsdef{PFref@#1}{}{\csgdef{PFref@#1}{#2}}}
\newcommand{\PFbib@printsetup}{\let\PFbib@orig\bibitem
  \def\bibitem##1{\def\PFbib@key{##1}\@ifnextchar[\PFbib@put\PFbib@put}\long\def\PFbib@put##1\par{\immediate\write\@auxout{\string\PFbib@aux{\PFbib@key}{\unexpanded{##1}}}\expandafter\PFbib@orig\expandafter{\PFbib@key}##1\unskip.\par}}
\AtBeginEnvironment{thebibliography}{\PFbib@printsetup}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{\refname}\phantomsection\addcontentsline{toc}{section}{\refname}}{}{\PackageWarning{PFcite}{References heading not patched}}

\pretocmd{\footnote}{}{}{}
\newcounter{PFnoterefcount}
\newcommand{\PFciteone}[1]{\ifcsdef{PFref@#1}{}{\PackageWarning{PFcite}{No reference text for #1}}\PFfirstfalse
  \ifcsdef{PFseen@#1}{\ifPFintable\edef\PFtmp{\thetable}\ifcsequal{PFfirsttab@#1}{PFtmp}{\PFfirsttrue}{}\fi}{\PFfirsttrue}\ifPFfirst
    \Hy@raisedlink{\hypertarget{PFcite.#1}{}}\csname PFref@#1\endcsname\unskip
    \csxdef{PFptr@#1}{\PFhere}\csgdef{PFseen@#1}{1}\ifPFintable\csxdef{PFfirsttab@#1}{\thetable}\fi
  \else
    \csname PFshort@#1\endcsname, \hyperlink{PFcite.#1}{\csname PFptr@#1\endcsname}\fi}
\newif\ifPFfirst\newif\ifPFintable
\newcommand{\PFnoteref}[1]{\ifnum\value{PFnoterefcount}>0 ; \fi
  \stepcounter{PFnoterefcount}\PFciteone{#1}}
\newcommand{\PFhere}{}
\renewcommand{\PFciteone}[1]{\cite{#1}}
\makeatother

\usepackage{accsupp}
\ExplSyntaxOn
\tl_const:Nn \c_pf_symbols_tl {
  \alpha{03B1}\beta{03B2}\gamma{03B3}\delta{03B4}\epsilon{03F5}\varepsilon{03B5}\zeta{03B6}\eta{03B7}
  \theta{03B8}\iota{03B9}\kappa{03BA}\lambda{03BB}\mu{03BC}\nu{03BD}\xi{03BE}\pi{03C0}\rho{03C1}\sigma{03C3}
  \tau{03C4}\phi{03D5}\varphi{03C6}\chi{03C7}\psi{03C8}\omega{03C9}\Gamma{0393}\Delta{0394}\Theta{0398}
  \Lambda{039B}\Xi{039E}\Pi{03A0}\Sigma{03A3}\Phi{03A6}\Psi{03A8}\Omega{03A9}\ell{2113}\imath{0131}\jmath{0237}
  \times{00D7}\cdot{00B7}\cap{2229}\circ{2218}\odot{2299}\top{22A4}\dagger{2020}\sharp{266F}\pm{00B1}\prime{2032}\bullet{2022}
  \infty{221E}\cup{222A}\otimes{2297}\oplus{2295}\wedge{2227}\ast{2217}\to{2192}\mapsto{21A6} }
\str_new:N \g_pf_text_str
\cs_generate_variant:Nn \str_gset_convert:Nnnn { NV }
\NewCommandCopy \pf_bar:n \bar
\NewCommandCopy \pf_overline:n \overline
\cs_new:Npn \pf_script:nn #1#2 { #1 \tl_if_single:nTF {#2} {#2} { \c_left_brace_str #2 \c_right_brace_str } }
\cs_new:Npn \pf_script_letter:n #1 {
  \codepoint_str_generate:n { \str_case:nnF {#1}
    { {B}{"212C} {E}{"2130} {F}{"2131} {H}{"210B} {I}{"2110} {L}{"2112} {M}{"2133} {R}{"211B} } { "1D49C + `#1 - `A } } }
\cs_new_protected:Npn \pf_text_meanings: {
  \tl_map_inline:nn { \mathsf\mathrm\mathfrak\mathbb\mathbf\boldsymbol\operatorname\text }
    { \cs_set:Npn ##1 ####1 {####1} }
  \tl_map_inline:nn { \bigl\bigr\Bigl\Bigr\left\right\!\,\;\: } { \cs_set:Npn ##1 {} }
  \cs_set_eq:NN \mathcal \pf_script_letter:n
  \cs_set:Npn \# {\c_hash_str}
  \cs_set:Npn \bar ##1 { ##1 \codepoint_str_generate:n {"0304} }
  \cs_set:Npn \hat ##1 { ##1 \codepoint_str_generate:n {"0302} }
  \cs_set:Npn \overline ##1 { overline \c_left_brace_str ##1 \c_right_brace_str }
  \cs_set:Npn \frac ##1##2 { (##1)/(##2) }
  \exp_after:wN \pf_symbols:Nn \c_pf_symbols_tl \q_stop \q_stop }
\cs_new_protected:Npn \pf_symbols:Nn #1#2 {
  \token_if_eq_meaning:NNF #1 \q_stop
    { \cs_set:Npn #1 { \codepoint_str_generate:n {"#2} } \pf_symbols:Nn } }
\cs_new_protected:Npn \pf_mark:nnn #1#2#3 {
  \group_begin:
    \pf_text_meanings:
    \str_gset:Ne \g_pf_text_str {#1#2}
  \group_end:
  \str_gset_convert:NVnn \g_pf_text_str \g_pf_text_str { utf8 } { utf16be/hex }
  \mathord { \exp_args:Ne \BeginAccSupp { method=hex,unicode,ActualText=\g_pf_text_str } }
  \group_begin:
    \cs_set_eq:NN \bar \pf_bar:n
    \cs_set_eq:NN \overline \pf_overline:n
    #1#3
  \group_end:
  \EndAccSupp{} }
\cs_new_protected:Npn \pf_scan:nnn #1#2#3 {
  \peek_catcode_ignore_spaces:NTF \c_math_subscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
    { \peek_catcode_ignore_spaces:NTF \c_math_superscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
      { \peek_meaning_ignore_spaces:NTF ' { \pf_prime:nnnN {#1}{#2}{#3} } { \pf_mark:nnn {#1}{#2}{#3} } } } }
\cs_new_protected:Npn \pf_take:nnnNn #1#2#3#4#5 { \pf_scan:nnn {#1} { #2 \pf_script:nn {#4}{#5} } { #3 #4{#5} } }
\cs_new_protected:Npn \pf_prime:nnnN #1#2#3#4 { \pf_scan:nnn {#1} {#2'} {#3'} }
\cs_set_protected:Npn \bar #1 { \pf_scan:nnn { \bar{#1} } {} {} }
\cs_set_protected:Npn \overline #1 { \pf_scan:nnn { \overline{#1} } {} {} }
\ExplSyntaxOff
\begin{document}
\pagenumbering{roman}
\newgeometry{hmargin={1.55in,1.55in},top=1.1in,bottom=1.0in}
\thispagestyle{empty}
\begingroup
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55\baselineskip}
{\sffamily\footnotesize AI proof note\hfill v4\enspace$\cdot$\enspace 24 December 2026\par}\vspace{0.9in}

{\Large On the planes of Cartan's cubics\\[0.25ex] and the missing seven\par}
\vspace{0.12in}
{\large Robert R. MacGregor\par}

\vspace{0.5in}
\coverhead{Abstract}
On the unit circle the interaction $W(z)=\operatorname{Re}(z^3)$ has three maxima, yet its real gradient gives the same energy $\|\nabla W\|^2=9$ in every direction. Split the squared length of a unit vector equally between two uncoupled fields and the energy falls by half. Can $m>1$ complex fields be coupled so that the energy again depends only on length? Adding real trilinear terms $T_{ijk}(z_i,z_j,z_k)$ with $i<j<k$ to $\sum_i\operatorname{Re}(z_i^3)$ works exactly for $m\in\{4,13\}$. Up to real linear isometry the interactions are rescaled copies of Cartan's cubics over $\mathbb C$ and $\mathbb O$, respectively. The thirteen orthogonal field planes also follow from work of Cohn, Kumar and Minton. Hurwitz's dimension bound alone would allow $m=7$, requiring seven mutually unbiased bases of $\mathbb H^3$. A triple's share is $\|T_{ijk}\|_F^2/36$ in real orthonormal coordinates. For each pair the five shares would have to average $2/5$, yet the least share of three such bases is $1-1/\sqrt3>2/5$.

\vspace{0.3in}
\coverhead{AI Statement}
The text, mathematics and original Lean~4 code were prepared with Claude (Fable~5.2, Opus~5.5), GPT (Astra~6.2, Sol~6.2) and Gemini~4 (Carbon, Neon). Every numbered theorem, proposition, lemma and corollary is formalized in Lean. Appendix~\ref{app:formalization} credits the sources of copied and adapted code.
\emph{Except for this sentence, all content herein was generated by AI and has not been
understood without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \leanrepo\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\endgroup
\clearpage
\restoregeometry
 \pagenumbering{arabic}
\section{Introduction}\label{sec:intro}

\leannoteexplain{Margin notes name the Lean declarations that prove the adjacent statement and say how the Lean statement relates to the printed one; the conventions are in Appendix~\ref{app:formalization}.}
One complex field $z$ with the interaction $W(z)=\re z^3$ has energy $\norm{\nabla W}^2=9\norm z^4$. In
mathematical terms a field is a complex coordinate and its interaction a real cubic form. Here and
throughout, the energy is the squared length of the real gradient, twice the potential if $W$ is a real superpotential. The cubic has three maxima on the unit circle, but its energy depends only on the length of the
field. For two uncoupled fields a configuration is a vector of their values. When the fields share the squared length of a unit vector equally, each has length $1/\sqrt2$ and contributes $9/4$ to the energy. The total is $9/2$. Couplings through terms that
contain three different fields, such as $\re(\bar z_1z_2z_3)$, can supply the missing half. Each
field's values still form a closed subspace, in physics a consistent truncation: on each coordinate plane the gradient lies in that plane and the interaction is $\re z^3$. This paper asks when such couplings make the energy of every field configuration depend only on
its length.

Without the fields, the question concerns a cubic form $W$ on a Euclidean space that solves the eikonal
equation $\norm{\nabla W}^2=9\norm x^4$. The question is when the space of such a cubic splits
into pairwise orthogonal two-dimensional subspaces, each mapped to itself by $\nabla W$.

Such couplings exist for four fields and for thirteen, and for no other number greater than one
(Theorem~A). Up to a linear isometry the interaction is $\sqrt6\,\tr X^3$ on the traceless Hermitian
$3\times3$ matrices with the trace form. For four fields the entries are complex numbers, and these
matrices represent the traceless observables of a three-level quantum system (a qutrit).
For thirteen fields the entries are octonions, which form an eight-dimensional normed division
algebra with a nonassociative product. All Hermitian $3\times3$ matrices over the octonions,
with the product $\tfrac12(XY+YX)$, form the exceptional Jordan algebra, also called the Albert algebra.

The question prescribes no algebra of matrix entries. Seen from one field in a system of $m>1$ fields
with energy depending only on length, the rest of the space splits into three parts of the same
dimension $k$, joined by a product that multiplies lengths. Since $2m=2+3k$, $k$ is even, and
Hurwitz's theorem on bilinear maps leaves $k=2,4,8$. These give four, seven and thirteen fields.
The middle case would have quaternionic entries, but seven such fields do not exist.

Each field spans a plane, the two real dimensions of its values, and these planes are the subject of the paper.
In the matrix models a plane belongs to a test with three outcomes: it is the traceless part of the span of a Jordan frame (three
Jordan idempotents of trace one with sum the unit). Two planes are orthogonal when the tests are
unbiased: if one has a definite outcome, the three outcomes of the other are equally likely. Over the complex
numbers and the quaternions a test is an orthonormal basis of $\CC^3$ or $\HH^3$, up to unit scalars, and
unbiased tests are mutually unbiased bases, that is, $\card{\langle u,v\rangle}^2=\tfrac13$ for vectors $u,v$ of different bases. The four and thirteen fields give complete sets of tests, whose planes fill the space.
Over the quaternions there is no complete set of seven such tests (Corollary~\ref{cor:no-seven}). In the language
of Lie algebras, compact $\spl(3)$ (type $C_3$, dimension $21$) has no orthogonal decomposition into Cartan subalgebras, orthogonal for the Killing form
(Corollary~\ref{cor:sp3}).

Four fields succeed. The cubic
\begin{equation}\label{eq:W4-intro}
  W_4(z)=\re\Bigl[z_0^3+z_1^3+z_2^3+z_3^3-3z_1z_2z_3-3z_0\bigl(\bar z_1z_2+\bar z_2z_3+\bar z_3z_1\bigr)\Bigr]
\end{equation}
on $\CC^4$ has $\norm{\nabla W_4}^2=9\norm z^4$ (Example~\ref{ex:W4}).
For the equal split $z_1=z_2=1/\sqrt2$, $z_0=z_3=0$, the coupling terms vanish but their derivatives in $\re z_0$ and $\re z_3$ are both $-3/2$. Their squares supply the missing $9/2$.

To state the answer, write $W(x)=d(x,x,x)$ for a symmetric trilinear form $d$ on a Euclidean space $V$ and
define a commutative product, the \emph{cubic product}, by $\ip{x\jp y}{z}=d(x,y,z)$, so that $\nabla W=3\,x\jp x$. The cubic is
\emph{eikonal} if $\norm{x\jp x}^2=c\norm x^4$ for a constant $c>0$, the \emph{eikonal constant}, that is, if it solves the cubic eikonal
equation $\norm{\nabla W}^2=9c\norm x^4$. A subspace $U$ is \emph{closed} if
$x\jp x\in U$ for every $x\in U$; closed subspaces give the consistent truncations above. A \emph{plane} is a closed
two-dimensional subspace, on which a cubic of eikonal constant $c$ is $\sqrt c\,\re z^3$ in a suitable
orthonormal complex coordinate (Lemma~\ref{lem:2-binary}).

\begin{theoremA}
\introlabel{A}{thm:main}\leavevmode\leannote{formal}{\leandecl{field_polynomial_count_and_model}, \leandecl{four_and_thirteen_radial_field_polynomials}.} Let $m\ge1$ and $W(z)=\sum_{i=1}^m\re z_i^3+\sum_{i<j<k}T_{ijk}(z_i,z_j,z_k)$ on
  $\CC^m=\RR^{2m}$, with each $T_{ijk}\colon\CC^3\to\RR$ trilinear over $\RR$ (conjugates allowed). If the length of the
  real gradient $\nabla W(z)$ depends only on $\norm z$, then $m$ is $1$, $4$ or $13$. For $m=4$ and $m=13$,
  respectively, there is a linear isometry $\Phi$ of $\RR^{2m}$ onto the traceless Hermitian $3\times3$ matrices over $\CC$
  and over the octonions $\OO$, with the trace form $\ip XY=\tr(X\jb Y)$ of the Jordan product $\jb$, such that $W(z)=\sqrt6\,\tr\bigl((\Phi z)^3\bigr)$, and both values occur.
\end{theoremA}

The three-field terms in Theorem~A leave each coordinate plane closed (Lemma~\ref{lem:6-fields}).
Corollary~\ref{cor:2b-four-seven} leaves the counts $1,4,7,13$. Theorem~\ref{thm:count} excludes seven by combining the sum rule (Theorem~\ref{thm:sum-rule}) with the quaternionic lower bound (Theorem~\ref{thm:floor}).
Theorem~\ref{thm:2b-ident} identifies the cubic for four and thirteen. The identification at a unit idempotent of the cubic product
(Theorem~\ref{thm:2b-general}, with the normal form in Appendix~\ref{app:peirce}) re-proves
Cartan's classification of the harmonic eikonal cubics (those with $\Delta W=0$) in real dimension $N\ge3$, so the
quoted classification theorem (Theorem~\ref{thm:cartan}) is not used in the proof of Theorem~A. Here a unit idempotent is a vector $a$ with $\norm a=1$ and $a\jp a=a$.

The proofs use Hurwitz's theorem on bilinear maps~\cite{Hurwitz1898} and the classification of normed
division algebras (Theorem~\ref{thm:hurwitz})~\cite{Baez2001,SpringerVeldkamp2000} for the count and the
identification, and Tits's construction of the Albert algebra
(Theorem~\ref{thm:tits})~\cite{MacGregor2026tight,Yokota2009Exceptional} with properties~(J1)--(J3) of
Section~\ref{sec:round} and the automorphisms fixing a Jordan frame. The proofs for unbiased bases use the spectral theorem
for quaternionic Hermitian matrices, as given by Loring and Zhang~\cite[Cor.~2.6, p.~9]{Loring2012}\,\cite[Cor.~6.2,
p.~41]{Zhang1997}, the order-three quaternionic Hadamard classification used by Chterental and
{\DJ}okovi\'c for triples of unbiased bases of $\HH^3$~\cite{ChterentalDokovic2007}, and the
classification of unbiased bases of $\CC^3$ by Brierley, Weigert and
Bengtsson~\cite{BrierleyWeigertBengtsson2009} (Theorem~\ref{thm:four}(iii)). Section~\ref{sec:cartan} quotes the
conjugacy and complexification of Cartan subalgebras~\cite{Knapp1997Structure}, the dimensions of the derivation
algebras, the invariant polynomials of compact $\Ffour$ on the traceless elements of the Albert algebra~\cite{Hohn2026} and facts on $\mathrm{Spin}(8)$
(Proposition~\ref{thm:f4-tori}). Each is cited with its locator where it is used.

\needspace{7\baselineskip}
\subsection{The sum rule against the lower bound}\label{sec:intro-shares}

Let $U_i$ and $U_j$ be orthogonal planes of an eikonal cubic. For $x\in U_i$ and $y\in U_j$, the products
$x\jp y$ are orthogonal to both
planes and satisfy $2\norm{x\jp y}^2=c\norm x^2\norm y^2$ (Lemma~\ref{lem:mixed}), and the span of these products,
the \emph{product space} $U_i\jp U_j$, is four-dimensional (Lemma~\ref{lem:2b-gram}).

For three pairwise orthogonal planes $U_i,U_j,U_k$, let $P_k$ and $Q_{ij}$ be the orthogonal
projections onto $U_k$ and $U_i\jp U_j$. The \emph{share} of $U_k$ on the pair $U_i,U_j$ is
$\sh_{ijk}=\tfrac12\Tr(P_kQ_{ij})$, where $\Tr$ is the real operator trace on $V$. The share is the mean of the squared
cosines of the two principal angles between $U_k$ and the product space, so it lies in $[0,1]$.
By Lemma~\ref{lem:3-share}(i), the share is symmetric in $i,j,k$. In the coordinates of Theorem~A it is the sum of the squares of the eight real coefficients of $T_{ijk}/6$, since the three-field term is $6d$ on the three planes.

When pairwise orthogonal planes $U_1,\dots,U_m$ fill $V$, the product space of a pair lies in the sum of
the other planes. Their projections therefore add to the identity on that space, so
$\sum_{k\ne i,j}P_kQ_{ij}=Q_{ij}$. Taking half the trace and using $\Tr Q_{ij}=4$ gives
\begin{equation*}
  \sum_{k\neq i,j}\sh_{ijk}=2\qquad\text{for every pair }i\neq j
\end{equation*}
(Theorem~\ref{thm:sum-rule}). The quaternionic lower bound exceeds the average that the sum rule requires for
seven planes (Table~\ref{tab:shares}).

\begin{table}[ht]
\centering
\caption{The sum rule against the lower bound. The average share needed when $m$ planes fill $V$ is $2/(m-2)$; the least shares are those
of Theorem~\ref{thm:four}, Theorem~\ref{thm:floor} and Section~\ref{sec:5-cubic}.}\label{tab:shares}
\begin{tabular}{lccc}
\toprule
number system & planes $m$ & average share needed & least share of a triple\\
\midrule
$\CC$ & $4$ & $1$ & $1$\\
$\HH$ & $7$ & $2/5$ & $1-1/\sqrt3\approx0.4226$\\
$\OO$ & $13$ & $2/11\approx0.18$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

Over $\CC$ the two remaining shares must both equal one, since they sum to two and neither exceeds one.
The four planes are unique up to unitary conjugation and relabelling (Theorem~\ref{thm:four}).

Over $\HH$ the least share exceeds the average. Every three pairwise
unbiased bases of $\HH^3$ have share at least $1-1/\sqrt3$, with equality attained (Theorem~\ref{thm:floor}).
For each pair the shares of the five other planes would add up to at least $5(1-1/\sqrt3)\approx2.11$, more than the $2$ of the
sum rule, so $\HH^3$ has no seven pairwise unbiased bases and its cubic no seven orthogonal planes
(Corollary~\ref{cor:no-seven}). Any six pairwise unbiased bases extend to a seventh
(Proposition~\ref{prop:completion}), and this gives the bound of Corollary~\ref{cor:five}.

\leannote{formal}{\leandecl{QuaternionicMUB.quaternionicFiveBound}.}
\begin{theoremB}
Every set of pairwise unbiased orthonormal bases of $\HH^3$ has at most five members.
\end{theoremB}

Sets of four exist, and the author's later paper
\emph{At most four mutually unbiased bases in quaternionic dimension three}~\cite[Cor.~8]{MacGregor2026four}
proves that four is the maximum. The share bound alone leaves room for five (Section~\ref{sec:4-consequences}).

\subsection{Relation to earlier work}\label{sec:intro-earlier}

\paragraph{Eikonal cubics.} Cartan classified the harmonic eikonal cubics in real dimension at least
three~\cite[Part~I, \S I, nos.~2--6, and Part~II, \S\S VII--IX]{Cartan1939Isoparametric}, and Tkachev showed that every other
cubic solution of $\norm{\nabla W}^2=9\norm x^4$ is $s^3-3s\norm u^2$ in suitable orthonormal
coordinates~\cite[Thm.~1.1 and Eq.~(3)]{Tkachev2010Eiconal}. Cui reports that Peng and Xiao's Theorem~2 gives the
same alternative, one of Cartan's cubics or this reducible one, for the eikonal cubic component in their normal form for harmonic radial
minimal cubics~\cite{PengXiao1993}\,\cite[\S9.1, p.~83]{Cui2026}. Section~\ref{sec:peirce} obtains Cartan's
bilinear norm-composition identity~\cite[Eq.~(14), p.~339]{Cartan1939Isoparametric} from a chosen plane, and Tkachev's classification reduces to the same equations of Hurwitz type~\cite[\S\S2--3]{Tkachev2010Eiconal}; the dimensions $2$, $4$ and $8$ are those of
Hurwitz's theorem~\cite{Hurwitz1898}. These classifications list the cubics. Theorem~A says which of them
split into planes, and its proof adds the sum rule and the quaternionic lower bound.

\paragraph{Unbiased bases.} That unbiased bases of $\CC^d$ give orthogonal subspaces of the traceless Hermitian
matrices goes back to Ivanovi\'c and to Wootters and
Fields~\cite[\S2, Eq.~(7)]{Ivanovic1981}\,\cite{WoottersFields1989}\,\cite{Bengtsson2006}. For $\HH^n$ with $n\ge2$,
Chterental and {\DJ}okovi\'c give the dimension bound $2n+1$~\cite[Thm.~5.1]{ChterentalDokovic2007},
which gives seven in dimension three (Section~\ref{sec:4-consequences}). Here the sharp lower bound on
the share of a triple excludes seven, and completion of six to seven gives the bound of five in Theorem~B.

\paragraph{Orthogonal decompositions.} The notion, for complex simple Lie algebras, and its theory are in
the monograph of Kostrikin and Tiep~\cite[pp.~1--3]{KostrikinTiep1994}. Complex $\ffour$ has an orthogonal
decomposition into thirteen Cartan subalgebras~\cite[p.~2]{KantorNote}. Elduque obtains such a decomposition
by pairing opposite nonzero grades in an $\FF_3^3$-grading~\cite[\S1, Eqs.~(1.1)--(1.2), and
Thm.~3.5]{Elduque2009}, crediting the Cartan step to Hesselink. In such a grading the algebra is a sum of pieces indexed by $\FF_3^3$, and products add the indices. Thiel and Williams split the Casimir operator along a decomposition and take its
trace~\cite[\S6.1]{ThielWilliams2018}. Theorem~\ref{thm:cartan-planes} uses each summand's Casimir operator
on the traceless Hermitian matrices to recover the plane it kills (Section~\ref{sec:cartan-od}).
Kostrikin, Kostrikin and Ufnarovskii conjectured that the complex Lie
algebra of type $C_n$ has an orthogonal decomposition into Cartan subalgebras exactly when $n$ is a power of
two~\cite[\S1, Thm.~1 and Hypothesis~1, p.~526]{KKU1981}\,\cite[Conj.~2.1.1, p.~56]{KostrikinTiep1994}, and Kantor records
the case $n=3$ as open~\cite[p.~2]{KantorNote}. Corollary~\ref{cor:sp3} excludes orthogonal decompositions of
the complex type $C_3$ algebra whose set of summands is preserved by a compact conjugation, that is, a conjugate-linear involution whose fixed algebra is a compact real form.

\subsection{Results of the companion paper}\label{sec:intro-further}

The \emph{Companion to `On the planes of Cartan's cubics and the missing seven'}, first issued in the source archive of version~3, lists the possible dimensions of the summands in orthogonal decompositions of eikonal cubics into two or more nonzero closed subspaces
(its Theorem~C). In dimension four a nonharmonic cubic splits into four lines (one-dimensional subspaces). The remaining cases are four
planes in dimension eight, and either thirteen planes or one eight-dimensional summand and nine planes in
dimension twenty-six.

In a complete system of thirteen orthogonal planes of the Albert algebra, the 286 shares of unordered
triples sum to 52, so at least 52 are positive. Exactly 52 are positive if and only if the sets of four planes whose
sum is closed are the lines of a projective plane of order three whose points are the thirteen planes.
A system with exactly 52 positive shares is unique up to an automorphism of the real Albert algebra
(Theorems~5.1 and~5.4 of the companion).

On a complete system of at least two planes, scale the three-field terms by $t>0$ with $t\neq1$.
Among cubics obtained this way, with the metric and the original eikonal constant fixed, the energy
determines the planes and the scaled cubic up to sign (Theorem~7.10(iii) of the companion).
Under the one-loop equations of the $4-\varepsilon$ expansion with $\varepsilon>0$, the ratio $t$ of the
mixed to the single-field coupling tends monotonically to one for any initial $t>0$ and any nonzero
initial single-field coupling (Definition~8.1 and Theorem~8.4(ii) of the companion).
The companion also treats Cartan subalgebras of compact $\ffour$. No proof here uses the companion.
 \section{Eikonal cubics and closed summands}\label{sec:round}

This section fixes the objects of the paper and collects the facts about them that later proofs use.
Readers who know Cartan's isoparametric cubics can read Definitions~\ref{def:round}
and~\ref{def:closed} and Lemma~\ref{lem:mixed}, and skip the rest on first reading.

\subsection{Cubics, products and the eikonal equation}

Let $V$ be a real Euclidean space of dimension $N$, with inner product $\ip{x}{y}$ and length $\norm{x}$.
A symmetric trilinear form $d$ on $V$ defines the cubic $W(x)=d(x,x,x)$, the \emph{interaction}, and a
commutative bilinear product by
\begin{equation}\label{eq:2-product}
  \ip{x\jp y}{z}=d(x,y,z)\qquad(x,y,z\in V).
\end{equation}
This product is the \emph{cubic product}; it carries the same information as the cubic. In the conventions of
Tkachev and Fox, the metrized algebra of the same cubic and inner product is defined by $\ip{xy}z=D^3W(x,y,z)$, so its
product is $6\,x\jp y$~\cite[\S2.2, Eq.~(2.1)]{Tkachev2026Hsiang}\,\cite[Eq.~(1.2)]{Fox2020Exact}.
Differentiating $W$ gives $\nabla W(x)=3\,x\jp x$, so the \emph{energy} of a field configuration $x$
in $V$ is $\norm{\nabla W(x)}^2=9\norm{x\jp x}^2$, a quartic form on $V$. Let $L_x$ denote the self-adjoint operator $y\mapsto x\jp y$.

\begin{definition}\label{def:round}
The cubic $W$ (or the form $d$) is \emph{eikonal} with \emph{eikonal constant} $c>0$ if
\begin{equation}\label{eq:2-round}
  \norm{x\jp x}^2=c\norm{x}^4\qquad\text{for all }x\in V,
\end{equation}
that is, if its energy $9c\norm{x}^4$ depends only on the length of $x$.
\end{definition}

The name comes from the equation: \eqref{eq:2-round} is the cubic eikonal equation
$\norm{\nabla W}^2=9c\norm{x}^4$, whose cubic solutions Tkachev studied~\cite{Tkachev2010Eiconal,Tkachev2012JordanEiconal}. The harmonic eikonal
cubics in dimension $N\ge3$ are Cartan's isoparametric cubics: their regular level sets on the unit sphere are the isoparametric
hypersurfaces of the sphere (hypersurfaces with constant principal curvatures) that have three distinct
principal curvatures~\cite[Part~I, \S I, and Part~II, \S\S VII--IX]{Cartan1939Isoparametric}. Scaling the
inner product and $d$ by the same factor $\lambda>0$ leaves the product~\eqref{eq:2-product} unchanged and
replaces $c$ by $c/\lambda$. The paper uses two normalizations. In
complex coordinates, where each plane carries the cubic $\re z^3$, the constant is $c=1$. In the Jordan
models of Example~\ref{ex:2-cartan}, the cubic $\tr X^3$ with the trace form has $c=1/6$.
Scaling both by $\lambda=1/6$ gives $c=1$, with
$\norm{X}^2=\tr X^2/6$ and $W(X)=\tr X^3/6$ on traceless Hermitian matrices $X$. Equivalently, keeping the trace form
$\ip XY=\tr(X\jb Y)$, the cubic rescaled to constant $1$ is $\sqrt6\,\tr X^3$ (Theorem~\ref{thm:2b-general},
Lemma~\ref{lem:2b-model}). The map $X\mapsto X/\sqrt6$ takes the model with squared norm $\tr X^2/6$ to the model with squared norm $\tr X^2$.

\begin{example}[One plane]\label{ex:2-plane}
On $V=\CC$ with $\ip{z}{w}=\re(z\bar w)$ take $W(z)=\re z^3$. Then $d(z,w,u)=\re(zwu)$, the cubic product
is $z\jp w=\bar z\bar w$ (the para-Hurwitz product of $\CC$~\cite[Ex.~1.13]{Fox2019Hessian}), and $\norm{z\jp z}^2=\norm{z}^4$. So $\re z^3$ is eikonal with $c=1$.
\end{example}

\leannote{formal}{\leandecl{binaryPlaneNormalForm}.}
\begin{lemma}\label{lem:2-binary}
An eikonal cubic on $\RR^2$ with constant $c$ is $\sqrt c\,\re z^3$ in a suitable orthonormal complex
coordinate $z$. In particular it is harmonic.
\end{lemma}

This is the case of two variables in Tkachev's classification~\cite[Thm.~1.1 and Eq.~(3)]{Tkachev2010Eiconal}
(Theorem~\ref{thm:cartan} below): in suitable orthonormal coordinates $W/\sqrt c$ is the cubic
$x_2^3-3x_2x_1^2=\re(x_2+ix_1)^3$ of that equation, which for two variables is harmonic.

\begin{proof}
Write $z=x+iy$ in real orthonormal coordinates. Every real homogeneous cubic on $\CC$ is $W=\re(\alpha z^3+\beta z^2\bar z)$ with $\alpha,\beta\in\CC$. Its
gradient, written as a complex number, is $\partial_xW+i\partial_yW=2\,\partial W/\partial\bar z
=\beta z^2+3\bar\alpha\bar z^2+2\bar\beta\norm{z}^2$. On the unit circle $z=e^{i\theta}$ its squared length is
\[
  \norm{\beta}^2+4\norm{\beta}^2+9\norm{\alpha}^2+2\re\bigl(3\alpha\beta\,e^{4i\theta}\bigr)
  +2\re\bigl((2\beta^2+6\alpha\bar\beta)\,e^{2i\theta}\bigr),
\]
which is constant only if $\alpha\beta=0$ and $2\beta^2+6\alpha\bar\beta=0$. If $\beta\neq0$ the first
condition gives $\alpha=0$ and the second fails, so $\beta=0$. Then
$W=\re(\alpha z^3)$, and rotating $z$ makes $\alpha=\norm{\alpha}>0$. Comparing with
Example~\ref{ex:2-plane} gives $\norm{\alpha}^2=c$.
\end{proof}

\begin{example}[The four-line cubic]\label{ex:four-lines}
On $\RR^4$ put
\begin{equation}\label{eq:2-four-lines}
  Q(x)=x_1^3+x_2^3+x_3^3+x_4^3-3\sum_{i<j<k}x_ix_jx_k .
\end{equation}
With $\sigma_1=\sum_ix_i$ and $\sigma_2=\sum_{i<j}x_ix_j$, Newton's identity gives
$\sum_ix_i^3=\sigma_1^3-3\sigma_1\sigma_2+3\sum_{i<j<k}x_ix_jx_k$, so $Q=\sigma_1^3-3\sigma_1\sigma_2$.
Write $x=s\,a+u$ with $a=\tfrac12(1,1,1,1)$, $s=\ip{x}{a}=\sigma_1/2$ and $u\perp a$. Since
$2\sigma_2=\sigma_1^2-\norm{x}^2$ and $\norm{x}^2=s^2+\norm{u}^2$,
\begin{equation}\label{eq:2-tkachev-form}
  Q=3s\norm{u}^2-s^3 .
\end{equation}
With the axis oriented by $-a$, this is the form in Theorem~\ref{thm:cartan}(ii).
Hence $\partial Q/\partial s=3\norm{u}^2-3s^2$ and $\nabla_uQ=6su$, so
$\norm{\nabla Q}^2=9(s^2-\norm{u}^2)^2+36s^2\norm{u}^2=9\norm{x}^4$, and $Q$ is eikonal with $c=1$. It is
not harmonic: $\Delta Q=6\sigma_1$. Each coordinate axis is closed under the cubic product, since
$\nabla Q(te_i)=3t^2e_i$, and $Q$ restricts to $t^3$ on it.
\end{example}

\begin{example}[Cartan's cubics]\label{ex:2-cartan}
Let $\KK$ be $\RR$, $\CC$, $\HH$ or $\OO$, of real dimension $k=1,2,4,8$, and let $\Herm{\KK}$ be the
Hermitian $3\times3$ matrices over $\KK$ with the Jordan product $X\jb Y=\tfrac12(XY+YX)$ and the trace
form $\ip XY=\tr(X\jb Y)$, which is positive definite. The trace $\tr X$ is the sum of the real diagonal entries of $X$, and matrix powers are Jordan powers. Three facts are used throughout:
\begin{itemize}[nosep,topsep=6pt,itemsep=2pt]
\item[(J1)] the trace form is associative (invariant): $\tr((X\jb Y)\jb Z)=\tr(X\jb(Y\jb Z))$;
\item[(J2)] every $X$ is $\lambda_1p_1+\lambda_2p_2+\lambda_3p_3$ with real $\lambda_i$ for a \emph{Jordan frame}, or \emph{frame}, $p_1,p_2,p_3$
  (three orthogonal idempotents of the Jordan product, each of trace one, that is, primitive, with
  sum the unit $e$), and then
  $\tr X^n=\sum_i\lambda_i^n$;
\item[(J3)] the automorphism group of $\Herm{\KK}$ acts transitively on Jordan frames.
\end{itemize}
For $\KK=\RR,\CC$ they are linear algebra. For $\KK=\HH$, (J1) is the cyclicity $\re\tr(XY)=\re\tr(YX)$ of the real part
of the matrix trace, and (J2) and (J3) follow from the quaternionic spectral theorem, in the form of
Lemma~\ref{lem:4-spectral}, and conjugation by unitary matrices. For $\KK=\OO$ they are quoted from Yokota.
(J1) and positivity of the trace form are a lemma of Yokota~\cite[Lemma~2.1.1(2)]{Yokota2009Exceptional}. Every automorphism
preserves the trace~\cite[Lemma~2.2.1(2)]{Yokota2009Exceptional}, and every $X\in\Alb$ is carried to a real
diagonal matrix by an automorphism~\cite[Prop.~2.8.2]{Yokota2009Exceptional}; this gives (J2). For (J3),
diagonalize $p_1+2p_2$ in this way: the Jordan idempotents $p_a$ are polynomials in it, so they become diagonal
idempotents of trace one, that is the diagonal matrix units $E_{aa}$ in some order, and permutation matrices act by automorphisms.
Baez sketches the same diagonalization~\cite[\S3.4]{Baez2001}\,\cite[Week~163, p.~89]{BaezFindsIV}. The automorphisms of $\Alb$ that fix the
diagonal frame (Lemma~\ref{lem:3-phases}) are also quoted from Yokota.

On the traceless part $\Hz{\KK}$, of dimension $N=3k+2=5,8,14,26$, put $d(X,Y,Z)=\tr((X\jb Y)\jb Z)$,
which is symmetric by (J1), and $W(X)=\tr X^3$. The cubic product~\eqref{eq:2-product} of this form is the
traceless part of the Jordan product (Fox's deunitalization~\cite[\S8]{Fox2019Hessian}),
\[
  X\jp Y=X\jb Y-\tfrac13\ip XY\,e .
\]
Throughout the paper $X\jb Y$ denotes the Jordan product, and for matrix arguments $X,Y\in\Hz\KK$ the
symbol $X\jp Y$ denotes this traceless part of the Jordan product, the cubic product of $\tr X^3$ for the
trace form. The cubic $\sqrt6\,\tr X^3$, rescaled to constant $1$ and used in
Section~\ref{sec:peirce} and Lemma~\ref{lem:2b-model}, has cubic product $\sqrt6\,X\jp Y$.

Since $X\jp X$ is the orthogonal projection of $X^2$ onto the traceless space, computing the eikonal constant of $\tr X^3$ reduces to expressing $\tr X^4$ in terms of $\tr X^2$. For traceless $X$ with eigenvalues
$\lambda_i$ as in (J2), put $q=\tr X^2$. Since $\sum_i\lambda_i=0$, the second elementary symmetric function
is $\sigma_2=-q/2$ and $\sum_{i<j}\lambda_i^2\lambda_j^2=\sigma_2^2$, so
$\sum_i\lambda_i^4=q^2-2\sigma_2^2=q^2/2$. Hence
\[
  \norm{X\jp X}^2=\tr X^4-\tfrac13(\tr X^2)^2=\tfrac16\norm{X}^4,
\]
so Cartan's cubic $\tr X^3$ is eikonal with $c=1/6$ for the trace form; for $\KK=\OO$ this rests on the quoted fact (J2). To check harmonicity, take an orthonormal basis $(E_a)$ of the traceless space. Then
$\Delta W(X)=6\ip{\sum_a E_a\jp E_a}{X}$. The sum
$\sum_aE_a\jb E_a$ does not depend on the basis; in the basis made of the two normalized traceless diagonal
matrices and, for each off-diagonal position and each vector $\epsilon$ of a real orthonormal basis of $\KK$,
the matrix $(\epsilon E_{ij}+\bar\epsilon E_{ji})/\sqrt2$, with the two diagonal matrices contributing $\tfrac23e$ and the
$3k$ off-diagonal ones, each with Jordan square $\tfrac12(E_{ii}+E_{jj})$, contributing $ke$, it equals $\tfrac23e+ke=\tfrac N3e$, whose
traceless part vanishes.
\end{example}

The cubic of $\Hz{\CC}$ has a form in four complex coordinates in which the four planes of
Section~\ref{sec:sum-rule} are the coordinate planes.

\begin{example}[Four complex fields]\label{ex:W4}
Let $\omega=e^{2\pi i/3}$ and, for $z=(z_0,z_1,z_2,z_3)\in\CC^4$,
\begin{equation}\label{eq:W4}
  W_4(z)=\re\Bigl[z_0^3+z_1^3+z_2^3+z_3^3-3z_1z_2z_3
  -3z_0\bigl(\bar z_1z_2+\bar z_2z_3+\bar z_3z_1\bigr)\Bigr].
\end{equation}
Define a traceless Hermitian matrix $H(z)$, indices modulo $3$, by the diagonal entries
$h_j=2\re(\omega^{-j}z_0)$ and the off-diagonal entries $H_{j+1,j+2}=u_j=\sum_{k=0}^2\omega^{jk}z_{k+1}$
(the entry opposite the vertex $j$), with $H_{j+2,j+1}=\bar u_j$. Then
\begin{equation}\label{eq:2-W4-matrix}
  \tr H^2=6\norm{z}^2,\qquad \det H=2W_4(z),\qquad\text{so}\qquad W_4=\tfrac16\tr H^3 .
\end{equation}
The first identity is Parseval's identity for the discrete Fourier transform,
$\sum_j\norm{u_j}^2=3\sum_{k=1}^3\norm{z_k}^2$, together with $\sum_jh_j^2=6\norm{z_0}^2$. For the second,
expand $\det H=h_0h_1h_2+2\re(u_0u_1u_2)-\sum_jh_j\norm{u_j}^2$: the factorizations
$\prod_j(a+\omega^jb)=a^3+b^3$ and $\prod_j(x+\omega^jy+\omega^{2j}w)=x^3+y^3+w^3-3xyw$ give the first two
terms, and orthogonality of characters gives
$\sum_jh_j\norm{u_j}^2=6\re\bigl(z_0(\bar z_1z_2+\bar z_2z_3+\bar z_3z_1)\bigr)$. For a traceless matrix
Newton's identity gives $\tr H^3=3\det H$. The map $z\mapsto H(z)$ is a real linear bijection
$\CC^4\to\Hz{\CC}$ that multiplies lengths by $\sqrt6$ for the trace form, so $W_4$ is Cartan's cubic of
$\Hz{\CC}$ in the normalization $c=1$: $\norm{\nabla W_4}^2=9\norm{z}^4$.

$W_4$ restricts to $\re z_p^3$ on each coordinate plane, and its other terms each contain three different
fields. On real $z$ it is the four-line cubic~\eqref{eq:2-four-lines}.
\end{example}

\leannote{route}{(i) $N=2$: \leandecl{binaryPlaneNormalForm}; $N\ge3$: \leandecl{harmonicRoundCubic_identification}, proved at a unit idempotent for the normalized cubic product as in Theorem~\ref{thm:2b-general}; (ii) \leandecl{tkachevNonharmonic}, by a trace identity at a unit idempotent instead of Tkachev's argument.}
\begin{quoted}[Cartan; Tkachev]\label{thm:cartan}
Let $W$ be an eikonal cubic on a Euclidean space $V$ of dimension $N\geq1$, with constant $c$.
\begin{enumerate}[nosep,label=(\roman*)]
\item If $W$ is harmonic, then either $N=2$ and $W$ is as in Lemma~\ref{lem:2-binary}, or $N=5,8,14,26$ and
  there is a real linear isometry $\phi\colon V\to\Hz{\KK}$ for the trace form, where
  $\KK=\RR,\CC,\HH,\OO$ in dimensions $5,8,14,26$, respectively, with
  $W(x)=\sqrt{6c}\,\tr\bigl(\phi(x)^3\bigr)$.
\item If $W$ is not harmonic, then $N\neq2$ and, for a unit vector $a$, $W(x)=\sqrt c\,(s^3-3s\norm{u}^2)$
  with $s=\ip xa$ and $u=x-sa$.
\end{enumerate}
\end{quoted}

In dimension at least three, Cartan classified the harmonic eikonal cubics and wrote them with triples
of real numbers, complex numbers, quaternions and
octonions~\cite[Part~I, \S I, nos.~2--6, pp.~337--341, Eqs.~(13)--(17)]{Cartan1939Isoparametric}, with the
completeness of the list in Part~II, \S\S VII--IX, pp.~359--367. Fox writes them, up to scale, as $\tr X^3$ on traceless
Hermitian matrices, the octonionic case included~\cite[\S8, p.~36, Eqs.~(8.4)--(8.6)]{Fox2019Hessian}. Tkachev proved that every
cubic solution of $\norm{\nabla W}^2=9\norm{x}^4$ is either one of Cartan's cubics or the reducible cubic
$x_N^3-3x_N(x_1^2+\dots+x_{N-1}^2)$, whose Laplacian is $6(2-N)x_N$~\cite[Thm.~1.1]{Tkachev2010Eiconal}; following Agrachev, Kozhasov and Uschmajew, Tkachev calls
$s^3-3s\norm{y}^2$ in $m$ variables $(s,y)\in\RR\times\RR^{m-1}$ the cubic Chebyshev form~\cite[Rem.~5.4]{Tkachev2026Hsiang}. Cui reports that Theorem~2 of Peng and Xiao, on harmonic radial minimal cubics, gives the same alternative, reducible or Cartan, for the component $\sigma$ of the radial normal form, which satisfies $\norm{\nabla\sigma}^2=(9/2)\norm{\eta}^4$~\cite{PengXiao1993}\,\cite[\S9.1, p.~83]{Cui2026}.
The factor $\sqrt{6c}$ in (i) matches the constants, since $\tr X^3$ has $c=1/6$ for the trace form, and
multiplying a cubic by $\kappa$ multiplies $c$ by $\kappa^2$. Tkachev also showed that cubic solutions
correspond to cubic Jordan algebras~\cite[Def.~1.1 and Thm.~1]{Tkachev2012JordanEiconal}.

\leannote{formal}{\leandecl{polarization_and_contractions}.}
\begin{lemma}\label{lem:2-identities}
Let $W$ be eikonal with constant $c$. For all $x,y,z,w\in V$,
\begin{equation}\label{eq:2-polar}
  \ip{x\jp y}{z\jp w}+\ip{x\jp z}{y\jp w}+\ip{x\jp w}{y\jp z}
  =c\bigl(\ip xy\ip zw+\ip xz\ip yw+\ip xw\ip yz\bigr).
\end{equation}
In particular $\ip{x\jp x}{z\jp z}+2\norm{x\jp z}^2=c(\norm x^2\norm z^2+2\ip xz^2)$. If moreover $W$ is
harmonic and $(e_a)$ is an orthonormal basis, then
\begin{equation}\label{eq:2-contractions}
  \sum_aL_{e_a}^2=\tfrac{c(N+2)}{2}\,I,\qquad \Tr L_x^3=-\tfrac{c(N-2)}{4}\,W(x).
\end{equation}
\end{lemma}

\begin{proof}
Both sides of~\eqref{eq:2-polar} are symmetric four-linear forms, with values $3\norm{x\jp x}^2$ and
$3c\norm x^4$ on $(x,x,x,x)$; a symmetric multilinear form is determined by its diagonal. Setting $y=x$,
$w=z$ gives the second identity. Write $\tau(V)=\sum_ae_a\jp e_a$ for the \emph{trace vector}, so that
$\Tr L_x=\ip x{\tau(V)}$. Since $\Delta W(x)=6\sum_a d(e_a,e_a,x)=6\ip{x}{\tau(V)}$, $W$ is harmonic exactly when $\tau(V)=0$. Put $x=y=e_a$ in~\eqref{eq:2-polar} and sum over $a$:
the first term gives $\ip{\tau(V)}{z\jp w}=0$, the other two give $2\sum_a\ip{e_a\jp z}{e_a\jp w}
=2\ip{\sum_aL_{e_a}^2z}{w}$, and the right side is $c(N+2)\ip zw$.

For the second formula write $d_{ijk}=d(e_i,e_j,e_k)$, so that~\eqref{eq:2-polar} reads
\[
  d_{ijm}d_{klm}+d_{ikm}d_{jlm}+d_{ilm}d_{jkm}
    =c(\delta_{ij}\delta_{kl}+\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk})
\]
with summation over $m$. Multiply by $d_{jkp}$ and sum over $j,k$. Interchanging $j,k$ identifies the first
two terms, each the triangle contraction $\Tc(d)_{ilp}=\sum_{j,k,m}d_{ijm}d_{pjk}d_{lkm}$.
For the third, the first formula in~\eqref{eq:2-contractions} gives
$\sum_{j,k}d_{jkm}d_{jkp}=\tfrac{c(N+2)}2\delta_{mp}$.
On the right, $\sum_j d_{jjp}=0$ by harmonicity, leaving $2c\,d_{ilp}$. Hence
$\Tc(d)=\tfrac{c(2-N)}4d$. Since $(L_x)_{jm}=\sum_i x_i d_{ijm}$, the three factors in
$\Tc(d)(x,x,x)$ give $\sum_{j,k,m}(L_x)_{mj}(L_x)_{jk}(L_x)_{km}=\Tr L_x^3$.
\end{proof}

\subsection{Closed summands and the mixed product law}

\begin{definition}\label{def:closed}
A subspace $U\subset V$ is \emph{closed} if $x\jp x\in U$ for every $x\in U$; by polarization this is
$U\jp U\subset U$, that is, $U$ is a subalgebra of the commutative algebra $(V,\jp)$. An \emph{orthogonal
decomposition into closed subspaces} is an orthogonal direct sum $V=U_1\oplus\dots\oplus U_m$ of nonzero
closed subspaces; a \emph{summand} is a member of one, and the decomposition is \emph{proper} if $m\ge2$.
A \emph{plane} is a closed two-dimensional subspace.
\end{definition}

For an orthogonal splitting of $V$, closedness says which terms of the cubic are allowed. Let
$V=U_1\oplus\dots\oplus U_m$ be orthogonal and write $x_i$ for the component of $x$ in $U_i$. Expanding
$d(x,x,x)$ by components, the terms with two entries in one $U_i$ and the third in another $U_j$ are
$3\,d(x_i,x_i,x_j)=3\ip{x_i\jp x_i}{x_j}$. So every $U_i$ is closed exactly when $W$ has no such terms,
that is when
\begin{equation}\label{eq:2-three-field}
  W(x)=\sum_iW(x_i)+6\sum_{i<j<k}d(x_i,x_j,x_k).
\end{equation}
The summands are then coupled only through three-field terms, the terms containing three different
fields. When the $U_i$ are coordinate planes with complex coordinates $z_i$, the three-field term of
$U_i,U_j,U_k$ is
$T_{ijk}(z_i,z_j,z_k)=6\,d(x_i,x_j,x_k)$.

\leannote{formal}{\leandecl{mixedProductLaw}.}
\begin{lemma}[Mixed product law]\label{lem:mixed}
Let $W$ be eikonal with constant $c$ and let $U,U'$ be orthogonal closed subspaces, for instance two
different summands. For $x\in U$ and $y\in U'$,
\[
  x\jp y\perp U\oplus U',\qquad 2\norm{x\jp y}^2=c\norm x^2\norm y^2 .
\]
Consequently, if $U$ and $U'$ are both nonzero, $N\ge\dim U+\dim U'+\max(\dim U,\dim U')$.
\end{lemma}

\begin{proof}
For $u\in U$, $\ip{x\jp y}u=\ip{x\jp u}y=0$ because $x\jp u\in U$; likewise $x\jp y\perp U'$. In the
second identity of Lemma~\ref{lem:2-identities} with $z=y$, the term $\ip{x\jp x}{y\jp y}$ vanishes because
$x\jp x\in U$ and $y\jp y\in U'$, and $\ip xy=0$. For a fixed nonzero $x$ the map $y\mapsto x\jp y$ is
therefore injective from $U'$ into $(U\oplus U')^\perp$, so $N-\dim U-\dim U'\ge\dim U'$; exchanging the
roles gives the inequality.
\end{proof}

So the product of two summands is never zero, and it lands outside both. This separates eikonal cubics from
the orthogonally decomposable cubics studied by Fox, which are sums of cubics on orthogonal subspaces with
no cross terms at all~\cite[\S1, pp.~3--4, after Eq.~(1.4)]{Fox2019Hessian}, so that these subspaces are ideals with zero products
between them. Fox describes an eight-dimensional algebra built from the
affine plane of order three that is the orthogonal sum of four two-dimensional algebras of the type of
Example~\ref{ex:2-plane}, with zero products between them~\cite[Ex.~5.6]{Fox2022Steiner}; by
Lemma~\ref{lem:mixed} its cubic is not eikonal.

At a nonzero idempotent $a$ of the metrized algebra of a cubic minimal cone (a Hsiang algebra, whose product
is six times the cubic product of the same cubic), Tkachev obtains a multiple of $\cos3\phi$ on the unit
circle of each plane spanned by $a$ and a nonzero vector of its Peirce space for $-1$ (the eigenspace of multiplication by $a$), and a scaled cubic
Chebyshev form on the sum of that Peirce space and $\RR a$~\cite[Thms.~2.5 and 5.1(iii), Rem.~5.4]{Tkachev2026Hsiang}.
For orthogonal sums of ideals in Killing-metrized exact commutative algebras, see Fox~\cite[Lemma~2.5]{Fox2020Exact}.

\leannote{formal}{\leandecl{closedPieces_round}.}
\begin{proposition}\label{prop:pieces-round}
Let $W$ be eikonal with constant $c$.
\begin{enumerate}[nosep,label=(\roman*)]
\item On a closed subspace $U$ the restriction of $d$ has the restricted product, and is eikonal with
  constant $c$.
\item Let $V=U_1\oplus\dots\oplus U_m$ be an orthogonal decomposition into closed subspaces. Then $W$ is
  harmonic if and only if every restriction $W|_{U_i}$ is harmonic.
\item If $W$ is harmonic, no summand of such a decomposition is one-dimensional.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For $x,y\in U$ the vector $x\jp y$ lies in $U$, so it is also the product of the restricted form, and
\eqref{eq:2-round} holds on $U$. (ii) With the trace vector $\tau(\cdot)$ of the proof of
Lemma~\ref{lem:2-identities},
computed in an orthonormal basis adapted to the decomposition, $\tau(V)=\sum_i\tau(U_i)$ with $\tau(U_i)\in U_i$
by closedness. These vectors are orthogonal, so $\tau(V)=0$ if and only if every $\tau(U_i)=0$. (iii) By (i) and
(ii) a one-dimensional summand carries a harmonic eikonal cubic; but an eikonal cubic on a one-dimensional space is
$\pm\sqrt c\,t^3$, with nonzero Laplacian.
\end{proof}

Let $\KK'$ range over the same four algebras as $\KK$. A subalgebra of $\Herm\KK$ that contains
$e$ and is isomorphic as a real Jordan algebra to $\Herm{\KK'}$ is called a \emph{copy of} $\Herm{\KK'}$, and a subspace
$U\subset\Hz{\KK}$ a \emph{copy of} $\Hz{\KK'}$ if $\RR e\oplus U$ is a copy of $\Herm{\KK'}$. An \emph{octet} is a closed subspace on which the cubic is,
after a linear isometry, a positive multiple of Cartan's cubic on $\Hz\CC$. The name refers to the
eight-dimensional adjoint representation of $SU(3)$ on $\Hz{\CC}=i\,\mathfrak{su}(3)$ by conjugation. Octets are used from Section~\ref{sec:seven} on, and in the companion.
In the trace form on $\Hz{\KK}$ an octet's positive factor is $1$, since both cubics
have $c=1/6$ and a closed restriction keeps $c$. More generally, let a linear isometry
$\psi\colon U\to\Hz{\KK'}$ carry the cubic of a closed $U\subset\Hz{\KK}$ to the cubic $\tr X^3$.
Then $\psi$ carries the cubic product $\jp$ to $\jp$. Since $x\jb y=\tfrac13\ip xye+x\jp y$
in both algebras, extending $\psi$ by $e\mapsto e$ gives a Jordan isomorphism
$\RR e\oplus U\cong\Herm{\KK'}$.
Conversely, a unital embedding $\Herm{\KK'}\to\Herm{\KK}$ sends a Jordan frame to three nonzero
orthogonal idempotents summing to $e$. By (J2) the eigenvalues of an idempotent are zeros and ones,
so these three traces are positive integers. They sum to $3$, hence each is $1$. Applying (J2) to
an arbitrary element now shows that the embedding preserves the trace, the trace form and the cubic $\tr X^3$.
Thus the octets in $\Hz{\KK}$ are the copies of $\Hz{\CC}$.

\subsection{Notation}\label{sec:2-notation}

Two products occur: the cubic product $x\jp y$ of a cubic on $V$, and the Jordan product $X\jb Y$ of
$\Herm\KK$. Baez and Yokota
write the Jordan product as $X\circ Y$~\cite[\S3]{Baez2001}\,\cite[\S2.1]{Yokota2009Exceptional}; here $\jp$ is never the
Jordan product. A \emph{unit idempotent} of the cubic product is a vector $a$ with $\norm a=1$ and $a\jp a=a$.
The primitive idempotents of a Jordan frame use the Jordan product.
 \section{One plane gives the candidate counts \texorpdfstring{$1$, $4$, $7$, $13$}{1, 4, 7, 13}}\label{sec:peirce}

An eikonal cubic with an orthogonal decomposition into $m$ planes has $m=1$, $4$ or $13$, and for $m=4$ and $m=13$ it is, after rescaling to constant $1$ and a linear isometry,
Cartan's cubic of $\Hz\CC$ or of $\Hz\OO$. Theorem~\ref{thm:cartan} gives the candidate counts $1$, $4$, $7$, $13$ at once. This
section obtains the same list, and the identification with Cartan's cubics, from one plane and Hurwitz's
theorem, which shows where the numbers come from. It also turns planes into frames.
Only the exclusion of seven needs the sum rule. Readers who accept Theorem~\ref{thm:cartan} need only
Theorem~\ref{thm:count}, Lemma~\ref{lem:2b-frames} and Lemma~\ref{lem:2b-gram} on first reading.

The eigenspace argument starts from the quadratic splitting at a maximum in Cartan's proof~\cite[Part~I, \S I, nos.~1--4, pp.~336--339, Eqs.~(3)--(14)]{Cartan1939Isoparametric}. Tkachev starts with the same steps for cubic solutions of the eikonal equation,
harmonic or not~\cite[\S3, Eqs.~(11)--(16)]{Tkachev2010Eiconal}, and the language of Peirce spaces is that
of Tkachev~\cite[Thm.~2.5]{Tkachev2026Hsiang} and, as cited there, of Nadirashvili, Tkachev and Vl\u{a}du\c{t}~\cite[Ch.~6]{NTVBook2014}. The normal form of the cubic used for the
identification is in Appendix~\ref{app:peirce}.

Throughout, $W$ is eikonal with constant $c=1$; dividing $W$ by $\sqrt c$ achieves this without changing
closed subspaces. By Lemma~\ref{lem:2-binary} and Example~\ref{ex:2-plane}, each plane has an orthonormal
complex coordinate $z$ in which the restriction of $W$ is $\re z^3$ and the product on the plane is $z\jp w=\bar z\bar w$. Setting $y=x$ in~\eqref{eq:2-polar}
gives, for every $x\in V$,
\begin{equation}\label{eq:2b-P2}
  L_{x\jp x}+2L_x^2=\norm x^2I+2\,x\ip x\cdot ,
\end{equation}
where $x\ip x\cdot$ is the operator $z\mapsto\ip xz\,x$.

\subsection{Peirce spaces and joint eigenspaces}

In a plane the vectors
with coordinates $z=1,\omega,\omega^2$, $\omega=e^{2\pi i/3}$, are unit idempotents (Section~\ref{sec:2-notation}), since $\bar z^2=z$ there; their sum is
zero.

\leannote{details}{\leandecl{peirceDecomposition}; the identities $3\dim\Vm=N+1$ and $3\dim\Vh=2(N-2)$ in (iii): \leandecl{finrank_exact_of_trace_zero}.}
\begin{lemma}[Peirce decomposition]\label{lem:2b-peirce}
Let $a$ be a unit idempotent.
\begin{enumerate}[nosep,label=(\roman*)]
\item $L_aa=a$, and on $a^\perp$ the operator $L_a$ has no eigenvalues other than $-1$ and $\tfrac12$. So
  $V=\RR a\oplus\Vm\oplus\Vh$, orthogonally, where $\Vm=\ker(L_a+I)$ and $\Vh=\ker(L_a-\tfrac12 I)$.
\item For $\varepsilon_1,\varepsilon_2,\varepsilon_3\in\{\Vm,\Vh\}$, the restriction of $d$ to
  $\varepsilon_1\times\varepsilon_2\times\varepsilon_3$ vanishes unless exactly one $\varepsilon_i$ is $\Vm$.
  Hence $u\jp v=-\ip uv\,a$ for $u,v\in\Vm$, $\Vm\jp\Vh\subset\Vh$, and
  $x\jp y-\tfrac12\ip xy\,a\in\Vm$ for $x,y\in\Vh$.
\item If $\Tr L_a=0$, then $\dim\Vm=(N+1)/3$ and $\dim\Vh=2(N-2)/3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) At $x=a$, \eqref{eq:2b-P2} reads $L_a+2L_a^2=I+2a\ip a\cdot$, so on the invariant subspace $a^\perp$,
$(2L_a-I)(L_a+I)=0$. (ii) For eigenvectors $y,z,w\in a^\perp$ of $L_a$ with eigenvalues $\beta,\gamma,\delta$,
the right side of \eqref{eq:2-polar} at $(a,y,z,w)$ vanishes by orthogonality. The first term on the left is $\ip{L_a y}{z\jp w}=\beta d(y,z,w)$. Thus $(\beta+\gamma+\delta)\,d(y,z,w)=0$, and a sum of three numbers from
$\{-1,\tfrac12\}$ vanishes only for $-1,\tfrac12,\tfrac12$. The Peirce multiplication rules follow by taking components,
using $\ip{x\jp y}a=\ip{L_ax}y$. (iii) $1+\dim\Vm+\dim\Vh=N$ and $\Tr L_a=1-\dim\Vm+\tfrac12\dim\Vh=0$.
\end{proof}

In Tkachev's proof the same eigenvalues appear in the quadratic part of the cubic at a maximum on the unit
sphere~\cite[Eq.~(15), p.~4]{Tkachev2010Eiconal}.
The spaces $\Vm$ and $\Vh$ are the Peirce spaces of the cubic. Tkachev's Peirce decomposition at an
idempotent (for multiplication by $a/6$ in his product)~\cite[Thm.~2.5, Eq.~(2.5)]{Tkachev2026Hsiang} has a fourth space, for the eigenvalue $-\tfrac12$, which
vanishes for eikonal cubics. The Jordan Peirce spaces of a Jordan idempotent carry the eigenvalues $1$,
$\tfrac12$, $0$ instead.

\leannote{formal}{\leandecl{closedPlaneDimensions}.}
\begin{lemma}\label{lem:2b-dims}
Let $V=U_1\oplus\dots\oplus U_m$ be an orthogonal decomposition into planes, and let $a$ be a unit
idempotent of $U_1$. Then $\Tr L_x=0$ for every $x\in V$. Consequently $m\equiv1\pmod3$, and with
$k=2(m-1)/3$, which is even, $\dim\Vm=k+1$, $\dim\Vh=2k$ and $N=3k+2$.
\end{lemma}

\begin{proof}
The cubic of each plane is harmonic (Lemma~\ref{lem:2-binary}), so $W$ is harmonic by
Proposition~\ref{prop:pieces-round}(ii), and harmonicity is $\Tr L_x=\ip x{\tau(V)}=0$. With $N=2m$,
Lemma~\ref{lem:2b-peirce}(iii) shows that $3$ divides $2m+1$ and gives the dimensions.
\end{proof}

A second vector splits $\Vh$. For $v\in\Vm$ let $B_v$ be $\tfrac2{\sqrt3}$ times the restriction of
$L_v$ to $\Vh$; it maps $\Vh$ to itself by Lemma~\ref{lem:2b-peirce}(ii). For a unit idempotent $a$ and a
unit vector $b\in\Vm$, put
\[
  S_1=\Vm\cap b^\perp,\qquad S_2=\{y\in\Vh:B_by=-y\},\qquad S_3=\{y\in\Vh:B_by=y\}.
\]
By Lemma~\ref{lem:2b-slots}(ii) these are the joint eigenspaces of $L_a$ and $L_b$ in $(\RR a\oplus\RR b)^\perp$. In a
plane, the vectors $a,b$ with coordinates $1,i$ are such a pair, since $a\jp b=\bar1\,\bar i=-b$. For
Cartan's cubics and the pair of diagonal matrices in Lemma~\ref{lem:2b-model} the spaces $S_1$, $S_2$, $S_3$ are the off-diagonal positions of a Hermitian matrix,
$\Bigl(\begin{smallmatrix}\cdot&S_3&S_2\\ S_3&\cdot&S_1\\ S_2&S_1&\cdot\end{smallmatrix}\Bigr)$, each taken with its
transposed position.

\leannote{details}{(i) \leandecl{markedPlane_normalForm}; (ii) \leandecl{marked_action_involution}, \leandecl{slots_span_perp}, \leandecl{slots_commute}, \leandecl{scaledHalfAction_isSymmetric}, \leandecl{slots_orthogonal}, \leandecl{slotOne_actions}, \leandecl{slotTwo_actions}, \leandecl{slotThree_actions}; (iii) \leandecl{slotOne_mul_slotTwo}, \leandecl{slotOne_mul_slotThree}, \leandecl{slotProduct_norm}, \leandecl{slotProduct_apply_coe}; (iv) \leandecl{slot_finranks}, \leandecl{slotOne_finrank} (also $k=0$), \leandecl{slot_dimension_of_closed_planes}. All in \texttt{ThirteenPlanes.Peirce}.}
\begin{lemma}[Joint eigenspaces]\label{lem:2b-slots}
Let $a$ be a unit idempotent and $b\in\Vm$ a unit vector.
\begin{enumerate}[nosep,label=(\roman*)]
\item $a\jp b=-b$ and $b\jp b=-a$. So $\RR a\oplus\RR b$ is a plane, and $W(\alpha a+\beta b)=\alpha^3-3\alpha\beta^2$.
\item $B_b$ is a self-adjoint involution of $\Vh$, and $(\RR a\oplus\RR b)^\perp=S_1\oplus S_2\oplus S_3$
  orthogonally. On $S_1$, $S_2$, $S_3$ the operator $L_a$ is $-1$, $\tfrac12$, $\tfrac12$ and the operator
  $L_b$ is $0$, $-\tfrac{\sqrt3}2$, $\tfrac{\sqrt3}2$. In particular $L_a$ and $L_b$ commute on
  $(\RR a\oplus\RR b)^\perp$.
\item For $u\in S_1$, $L_u$ maps $S_2$ into $S_3$ and $S_3$ into $S_2$, and the \emph{orthogonal multiplication}
  $\phi\colon S_1\times S_2\to S_3$, $\phi(u,y)=\tfrac2{\sqrt3}\,u\jp y$, satisfies
  $\norm{\phi(u,y)}=\norm u\norm y$.
\item If $\Tr L_a=0$, then $\dim S_1=(N-2)/3$, and if this number $k$ is positive, the three
  \emph{joint eigenspaces} $S_1,S_2,S_3$ all have dimension $k$. Under the hypotheses of Lemma~\ref{lem:2b-dims} with
  $m>1$, $k=2(m-1)/3\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The decisive step is a Clifford relation: the operators $B_u$ are self-adjoint, and on an orthonormal basis
of $\Vm$ the identity below gives the symmetric Clifford relations of~\cite[Eq.~(2.7)]{Tkachev2026Hsiang}. For $u\in\Vm$ and $y\in\Vh$, \eqref{eq:2b-P2} at $x=u$, with
$u\jp u=-\norm u^2a$, $L_ay=\tfrac12y$ and $\ip uy=0$, gives $2L_u^2y=\tfrac32\norm u^2y$; polarizing in $u$,
\[
  B_uB_v+B_vB_u=2\ip uv\,I\qquad(u,v\in\Vm).
\]
(i) follows from Lemma~\ref{lem:2b-peirce}(ii). For (ii), $B_b$ is self-adjoint and $B_b^2=I$, so $\Vh=S_2\oplus S_3$ orthogonally by the spectral theorem. Together with $\Vm=\RR b\oplus S_1$ this gives the stated orthogonal decomposition, and the eigenvalues of $L_a$ and $L_b=\tfrac{\sqrt3}2B_b$ on $\Vh$ follow from the definitions. On $S_1$, $b\jp u=-\ip bu\,a=0$.

(iii) For $u\in S_1$, $B_u$ anticommutes with $B_b$, so it maps $S_2$ into $S_3$ and $S_3$ into $S_2$. Also $\norm{B_uy}^2=\ip{B_u^2y}y=\norm u^2\norm y^2$.

(iv) Lemma~\ref{lem:2b-peirce}(iii) gives
$\dim S_1=(N-2)/3$ and $\dim S_2+\dim S_3=2k$; for a unit $u\in S_1$ the involution $B_u$ exchanges $S_2$ and
$S_3$, so they have equal dimension. Under Lemma~\ref{lem:2b-dims}, $k=2(m-1)/3$, and $m\equiv1\pmod3$ with
$m>1$ gives $k\ge2$.
\end{proof}

In $\Hz\KK$, with $a$ and $b$ diagonal, the joint eigenspaces are the three off-diagonal positions (the
off-diagonal Jordan Peirce spaces of the diagonal frame). Cartan splits the same
space by the same sign and finds the same norm-composition identity with the three off-diagonal positions permuted cyclically~\cite[p.~339, Eqs.~(11), (13)--(14)]{Cartan1939Isoparametric}. When the three spaces have the same dimension $k$, it is a composition formula of size $[k,k,k]$ in Tkachev's
terminology~\cite[\S2]{Tkachev2010Eiconal}. In his argument the matrices of Eqs.~(17)--(19) form a symmetric
system on a $2k$-dimensional space, and after one generator is diagonalized the others are off-diagonal in
$k$-dimensional blocks~\cite[Prop.~2.1, Eqs.~(18)--(19), Table~1]{Tkachev2010Eiconal}.

\subsection{Hurwitz's theorem, the identification and the count}

Ordinary multiplication gives the case $n=1$. For $n\ge2$, Hurwitz proved that a bilinear map
$\mu\colon\RR^n\times\RR^n\to\RR^n$ with $\norm{\mu(x,y)}=\norm x\norm y$ exists only for
$n=2,4,8$~\cite[p.~309, Eq.~(2), pp.~311--315]{Hurwitz1898}. In this form, Hurwitz's theorem on bilinear maps, it applies to the orthogonal
multiplication directly. For the identification of the cubic the algebra form, Theorem~\ref{thm:hurwitz}, is needed.

\leannote{formal}{\leandecl{CompositionAlgebra.hurwitz_classification}, \leandecl{CompositionAlgebra.finrank_eq_one_or_two_or_four_or_eight}, in the composition-algebra library on which the development builds.}
\begin{quoted}[Hurwitz]\label{thm:hurwitz}
Let $A$ be a nonzero finite-dimensional real algebra with a two-sided unit $1$ and an inner product such that
$\norm{xy}=\norm x\norm y$ for all $x,y\in A$ (a Euclidean composition algebra, or normed division algebra). Then there is an isomorphism of algebras from $A$ onto one of
$\RR$, $\CC$, $\HH$, $\OO$ that is an isometry for their standard inner products. In particular
$\dim A\in\{1,2,4,8\}$.
\end{quoted}

The dimension statement also follows from Hurwitz's theorem on bilinear maps; the identification uses the isomorphism part. Baez
states the whole theorem as the classification of normed division algebras~\cite[Thm.~1 in
\S1.1]{Baez2001}; Springer and Veldkamp prove that every such algebra is obtained from $\RR$ by doubling and so
is one of the four~\cite[Def.~1.2.1, Cor.~1.2.4, Thms.~1.6.2 and 1.7.1]{SpringerVeldkamp2000}. Albert treats the more general setting of real algebras with a
multiplicative norm and states the same classification for the unital case~\cite[p.~495]{Albert1947}.
The treatment here owes much to Baez's survey of the octonions, which
remains the clearest account of these algebras. Baez constructs a unital algebra from a normed triality by choosing unit vectors in two of its three
spaces~\cite[\S2.4]{Baez2001}, the model for the identification that follows.

\leannote{route}{\leandecl{planeCount_one_four_seven_thirteen}: the formal proof builds a unital algebra with multiplicative norm on $S_3$ and applies Theorem~\ref{thm:hurwitz} to it, instead of Hurwitz's theorem on bilinear maps.}
\begin{corollary}\label{cor:2b-four-seven}
Let $W$ be eikonal on $V=\RR^{2m}$, $m\ge1$, with an orthogonal decomposition of $V$ into $m$ planes. Then
$m\in\{1,4,7,13\}$.
\end{corollary}

\begin{proof}
Scale $W$ to constant $1$ and let $m>1$. By Lemmas~\ref{lem:2b-dims} and~\ref{lem:2b-slots}, the joint
eigenspaces of the vectors with coordinates $1,i$ in $U_1$ have a common dimension $k=2(m-1)/3\ge2$. Identifying each with
$\RR^k$ by an isometry turns $\phi$ into a bilinear map $\RR^k\times\RR^k\to\RR^k$ with
$\norm{\phi(u,y)}=\norm u\norm y$, so $k\in\{2,4,8\}$ by Hurwitz's theorem on bilinear maps~\cite{Hurwitz1898}, that is
$m\in\{4,7,13\}$.
\end{proof}

The isomorphism part of Theorem~\ref{thm:hurwitz} gives a linear isometry carrying the cubic to the rescaled Cartan
cubic of Lemma~\ref{lem:2b-model}~\cite[p.~341, Eqs.~(16)--(17)]{Cartan1939Isoparametric} and a pair $(a,b)$ as in Lemma~\ref{lem:2b-slots} to the diagonal pair defined
below. This identification applies to normalized harmonic eikonal cubics of dimension at least three. Write $a'=\tfrac1{\sqrt6}\operatorname{diag}(2,-1,-1)$ and
$b'=\tfrac1{\sqrt2}\operatorname{diag}(0,1,-1)$ in $\Hz\KK$. For $1\le i<j\le3$, the map $\iota_{ij}(p)=(pE_{ij}+\bar pE_{ji})/\sqrt2$ is an isometry onto the Hermitian
matrices supported in positions $(i,j)$ and $(j,i)$. The inner product on $\Hz\KK$ is $\ip XY=\tr(X\jb Y)$,
where $\tr$ is the sum of the diagonal entries.

\leannote{details}{(i) \leandecl{unitIdempotent_of_isMaxOn}; (ii) \leandecl{harmonicRoundCubic_identification}.}
\begin{theorem}[Identification at an idempotent]\label{thm:2b-general}
Let $W$ be a harmonic eikonal cubic with constant $1$ on $V$, with $N\ge3$.
\begin{enumerate}[nosep,label=(\roman*)]
\item Every maximum point of $W$ on the unit sphere is a unit idempotent.
\item Let $a$ be a unit idempotent. Then $\Vm\neq0$ and $N=3k+2$ with $k\in\{1,2,4,8\}$. For every unit
  vector $b\in\Vm$ there is a linear isometry $\Phi$ of $V$ onto $\Hz\KK$, where $\KK$ is the real normed
  division algebra of dimension $k$, with
  \[
    d(x,y,z)=\sqrt6\,\tr\bigl((\Phi x\jb\Phi y)\jb\Phi z\bigr)\qquad(x,y,z\in V),
  \]
  $\Phi a=a'$ and $\Phi b=b'$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The cubic is odd and not zero, since $\norm{x\jp x}=1$ on the unit sphere, so its maximum $W(x_0)$ there is
positive. By Lagrange, $3\,x_0\jp x_0=\nabla W(x_0)=\lambda x_0$ with $\lambda=\ip{x_0}{\nabla W(x_0)}=3W(x_0)>0$,
and $\norm{x_0\jp x_0}=1$ forces $\lambda=3$. This is the first step of Tkachev's
proof~\cite[\S3, p.~4]{Tkachev2010Eiconal}.

(ii) Harmonicity gives $\Tr L_a=0$, so $\dim\Vm=(N+1)/3>0$ by Lemma~\ref{lem:2b-peirce}(iii), and the
joint eigenspaces of $(a,b)$ have dimension $k=(N-2)/3\ge1$ by Lemma~\ref{lem:2b-slots}(iv). In the normal
form~\eqref{eq:2b-normal} every term of $W$ but one depends only on the coordinates $\alpha$, $\beta$ along $a$, $b$ and
on the lengths of the components $u$, $y_2$, $y_3$ in $S_1$, $S_2$, $S_3$, and the remaining term is
$3\sqrt3\,\ip{\phi(u,y_2)}{y_3}$. So it suffices to match $\phi$, by isometries of the three spaces, with the
orthogonal multiplication of the rescaled Cartan cubic.

Fix unit vectors $u_0\in S_1$, $y_0\in S_2$. By Lemma~\ref{lem:2b-slots}(iii), $\phi$ multiplies lengths,
so the maps $u\mapsto\phi(u,y_0)$ and $y\mapsto\phi(u_0,y)$ are linear isometries onto $S_3$.
Thus the rule
\[
  \phi(u,y_0)\cdot\phi(u_0,y)=\phi(u,y)
\]
defines a bilinear product on $S_3$ with multiplicative length. Setting $u=u_0$ shows that
$\phi(u_0,y_0)$ is a left unit, and setting $y=y_0$ shows it is a right unit.
By Hurwitz's theorem (Theorem~\ref{thm:hurwitz}), $k\in\{1,2,4,8\}$ and there is an isometric
isomorphism $\rho_3$ of this algebra onto $\KK$. With $\rho_1(u)=\rho_3\phi(u,y_0)$ and
$\rho_2(y)=\rho_3\phi(u_0,y)$ the isometries $\rho_r\colon S_r\to\KK$ satisfy
$\rho_3\phi(u,y)=\rho_1(u)\rho_2(y)$.

For $W_\KK(X)=\sqrt6\,\tr X^3$, Lemma~\ref{lem:2b-model} gives the orthogonal multiplication
at $(a',b')$ as $\phi_\KK\bigl(\iota_{23}(p),\iota_{13}(q)\bigr)=\iota_{12}(q\bar p)$.
Conjugation reverses products~\cite[\S2.2]{Baez2001}, so taking $p=\rho_1u$ and
$q=\overline{\rho_2y_2}$ gives $q\bar p=\overline{\rho_1(u)\rho_2(y_2)}$.
Define $\Phi$ by $a\mapsto a'$, $b\mapsto b'$ and
\[
  \Phi u=\iota_{23}(\rho_1u),\qquad \Phi y_2=\iota_{13}\bigl(\overline{\rho_2y_2}\bigr),\qquad
  \Phi y_3=\iota_{12}\bigl(\overline{\rho_3y_3}\bigr)
\]
on $S_1$, $S_2$, $S_3$. Since conjugation is an isometry, $\Phi$ maps
$\RR a\oplus\RR b\oplus S_1\oplus S_2\oplus S_3$ isometrically onto the diagonal and the three
off-diagonal positions of $\Hz\KK$. By construction,
\[
  \phi_\KK(\Phi u,\Phi y_2)=\iota_{12}\bigl(\overline{\rho_2y_2}\;\overline{\rho_1u}\bigr)
  =\iota_{12}\bigl(\overline{\rho_3\phi(u,y_2)}\bigr)=\Phi\,\phi(u,y_2).
\]
The normal form~\eqref{eq:2b-normal} holds for both cubics (Lemmas~\ref{lem:2b-normal} and~\ref{lem:2b-model}).
Thus $\Phi$ preserves every term, so $W_\KK(\Phi x)=W(x)$. Both $d$ and
$\sqrt6\,\tr((\Phi x\jb\Phi y)\jb\Phi z)$ are symmetric, the second by (J1), and have the same cubic, so they
agree.
\end{proof}

\leannote{formal}{\leandecl{closedPlaneSystem_identification}.}
\begin{theorem}[Identification from a complete system of planes]\label{thm:2b-ident}
Let $W$ be eikonal with constant $1$ and let $V=U_1\oplus\dots\oplus U_m$ be an orthogonal decomposition into
planes with $m>1$. Let $\KK$ be the real normed division algebra of dimension $k=2(m-1)/3$. There is a linear
isometry $\Phi$ of $V$ onto $\Hz\KK$ with
\[
  W(x)=\sqrt6\,\tr\bigl((\Phi x)^3\bigr)\quad\text{and}\quad
  d(x,y,z)=\sqrt6\,\tr\bigl((\Phi x\jb\Phi y)\jb\Phi z\bigr)
\]
for all $x,y,z\in V$, which maps $U_1$ onto the traceless diagonal matrices. This is the plane case of
Theorem~\ref{thm:2b-general}.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:2b-dims}, $W$ is harmonic and $N=2m\ge8$. The vectors $a,b$ with coordinates $1,i$ in $U_1$
are a unit idempotent and a unit vector of $\Vm$, and Theorem~\ref{thm:2b-general} gives $\Phi$ with
$k=(N-2)/3=2(m-1)/3$. It maps $U_1$ onto the span of $a'$ and $b'$.
\end{proof}

An isometry carrying $d$ to $\sqrt6\,\tr((X\jb Y)\jb Z)$ satisfies
$\Phi(x\jp y)=\sqrt6\,\Phi x\jp\Phi y$. The factor $\sqrt6$ appears because $x\jp y$ on $V$
uses constant $1$, while $\Phi x\jp\Phi y$ is the traceless Jordan product with constant $1/6$.
Thus $\Phi$ maps the planes $U_i$ to pairwise orthogonal planes of $\Hz\KK$.

Cartan's cubic on $\Hz\HH$ contains planes, but seven of them cannot be orthogonal, by the lower bound on shares
in Section~\ref{sec:seven}. To apply that bound, Lemma~\ref{lem:2b-frames} constructs the primitive
Jordan idempotents $p_r$ of trace one from the three unit idempotents $a_r$ of a plane's cubic product.
These $p_r$ give the unique frame of the image plane in Proposition~\ref{prop:frame}.

\leannote{formal}{Frames: \leandecl{realFrame_of_three_unit_idempotents}, \leandecl{complexFrame_of_three_unit_idempotents}, \leandecl{quaternionicFrame_of_three_unit_idempotents}, \leandecl{nativeFrame_of_three_unit_idempotents_of_intertwines}; unbiased: \leandecl{complexFrame_formula_unbiased} and its real, quaternionic and octonionic analogues. For any three unit idempotents with sum $0$.}
\begin{lemma}\label{lem:2b-frames}
Let $\Phi\colon V\to\Hz\KK$ be a linear isometry with $\Phi(x\jp y)=\sqrt6\,\Phi x\jp\Phi y$ for all
$x,y\in V$. Let $U\subset V$ be a plane, with its three unit idempotents $a_1,a_2,a_3$ (so
$a_1+a_2+a_3=0$), and put
$p_r=\tfrac13(e+\sqrt6\,\Phi a_r)$. Then $\{p_1,p_2,p_3\}$ is a Jordan frame of $\Herm\KK$. If $U'\perp U$ is
another plane, with frame $\{p'_1,p'_2,p'_3\}$ obtained in the same way, then the two frames are unbiased,
meaning that $\tr(p_r\jb p'_s)=\tfrac13$ for all $r,s$ (Section~\ref{sec:sum-rule}).
\end{lemma}

\begin{proof}
Put $X_r=\Phi a_r$. Then $\sqrt6\,X_r\jp X_r=X_r$ and $\tr X_r^2=1$, so
$X_r\jb X_r=\tfrac1{\sqrt6}X_r+\tfrac13e$, and expanding gives $p_r\jb p_r=p_r$; the idempotents have trace one, so they are primitive by (J2), and
$p_1+p_2+p_3=e$. Multiplying $p_1+p_2+p_3=e$ by each $p_r$ shows that the three products $p_r\jb p_s$, $r\neq s$,
have pairwise sums zero, so they vanish. For the second frame, $\ip{X_r}{X'_s}=0$ and $\tr X_r=\tr X'_s=0$
give $\tr(p_r\jb p'_s)=\tfrac19\tr e=\tfrac13$.
\end{proof}

\leannote{formal}{\leandecl{planeCount_one_four_thirteen}.}
\begin{theorem}[Count]\label{thm:count}
Let $W$ be an eikonal cubic on $V=\RR^{2m}$, $m\ge1$, with an orthogonal decomposition of $V$ into $m$ planes.
Then $m\in\{1,4,13\}$. The proof uses Hurwitz's theorem, through Corollary~\ref{cor:2b-four-seven} and
Theorem~\ref{thm:2b-ident}, and Corollary~\ref{cor:no-seven}.
\end{theorem}

The exclusion of seven, Corollary~\ref{cor:no-seven}, is proved in Section~\ref{sec:seven} from
Lemmas~\ref{lem:mixed} and~\ref{lem:2b-gram}, Proposition~\ref{prop:frame}, the sum rule, and the normal
form and lower bound of that section. None of these depends on Theorem~\ref{thm:count}.

\begin{proof}
Scale $W$ to constant $1$. By Corollary~\ref{cor:2b-four-seven}, $m\in\{1,4,7,13\}$. Suppose $m=7$. Then
$k=4$, and Theorem~\ref{thm:2b-ident} gives an isometry $\Phi\colon V\to\Hz\HH$ with
$\Phi(x\jp y)=\sqrt6\,\Phi x\jp\Phi y$. By Lemma~\ref{lem:2b-frames} the seven planes give seven pairwise
unbiased frames of $\Herm\HH$. They are distinct, since $\tr(p\jb p)=1\neq\tfrac13$.
Corollary~\ref{cor:no-seven} excludes such a set because the five shares for any pair would each
exceed the required average of $2/5$.
\end{proof}

\subsection{The product space of two planes}

\leannote{formal}{\leandecl{mixedGram}, at any constant $c$, with $\tfrac c2$ in place of $\tfrac12$.}
\begin{lemma}\label{lem:2b-gram}
Let $U,U'$ be orthogonal planes of an eikonal cubic with constant $1$. For $x,x'\in U$ and $y,y'\in U'$,
\[
  \ip{x\jp y}{x'\jp y'}=\tfrac12\ip x{x'}\ip y{y'} .
\]
Give $U\otimes U'$ the tensor product inner product. The linear map $\mathcal M\colon U\otimes U'\to V$,
$x\otimes y\mapsto x\jp y$, satisfies $\mathcal M^*\mathcal M=\tfrac12 I$. Its image $U\jp U'$ is the real span of
the mixed products. This image is four-dimensional and orthogonal to $U$ and $U'$.
\end{lemma}

\begin{proof}
For $x\in U$ the mixed product law (Lemma~\ref{lem:mixed}) gives
$2\norm{x\jp y}^2=\norm x^2\norm y^2$ for $y\in U'$. Polarizing first in $y$ gives
$2\ip{x\jp y}{x\jp y'}=\norm x^2\ip y{y'}$. Polarizing in $x$ and using self-adjointness gives
\[
  \ip{L_{x'}L_xy}{y'}+\ip{L_xL_{x'}y}{y'}=\ip x{x'}\ip y{y'} .
\]
Let $a,b$ have coordinates $1,i$ in $U$. By Lemma~\ref{lem:2b-slots}(ii), $L_a,L_b$ preserve $U^\perp$
and commute there. Since $a,b$ span $U$, both $L_x$ and $L_{x'}$ are linear combinations of this same
commuting pair on $U^\perp$. In particular $L_{x'}L_xy=L_xL_{x'}y$, since $y\in U'\subset U^\perp$.
Each term on the left is therefore half the right side, and the first is $\ip{x\jp y}{x'\jp y'}$.
Orthonormal bases of $U$ and $U'$ thus give four mixed products with Gram matrix $\tfrac12 I_4$,
orthogonal to $U$ and $U'$ by Lemma~\ref{lem:mixed}.
\end{proof}

The mixed product law gives the case $x=x'$, $y=y'$. The diagonal identity also holds for $(z,w)\mapsto zw/\sqrt2$ on
$\CC\times\CC$, whose linearization has two-dimensional image; the commuting of $L_a$ and $L_b$ off the plane makes the image
four-dimensional.
 \section{Planes, frames and the sum rule}\label{sec:sum-rule}

This section identifies the planes of Cartan's cubics with Jordan frames, shows that two orthogonal planes
generate a copy of $\Herm{\CC}$, and proves the sum rule for every eikonal cubic that splits into planes.
Lemmas~\ref{lem:3-phases} and~\ref{lem:3-normal}, which move two unbiased frames to a standard position, can
be skipped on first reading.

\subsection{Planes and frames}

In this subsection and the next, $\KK$ is $\RR$, $\CC$, $\HH$ or
$\OO$, $J=\Herm{\KK}$ and $V=\Hz{\KK}$ carries the trace form, the cubic product $X\jp Y$ (the traceless part of
the Jordan product $X\jb Y$) and the eikonal constant $c=1/6$ of Example~\ref{ex:2-cartan}. For a Jordan frame
$F=\{p_1,p_2,p_3\}$ write $q_a=p_a-\tfrac13e$ for its centered frame elements and
\[
  U_F=\RR q_1+\RR q_2+\RR q_3=\Bigl\{\textstyle\sum_a\lambda_ap_a:\sum_a\lambda_a=0\Bigr\}
\]
for the traceless part of its span, the plane of $F$ (a \emph{frame plane}). In quantum language a frame is a test with three outcomes, and the
state space consists of the elements of trace one in the cone of sums of squares of $J$; for $\KK=\CC$ the frames are
the rank-one projections onto the lines of the orthonormal bases of $\CC^3$. Two frames $F$ and $G=\{p'_1,p'_2,p'_3\}$ are
\emph{unbiased} if $\tr(p_a\jb p'_b)=\tfrac13$ for all $a,b$: each outcome of one test has probability
$1/3$ in every state $p'_b$ in which an outcome of the other is certain. Cohn, Kumar and Minton use the same
term for orthogonal triples of points in the octonionic projective plane, calling their $13$ triples mutually
unbiased bases~\cite[\S8.2, remark after Thm.~8.3, p.~1352]{CohnKumarMinton2013}. Since $\tr(p_a\jb e)=1$ and $\tr e=3$,
\begin{equation}\label{eq:3-centered}
  \ip{q_a}{q'_b}=\tr(p_a\jb p'_b)-\tfrac13,\qquad \ip{q_a}{q_b}=\delta_{ab}-\tfrac13,\qquad
  \sum_aq_a=0 .
\end{equation}
The last two relations give $\sum_a\ip{q_a}x\,q_a=x$ for every $x\in U_F$.

\leannote{formal}{Planes: \leandecl{real_closedPlane_iff_frame}, \leandecl{complex_closedPlane_iff_frame}, \leandecl{quaternionic_closedPlane_iff_frame}, \leandecl{native_closedPlane_iff_frame}; orthogonality: \leandecl{real_framePlane_orthogonal_iff}, \leandecl{complex_framePlane_orthogonal_iff}, \leandecl{centeredPlane_orthogonal_iff}, \leandecl{native_framePlane_orthogonal_iff}.}
\begin{proposition}\label{prop:frame}
A two-dimensional subspace $U\subset V$ is closed if and only if $U=U_F$ for a Jordan frame $F$, and then
$F$ is determined by $U$. Two such planes $U_F$, $U_G$ are orthogonal if and only if $F$ and $G$ are
unbiased.
\end{proposition}

\begin{proof}
The span of a frame is closed under the Jordan product, since $p_a\jb p_b=\delta_{ab}p_a$, so its traceless
part $U_F$ is closed under $\jp$. Conversely let $U$ be a plane. The function $x\mapsto\tr x^3$ is odd
and continuous on the unit circle of $U$, so it vanishes at some unit $x$. By (J2) the eigenvalues of $x$
have sum and product zero, so they are $\lambda,0,-\lambda$ with $\lambda>0$, and
$x=\lambda(p_1-p_3)$ for a frame $\{p_1,p_2,p_3\}$. Then
$x\jp x=\lambda^2(p_1+p_3)-\tfrac23\lambda^2e=\tfrac{\lambda^2}3(p_1-2p_2+p_3)$ lies in $U$, is nonzero, and
is orthogonal to $x$. Both vectors lie in the plane $U_F$, so $U=U_F$. The algebra $\RR e\oplus U_F$ is
the span of $F$, isomorphic to $\RR^3$, and its primitive (minimal nonzero) idempotents for the Jordan
product are exactly $p_1,p_2,p_3$; so $U$
determines $F$. The last statement is the first relation in~\eqref{eq:3-centered}.
\end{proof}

Two orthogonal planes need at least six dimensions. By Lemma~\ref{lem:mixed}, multiplication by
a fixed nonzero vector in one plane sends the other injectively into the orthogonal complement
of both. Since $\Hz{\RR}$ has dimension five, from now on $\KK\neq\RR$.

For an eikonal cubic on a space $V$, an orthogonal decomposition $V=U_1\oplus\dots\oplus U_m$, $m\ge2$, in
which every $U_i$ is a plane is a \emph{complete system of planes}. A set of pairwise unbiased frames is a
complete system when its planes form one. This is the analogue of a complete set of mutually unbiased bases. It
is not a complete system of orthogonal idempotents in the sense of Jordan theory (orthogonal idempotents
summing to $e$; a Jordan frame is one whose idempotents are primitive).

\leannote{formal}{\leandecl{complex_completePlane_count}, \leandecl{quaternionic_completePlane_count}, \leandecl{native_completePlane_count}, for any orthogonal two-dimensional subspaces, without a closedness hypothesis; frames: \leandecl{complex_frameSet_capacity}, \leandecl{quaternionic_frameSet_capacity}, \leandecl{native_frameSet_capacity}.}
\begin{corollary}\label{cor:count}
A complete system of planes of $V$ has $m=(3\dim_\RR\KK+2)/2$ planes,
that is $4$, $7$ or $13$ for $\KK=\CC,\HH,\OO$. Equivalently, a set of pairwise unbiased Jordan frames of $J$ has
at most $m$ members, and a set of $m$ of them is a complete system.
\end{corollary}

\begin{proof}
The planes are two-dimensional, orthogonal and fill $V$, of dimension $3\dim_\RR\KK+2$.
Proposition~\ref{prop:frame} translates planes into frames.
\end{proof}

\subsection{Two orthogonal planes generate a copy of \texorpdfstring{$\Herm{\CC}$}{H3(C)}}

Two unbiased frames can be moved to a standard position (for bases of $\CC^3$, the dephased or standard form
of Brierley, Weigert and Bengtsson~\cite[\S1]{BrierleyWeigertBengtsson2009}). Over $\CC$ and $\HH$, once the
first frame is diagonal, conjugation $X\mapsto\Delta X\Delta^*$ by a diagonal unitary matrix $\Delta$ can carry the
second frame to the Fourier frame of Lemma~\ref{lem:3-normal}. Over $\OO$ such a
conjugation is not an automorphism in general; the automorphisms fixing the diagonal frame pointwise are given by
triality, here the three related actions of $\mathrm{Spin}(8)$ on $\OO$. Following Yokota, write $F_1(a)$, $F_2(a)$, $F_3(a)$, for $a\in\OO$, for the elements of $\Alb$ with
entry $a$ in position $(2,3)$, $(3,1)$, $(1,2)$ respectively, $\bar a$ in the transposed position and zeros
elsewhere~\cite[\S2.1]{Yokota2009Exceptional}.

\leannote{route}{\leandecl{diagonalFrameStabilizer_iff_yokotaTriality}: the maps $\alpha_1,\alpha_2,\alpha_3$ on the three off-diagonal positions, their triality relation and their determinants are derived from the automorphism, instead of quoting Yokota's description of $\mathrm{Spin}(8)$.}
\begin{lemma}\label{lem:3-phases}
The automorphisms of $\Alb$ that fix $E_{11},E_{22},E_{33}$ are exactly the maps $\vartheta_\alpha$ given by
\[
  \vartheta_\alpha\Bigl(\textstyle\sum_i\xi_iE_{ii}+\sum_iF_i(a_i)\Bigr)=\sum_i\xi_iE_{ii}+\sum_iF_i(\alpha_ia_i),
\]
for the triples $\alpha=(\alpha_1,\alpha_2,\alpha_3)\in SO(8)^3$ with
$(\alpha_1a)(\alpha_2b)=\overline{\alpha_3(\overline{ab})}$ for all $a,b\in\OO$.
\end{lemma}

\begin{proof}
Yokota's frame stabilizer acts in the coordinates $F_i(a)$ as in the
display~\cite[Thm.~2.7.1, p.~52]{Yokota2009Exceptional}. Write $\kappa(a)=\bar a$. The corresponding triple in
Yokota's convention for $\mathrm{Spin}(8)$ is $(\alpha_1,\alpha_2,\kappa\alpha_3\kappa)$~\cite[\S1.16,
pp.~28--29, Thm.~1.16.2]{Yokota2009Exceptional}.
\end{proof}

\leannote{route}{(i) \leandecl{complex_normalize_unbiased_pair}, \leandecl{quaternionic_normalize_unbiased_pair}, \leandecl{native_normalize_unbiased_pair}, entries \leandecl{nativeFourier_matrix_entry}, \leandecl{nativeFourier_entry_in_complex_slice}; (ii) \leandecl{native_normalize_two_slots}: the automorphism is composed of explicit automorphisms of $\Alb$, instead of Yokota's transitivity results.}
\begin{lemma}\label{lem:3-normal}
Let $\KK\in\{\CC,\HH,\OO\}$ and let $F,G$ be unbiased Jordan frames of $J$.
\begin{enumerate}[nosep,label=(\roman*)]
\item There are an automorphism $\Psi$ of $J$ and a unit imaginary $u\in\KK$ such that $\Psi(F)$ is the
  diagonal frame and $\Psi(G)$ is the Fourier frame $\{p^{\mathsf F}_0,p^{\mathsf F}_1,p^{\mathsf F}_2\}$,
  $(p^{\mathsf F}_k)_{ij}=\tfrac13\omega_u^{k(i-j)}$, where $\omega_u=-\tfrac12+\tfrac{\sqrt3}2u$. All these
  matrices lie in the subalgebra $\Herm{\CC_u}$, $\CC_u=\RR+\RR u$.
\item Let $x,y\in\OO$ have norm one. There is an automorphism of $\Alb$ fixing the diagonal idempotents and
  sending $xE_{12}+\bar xE_{21}$ to $E_{12}+E_{21}$ and $yE_{23}+\bar yE_{32}$ to $E_{23}+E_{32}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (i) the idempotent equation will determine a third entry once two are known. Part (ii) comes first because it normalizes those two entries over $\OO$.

(ii) In the notation of Lemma~\ref{lem:3-phases} the two given elements are $F_3(x)$ and $F_1(y)$, and
$F_3(1)=E_{12}+E_{21}$, $F_1(1)=E_{23}+E_{32}$. First normalize $y$. The first
components $\beta_1$ of the triples act transitively on unit octonions~\cite[Prop.~1.16.1]{Yokota2009Exceptional}.
Choose a triple $\beta$ with $\beta_1y=1$. The second move must preserve this normalization. For a triple
with $\gamma_1(1)=1$, setting $a=1$ in the relation of Lemma~\ref{lem:3-phases} gives $\gamma_2=\kappa\gamma_3\kappa$. The
possible $\gamma_2$ form Yokota's group $\widetilde B_3$, which acts transitively on the unit
octonions~\cite[\S1.15, Thm.~1.15.1, p.~27]{Yokota2009Exceptional}. The possible $\gamma_3$ therefore form
$\kappa\widetilde B_3\kappa$, which also acts transitively. Choose such a $\gamma$ with
$\gamma_3\beta_3x=1$. Then $\vartheta_\gamma\vartheta_\beta$ fixes the $E_{ii}$ and sends $F_1(y)$ to $F_1(1)$ and
$F_3(x)$ to $F_3(1)$.

(i) By (J3), $F$ may be taken diagonal. Choose $g\in G$. Its diagonal entries are
$g_{ii}=\tr(E_{ii}\jb g)=\tfrac13$ by unbiasedness.
The diagonal entries of $g^2=g$ give $\tfrac19+\norm{g_{ij}}^2+\norm{g_{ik}}^2=\tfrac13$ for each $i$, so
every off-diagonal entry of $3g$ has norm one. Write $x,y,z$ for the entries of $3g$ at $(1,2)$, $(2,3)$,
$(1,3)$. The $(1,3)$ entry of $g^2=g$ reads $(2z+xy)/9=z/3$, so $z=xy$. Thus it suffices to send
$x$ and $y$ to $1$ while fixing $F$. For $\KK=\OO$ let
$\chi$ be the automorphism of (ii); for $\KK=\CC,\HH$ let $\chi$ be conjugation by
$\Delta=\operatorname{diag}(d_1,d_2,d_3)=\operatorname{diag}(1,x,xy)$, which multiplies the $(i,j)$ entry by $d_i$ on the left and $\bar d_j$ on
the right and so sends $x$ and $y$ to $x\bar x=1$ and $xy\,\overline{xy}=1$. In both cases $\chi$ fixes $F$ and
preserves the trace form, so $\chi(g)$ is again an idempotent of trace one unbiased to $F$, now with $x=y=1$;
hence $z=1$ and $\chi(g)=\tfrac13\mathbf 1$, where $\mathbf 1$ is the matrix of ones.

Replace $G$ and $g$ by $\chi(G)$ and $\chi(g)$, and choose $g'\in G$ distinct from $g$. Since
$g=\tfrac13\mathbf 1$, the relation $g\jb g'=0$ says $\mathbf 1g'+g'\mathbf 1=0$. If $r_i$ is the
$i$th row sum of $g'$, the $j$th column sum of $g'$ is $\bar r_j$ by Hermitian symmetry. Thus
$r_i+\bar r_j=0$ for all $i,j$, and the row sums are equal and purely imaginary. Their total is real by
Hermitian symmetry, so each is zero.

Let $a_1,a_2,a_3$ be the entries of $3g'$ at $(1,2),(2,3),(3,1)$, respectively. They have norm one, as
for $g$. The three row sums give
\[
  a_1+\bar a_3=a_2+\bar a_1=a_3+\bar a_2=-1.
\]
The imaginary parts of the three entries agree. Each pair of real parts sums to $-1$, so every real part
is $-\tfrac12$. Unit norm then gives $a_1=a_2=a_3=-\tfrac12+\tfrac{\sqrt3}2u$ for a unit imaginary $u$.
Then $g'=p^{\mathsf F}_k$ for the $k\in\{1,2\}$ with $\omega_u^{-k}=a_1$, and the third idempotent of
$G$ is $e-g-g'=p^{\mathsf F}_{3-k}$. All entries lie in $\CC_u$, which is closed under multiplication
and conjugation.
\end{proof}

Over $\CC$, part (i) is the equivalence of every normalized complex Hadamard matrix of order three to the
Fourier matrix~\cite[\S2.2, Eq.~(6), journal pp.~805--806]{BrierleyWeigertBengtsson2009}. Haagerup, who
classified the complex Hadamard matrices of order five, treats order three as the trivial
case~\cite{Haagerup1996}.

\leannote{formal}{\leandecl{complex_framePair_generated_qutrit}, \leandecl{quaternionic_framePair_generated_qutrit}, \leandecl{native_framePair_generated_qutrit}.}
\begin{proposition}\label{prop:qutrit}
Let $\KK\in\{\CC,\HH,\OO\}$ and let $U_F,U_G$ be orthogonal planes of $V$.
\begin{enumerate}[nosep,label=(\roman*)]
\item The unital subalgebra $A$ of $J$ generated by $F\cup G$ is isomorphic to $\Herm{\CC}$, by an
  isomorphism taking $F$ to the diagonal frame and $G$ to the Fourier frame.
\item Its traceless part is $A^0=U_F\oplus U_G\oplus(U_F\jp U_G)$, orthogonally, where the product space
  $U_F\jp U_G$ is four-dimensional. More precisely, for $x,x'\in U_F$ and $y,y'\in U_G$,
  \begin{equation}\label{eq:3-gram}
    \ip{x\jp y}{x'\jp y'}=\tfrac c2\ip x{x'}\ip y{y'},\qquad c=\tfrac16 .
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Apply the automorphism $\Psi$ of Lemma~\ref{lem:3-normal}(i); automorphisms preserve the trace
(for $\Alb$ by Yokota's Lemma~2.2.1(2)~\cite{Yokota2009Exceptional}), hence the trace form and the products. So $F$ is diagonal, $G$ is the Fourier frame, and the generators of $A$ lie in
the subalgebra $\Herm{\CC_u}\cong\Herm{\CC}$, of dimension nine.

The unit and the two planes span five dimensions of $A$, and the product space of the pair supplies four more.

Identity~\eqref{eq:3-gram} is Lemma~\ref{lem:2b-gram}, scaled from constant $1$ to constant $c$: replacing $W$
by $W/\sqrt c$ divides all products by $\sqrt c$.
So $U_F\jp U_G$ has dimension four; it lies in $V$ and is orthogonal to $U_F$ and $U_G$. It lies in $A$,
since $x\jp y=x\jb y-\tfrac13\ip xye$ and $A$ is a unital subalgebra containing $U_F$ and $U_G$. Hence
$\RR e\oplus U_F\oplus U_G\oplus(U_F\jp U_G)$ is a nine-dimensional subspace of $A$, while $A$ lies in the
nine-dimensional $\Herm{\CC_u}$. So all three coincide, which proves (ii), and (i) follows with
$\CC_u\cong\CC$, $u\mapsto i$.
\end{proof}

\subsection{Shares and the sum rule}

From here on $W$ is any eikonal cubic, with eikonal constant $c$. Fix three pairwise orthogonal planes
$U_i,U_j,U_k$ with orthogonal projections $P_i,P_j,P_k$. Let $Q_{ij}$ be the orthogonal projection onto $U_i\jp U_j$. By Lemma~\ref{lem:2b-gram} applied to $W/\sqrt c$,
the product map $\mathcal M_{ij}\colon U_i\otimes U_j\to V$, $x\otimes y\mapsto x\jp y$, satisfies
$\mathcal M_{ij}^*\mathcal M_{ij}=\tfrac c2I$. Thus $\sqrt{2/c}\,\mathcal M_{ij}$ is an isometry onto
the product space, so $\mathcal M_{ij}\mathcal M_{ij}^*=\tfrac c2Q_{ij}$.

\begin{definition}\label{def:share}
The \emph{share} of $U_k$ on the pair $U_i,U_j$ is
\[
  \sh_{ijk}=\tfrac12\Tr(P_kQ_{ij}),
\]
where $\Tr$ is the trace of operators on $V$.
\end{definition}

Since $U_k$ is a plane, $\Tr(P_kQ_{ij})=\cos^2\theta_1+\cos^2\theta_2$ for the two principal angles
$\theta_1,\theta_2$ between $U_k$ and $U_i\jp U_j$, so the share is the mean of their squared cosines.

\leannote{formal}{(i) \leandecl{shareOfThreePlanes_eq_sum_cubic_sq}, symmetry \leandecl{shareOfThreePlanes_swap_first}, \leandecl{shareOfThreePlanes_swap_last}; (ii) \leandecl{shareOfThreePlanes_eq_sum_complex_coefficients}, the three-field term being $6d$ by \leandecl{threeInputCubic_eq}; (iii) \leandecl{complex_shareOfThreePlanes_eq_frame_trace}, \leandecl{frameShare_eq_frameS}, \leandecl{native_shareOfThreePlanes_eq_frame_trace}.}
\begin{lemma}\label{lem:3-share}
Let $(e_\alpha)$, $(f_\beta)$, $(g_\gamma)$ be orthonormal bases of $U_i,U_j,U_k$.
\begin{enumerate}[nosep,label=(\roman*)]
\item $\sh_{ijk}=\frac1c\sum_{\alpha,\beta,\gamma}d(e_\alpha,f_\beta,g_\gamma)^2$. In particular the share
  is symmetric in $i,j,k$.
\item Let $c=1$ and let $z_i,z_j,z_k$ be complex coordinates on the three planes, orthonormal for the
  Euclidean metric, in which the three-field term of $W$ is
  \[
    -3\re\bigl(a_0\,z_iz_jz_k+a_1\,\bar z_iz_jz_k+a_2\,z_i\bar z_jz_k+a_3\,z_iz_j\bar z_k\bigr).
  \]
  Then $\sh_{ijk}=\norm{a_0}^2+\norm{a_1}^2+\norm{a_2}^2+\norm{a_3}^2$.
\item In $V=\Hz{\KK}$, if the planes are $U_F,U_G,U_H$ with frames $\{p_a\},\{p'_b\},\{p''_h\}$, then
  \[
    \sh_{ijk}=6\sum_{a,b,h}\Bigl(\tr\bigl((p_a\jb p'_b)\jb p''_h\bigr)-\tfrac19\Bigr)^2 .
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) From $\mathcal M_{ij}\mathcal M_{ij}^*=\tfrac c2Q_{ij}$,
$\Tr(P_kQ_{ij})=\tfrac2c\Tr(P_k\mathcal M_{ij}\mathcal M_{ij}^*)=\tfrac2c\sum_{\alpha,\beta}\norm{P_k(e_\alpha\jp f_\beta)}^2$,
and $\ip{e_\alpha\jp f_\beta}{g_\gamma}=d(e_\alpha,f_\beta,g_\gamma)$.

(ii) The term of $W(x)=d(x,x,x)$ with one entry in each plane is $6\,d(x_i,x_j,x_k)$, so
$d(x_i,x_j,x_k)=-\tfrac12\re S$, where $S=\sum_\epsilon a_\epsilon m_\epsilon$ is the sum of the four
monomials with their coefficients. Take the real bases $\{1,i\}$ in each plane. At the eight points
$z_p=i^{t_p}$, $t\in\{0,1\}^3$, the factor in position $p$ of $m_\epsilon$ is $i^{\epsilon_p t_p}$,
with $\epsilon_p=-1$ for a conjugate and $+1$ otherwise. Hence
\[
  \sum_tm_\epsilon\overline{m_\eta}=\prod_p\bigl(1+i^{\epsilon_p-\eta_p}\bigr)=8\delta_{\epsilon\eta},
  \qquad
  \sum_tm_\epsilon m_\eta=\prod_p\bigl(1+i^{\epsilon_p+\eta_p}\bigr)=0 .
\]
The second product vanishes because the four patterns, each with at most one minus sign,
contain no opposite pair. Thus $\sum_t\norm S^2=8\sum_\epsilon\norm{a_\epsilon}^2$ and $\sum_t S^2=0$.
Using $2(\re S)^2=\norm S^2+\re(S^2)$ in (i) gives
$\sh_{ijk}=\tfrac14\sum_t(\re S)^2=\sum_\epsilon\norm{a_\epsilon}^2$.

(iii) Pairing $\sum_a\ip{q_a}x\,q_a=x$ with $x\in U_F$ gives $\sum_a\ip{q_a}x^2=\norm x^2$.
Thus a linear functional on $U_F$ has the same sum of squared values on the three $q_a$ as on an
orthonormal basis. Applying this to one argument of $d$ at a time replaces the bases in (i) by
$(q_a,q'_b,q''_h)$. Expanding $p=q+\tfrac13e$ and using the
orthogonality of the planes and $\tr q=0$ gives
$d(q_a,q'_b,q''_h)=\tr((q_a\jb q'_b)\jb q''_h)=\tr((p_a\jb p'_b)\jb p''_h)-\tfrac19$; and the eikonal constant of
$\Hz{\KK}$ is $1/6$.
\end{proof}

For $\KK=\CC$ or $\HH$ the idempotents of trace one are the rank-one projections. For frames
$p_a=u_au_a^*$, $p'_b=v_bv_b^*$,
$p''_h=w_hw_h^*$, the triple trace in (iii) is
$\tr((p_a\jb p'_b)\jb p''_h)=\re\bigl((u_a^*v_b)(v_b^*w_h)(w_h^*u_a)\bigr)$, for $\KK=\CC$ the real part of a Bargmann
invariant~\cite[\S1.5, Eq.~(8), p.~864]{Bargmann1964}. For $\KK=\HH$, changing the unit representatives
conjugates the product by a unit quaternion and leaves its real part unchanged~\cite[\S6.4, n.~18, p.~868]{Bargmann1964}. So the share is $6$ times the
sum of the squared deviations of these real parts from $1/9$.

For three pairwise unbiased bases of $\CC^d$ with rank-one projections $P_j,Q_k,R_l$, Matolcsi, Matszangosz,
Varga and Weiner define the Hadamard cube with entries $d^{3/2}\Tr(P_jQ_kR_l)$, with $\Tr$ here the matrix trace. It determines the indexed
projections up to conjugation by a common unitary~\cite[Def.~1.1, p.~2, Eqs.~(3.2)--(3.3), p.~5, and Prop.~3.3,
p.~6]{MatolcsiMatszangoszVargaWeiner2025}. For $d=3$ the real parts $\re\Tr(P_jQ_kR_l)$ are
the triple traces above.

\leannote{formal}{\leandecl{planeShare_sum_rule}. Self-contained statement: \leandecl{Challenge.sum_rule}.}
\begin{theorem}[Sum rule]\label{thm:sum-rule}
Let $W$ be an eikonal cubic on $V$ and $V=U_1\oplus\dots\oplus U_m$ an orthogonal decomposition into planes,
$m\ge3$. Every share lies in $[0,1]$, with $\sh_{ijk}=1$ exactly when
$U_k\subset U_i\jp U_j$ and $\sh_{ijk}=0$ exactly when $U_k\perp U_i\jp U_j$, and
\begin{equation}\label{eq:sum-rule}
  \sum_{k\neq i,j}\sh_{ijk}=2\qquad\text{for every pair }i\neq j.
\end{equation}
The total share $\sum_{i<j<k}\sh_{ijk}$ is $m(m-1)/3$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:2b-gram}, $U_i\jp U_j$ has dimension four, and by Lemma~\ref{lem:mixed}
$U_i\jp U_j\subset(U_i\oplus U_j)^\perp=\bigoplus_{k\neq i,j}U_k$, so
$\sum_{k\ne i,j}P_kQ_{ij}=Q_{ij}$, and taking half the trace gives~\eqref{eq:sum-rule}. For an orthonormal
basis $g_1,g_2$ of $U_k$, $\Tr(P_kQ_{ij})=\norm{Q_{ij}g_1}^2+\norm{Q_{ij}g_2}^2$.
Each summand lies in $[0,1]$, attaining $1$ exactly when the vector lies in $U_i\jp U_j$ and $0$ exactly
when it is orthogonal to that space.
Summing~\eqref{eq:sum-rule} over the $\binom m2$ pairs counts each triple three times, by the symmetry in
Lemma~\ref{lem:3-share}(i).
\end{proof}

\leannote{route}{(i) \leandecl{round_planeSystem_at_least_four}; (ii) \leandecl{complex_closedPlaneSystem_four}; (iii) \leandecl{complex_closedPlaneSystem_unitary}, \leandecl{toMatrix_unitaryTraceIsometry}, for $W_4$ \leandecl{tensor_diagonal}, \leandecl{matrixCoordinatePlanes_isClosed}: the formal proof normalizes two frames and shows that the other two planes are determined, instead of quoting Brierley, Weigert and Bengtsson.}
\begin{theorem}\label{thm:four}
\begin{enumerate}[nosep,label=(\roman*)]
\item An eikonal cubic with a proper orthogonal decomposition into planes has at least four of them.
\item Every orthogonal decomposition of $\Hz{\CC}$ into planes has four planes, every share equals $1$, and
  $U_i\jp U_j=U_k\oplus U_l$ for $\{i,j,k,l\}=\{1,2,3,4\}$.
\item Such a decomposition of $\Hz{\CC}$ exists and is unique up to conjugation by a unitary matrix and
  relabelling. The four coordinate planes of $W_4$ in~\eqref{eq:W4} form one.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Two planes cannot fill $V$: their products would have nowhere to go (Lemma~\ref{lem:mixed}). Three
planes would give $\sh_{123}=2$ in~\eqref{eq:sum-rule}, while a share is at most $1$.

(ii) By Corollary~\ref{cor:count} there are four planes. For each pair the two remaining shares are at most
$1$ and add up to $2$, so both equal $1$ and $U_k,U_l\subset U_i\jp U_j$, which has dimension four.

(iii) By Proposition~\ref{prop:frame}, the decomposition gives four pairwise unbiased Jordan frames.
Lemma~\ref{lem:3-normal}(i), whose proof over $\CC$ uses only unitary conjugations, moves any two of them by a unitary conjugation to the frames of the standard and
Fourier bases. Brierley, Weigert and Bengtsson find six rays unbiased to both bases and partition them into two
orthonormal bases in just one way~\cite[\S2.2, Eqs.~(9)--(10), journal p.~806]{BrierleyWeigertBengtsson2009}.
The corresponding projections therefore determine the remaining two frames up to relabelling. The coordinate planes of $W_4$ are closed and orthogonal (Example~\ref{ex:W4}), so they form one.
\end{proof}
 \section{The missing seven}\label{sec:seven}

A complete system of planes in $\Hz{\HH}$ would have
seven planes. For each pair, the shares of the five
other planes would add up to two, an average share of $\tfrac25$. This section proves that every share in
$\Hz{\HH}$ is at least $1-1/\sqrt3\approx0.4226$, so seven pairwise orthogonal planes do not exist.

Let $U_F,U_G$ be orthogonal planes of $V=\Hz{\KK}$, $\KK\in\{\CC,\HH,\OO\}$, with projections $P_F,P_G$. By
Lemmas~\ref{lem:mixed} and~\ref{lem:2b-gram} the sum $O_{FG}=U_F\oplus U_G\oplus(U_F\jp U_G)$ is orthogonal and
eight-dimensional. Proposition~\ref{prop:qutrit} identifies it with the traceless part of the copy of $\Herm{\CC}$ generated by $F\cup G$.
The projection onto this octet is $P_O=P_F+P_G+Q_{FG}$, so for a third plane $U_H$
orthogonal to $U_F$ and $U_G$
\begin{equation}\label{eq:4-octet}
  \sh_{FGH}=\tfrac12\Tr(P_HP_O),
\end{equation}
the mean squared cosine of the principal angles between $U_H$ and the octet. Over $\CC$ the octet is all of $V$
and every share is one. Over $\OO$ a plane can be orthogonal to the octet of a pair, and
Section~\ref{sec:thirteen} has many shares equal to zero. Over $\HH$ a plane can leave the octet, but
only by the amount Theorem~\ref{thm:floor} allows.

\subsection{Bases, frames and the spectral theorem}\label{sec:4-frames}

Let $\HH^3$ be the right quaternionic vector space of columns, with the
quaternion-valued inner product $\langle u,v\rangle=u^*v$. Two
orthonormal bases $(u_a)$ and $(v_b)$ are \emph{mutually unbiased} (unbiased for short) if
$\card{\langle u_a,v_b\rangle}^2=\tfrac13$ for all $a,b$. For a square quaternionic matrix $A$, let
$\tr A=\sum_m\re A_{mm}$. This trace is cyclic because $\re(\alpha\beta)=\re(\beta\alpha)$ for quaternions. On
$\Herm{\HH}$ the Jordan product is $x\jb y=\tfrac12(xy+yx)$ and the trace form is $\ip{x}{y}=\tr(xy)$, as in
Example~\ref{ex:2-cartan}.

An orthonormal basis $(u_a)$ gives the Jordan frame $p_a=u_au_a^*$. For unit vectors $u,v$ one has
$\tr(uu^*vv^*)=\card{\langle u,v\rangle}^2$, so two bases are unbiased exactly when their
frames are, that is, by Proposition~\ref{prop:frame}, when their planes are orthogonal. The share of three pairwise unbiased bases is the share of these three frame planes. A unitary $g$
($g^*g=1$, an element of the compact symplectic group $\Sp(3)$) acts by $x\mapsto gxg^*$, which preserves the
trace and the Jordan product and so preserves planes, product spaces and shares. A right subspace of $\HH^3$ is
one closed under right multiplication by quaternions; by Gram--Schmidt it has an orthonormal basis.

\leannote{route}{\leandecl{QuaternionicMUB.spectralTheorem}: the formal proof takes an eigenvector of the real-linear operator induced by $x$ on $S$ and splits off its quaternionic line by induction, instead of citing the quaternionic spectral theorem.}
\begin{lemma}[Spectral theorem]\label{lem:4-spectral}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Let $S\subset\HH^3$ be a right subspace and $x\in\Herm{\HH}$ with $xS\subset S$. Then $S$ has an
  orthonormal basis of vectors $u$ with $xu=u\lambda$, $\lambda\in\RR$. For $S=\HH^3$ this gives
  $x=\sum_a\lambda_au_au_a^*$ for an orthonormal basis $(u_a)$.
\item Two commuting matrices $x,y\in\Herm{\HH}$ have a common orthonormal basis of eigenvectors with real
  eigenvalues.
\item Every frame of $\Herm{\HH}$ is $(u_au_a^*)_a$ for an orthonormal basis $(u_a)$ of $\HH^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) In an orthonormal basis of $S$ the restriction of $x$ is a quaternionic Hermitian matrix, and the
spectral theorem for such matrices~\cite[Cor.~2.6, p.~9]{Loring2012}\,\cite[Cor.~6.2, p.~41]{Zhang1997}
gives the eigenbasis. Rodman states the same theorem~\cite[Thm.~5.3.6, as cited in Mac\'ias-Virg\'os, Pereira-S\'aez and Tarr\'io-Tobar, arXiv:2012.03621, \S3.1]{Rodman2014}. For $S=\HH^3$ the matrix $g$ of columns $u_a$ is unitary and $xg=g\Dg(\lambda_a)$.

(ii) Eigenspaces of $x$ for distinct real eigenvalues are orthogonal right subspaces, they span $\HH^3$ by (i),
and $y$ preserves each of them. Apply (i) to $y$ on each.

(iii) By (i) an idempotent of trace one is $uu^*$ for a unit vector $u$, and two orthogonal such idempotents
$uu^*,vv^*$ have $\card{\langle u,v\rangle}^2=\tr(uu^*\jb vv^*)=0$.
\end{proof}

\subsection{The normal form of three unbiased bases}\label{sec:4-normal}

Fix unit imaginary quaternions $i,j$ with $ij=-ji$, write $\HH=\CC\oplus\CC j$ with $\CC=\RR+\RR i$, and put
$\omega=e^{2\pi i/3}$ and $\Fhat=\tfrac1{\sqrt3}(\omega^{mk})_{m,k=0}^2$, the Fourier matrix. Quaternions are
written $a+bj$ with $a,b\in\CC$. The columns of a unitary matrix form an orthonormal basis. For a square quaternionic matrix, $g^*g=1$ makes $g$ injective as a real linear map, hence surjective, so $gg^*=1$. A column phase, right
multiplication of a column by a unit quaternion, does not change its projection. Two ordered triples of
bases are \emph{equivalent} if one common left unitary and independent column phases and permutations
carry each basis of one to the corresponding basis of the other.
Equivalent triples have the same frames up to a unitary, hence the same share. In the normal form of
Lemma~\ref{lem:4-normal} the third basis is given by three unit quaternions $q_m=a_m+b_mj$; the share depends only
on the numbers $\card{a_m}^2-\card{b_m}^2$ (Lemma~\ref{lem:4-share}), and the two conditions for unbiasedness, one
on the $a_m$ and one on the $b_m$, bound it from below (Theorem~\ref{thm:floor}).

\leannote{route}{\leandecl{quaternionicNormalForm_withPermutations}, with \leandecl{fourierBasis_entry} for $\Fhat$: the formal proof dephases directly, with no reordering of columns, instead of citing the normal form of Hadamard matrices.}
\begin{lemma}[Normal form]\label{lem:4-normal}
Every ordered triple of pairwise unbiased bases of $\HH^3$ is equivalent to the columns of
\begin{equation}\label{eq:4-normal}
  1,\qquad \Fhat,\qquad \Dg(q_0,q_1,q_2)\,\Fhat
\end{equation}
for unit quaternions $q_m=a_m+b_mj$, $a_m,b_m\in\CC$. Conversely, \eqref{eq:4-normal} is an unbiased
triple exactly when
\begin{equation}\label{eq:4-auto}
  a_1\bar a_0+a_0\bar a_2+a_2\bar a_1=0,\qquad b_1\bar b_0+b_0\bar b_2+b_2\bar b_1=0 .
\end{equation}
\end{lemma}

Chterental and {\DJ}okovi\'c put the first two bases in the form $1$, $\Fhat$ and describe the third in six
families~\cite[Thm.~5.4, pp.~24--25]{ChterentalDokovic2007}. Their proof rests on the fact, obtained by
making the first row and column equal to one (dephasing), that every quaternionic Hadamard matrix of order three, a $3\times3$ matrix $H$ with entries of
modulus one and $H^*H=3\cdot1$, is equivalent to $\sqrt3\Fhat$, where equivalence of matrices allows multiplication on both
sides by products of permutation and diagonal unitary matrices~\cite[Introduction, p.~2, and \S4,
p.~15]{ChterentalDokovic2007}. Higginbotham and Worley carry out
the dephasing in full~\cite[\S3.2, Thms.~3 and~4, pp.~4--6]{HigginbothamWorley2022}. For complex entries the
fact is treated by Tadej and \.Zyczkowski and by Brierley, Weigert and
Bengtsson~\cite[\S5.3, p.~17]{TadejZyczkowski2006}\,\cite[\S2.2, Eq.~(6), journal pp.~805--806]{BrierleyWeigertBengtsson2009},
and Haagerup treats it as the trivial case of his classification~\cite{Haagerup1996}. Condition~\eqref{eq:4-auto} is the form of the unbiasedness condition used
here.

\begin{proof}
The cited equivalence also reorders rows, and the proof uses the normal form with a diagonal factor on the
left. Every permutation of $\FF_3$ is $m\mapsto am+b$ with $a\ne0$, and $\omega^{(am+b)k}=\omega^{bk}\omega^{m(ak)}$, so permuting the rows of $\Fhat$
amounts to permuting and rephasing its columns. Hence every quaternionic Hadamard matrix of order three is
$D\sqrt3\Fhat N$ with $D$ diagonal unitary and $N$ monomial unitary (a permutation matrix times a diagonal unitary matrix).

Let the triple be the columns of unitary matrices $M_1,M_2,M_3$. The unitary $M_1^*$ turns them into $1$,
$M_1^*M_2$ and $M_1^*M_3$, the last two with entries of modulus $1/\sqrt3$. If
$\sqrt3M_1^*M_2=D\sqrt3\Fhat N$, apply $D^{-1}$ to all three bases. Right multiplication by $D$ restores the
first matrix to $1$, and right multiplication by $N^{-1}$ turns the second into $\Fhat$. Write
$D^{-1}M_1^*M_3=\Dg(q_0,q_1,q_2)\Fhat N_3$ with $\card{q_m}=1$.
Right multiplication by $N_3^{-1}$ gives the third matrix in~\eqref{eq:4-normal}.

Every entry of $\Fhat$ and of $\Dg(q)\Fhat$ has modulus $1/\sqrt3$, so the first basis is unbiased to the other two.
For the condition, let $g_l$ and $h_k$ be the $l$-th column of $\Fhat$ and the $k$-th column of
$\Dg(q)\Fhat$. Since $jz=\bar zj$ for $z\in\CC$,
\begin{align*}
  3\langle g_l,h_k\rangle&=\sum_m\omega^{-ml}q_m\omega^{mk}=\hat a(k-l)+\hat b(-k-l)\,j,\\
  \hat a(t)&=\sum_ma_m\omega^{mt},\qquad \hat b(t)=\sum_mb_m\omega^{mt}.
\end{align*}
So $9\card{\langle g_l,h_k\rangle}^2=\card{\hat a(k-l)}^2+\card{\hat b(-k-l)}^2$. The map
$(l,k)\mapsto(k-l,-k-l)$ is a bijection of $\FF_3^2$ since its determinant is $2$. The arguments $k-l$ and $-k-l$ therefore vary independently. Holding either argument fixed shows that the triple is unbiased exactly
when $\card{\hat a}^2$ and $\card{\hat b}^2$ are constant with constants summing to $3$. The sum is
automatic, since $\sum_t\card{\hat a(t)}^2+\card{\hat b(t)}^2=3\sum_m\card{q_m}^2=9$. Finally
$\card{\hat a(t)}^2=\sum_m\card{a_m}^2+2\re\bigl(\gamma\,\omega^t\bigr)$ with
$\gamma=a_1\bar a_0+a_2\bar a_1+a_0\bar a_2$, which is constant in $t$ exactly when $\gamma=0$. The same holds for
$\hat b$.
\end{proof}

Put $x_m=\card{a_m}^2$, $y_m=\card{b_m}^2$ and $z_m=x_m-y_m\in[-1,1]$, so that $x_m=\tfrac12(1+z_m)$ and
$y_m=\tfrac12(1-z_m)$. The numbers $z_m$ compare the $\CC$-part and the
$\CC j$-part of $q_m$ and are called the \emph{balances} of the $q_m$. Write
\[
  \sigma_1=z_0+z_1+z_2,\qquad \sigma_2=z_0z_1+z_1z_2+z_2z_0,\qquad \sigma_3=z_0z_1z_2
\]
for the elementary symmetric functions of $z$.

\leannote{route}{\leandecl{quaternionicNormalFormShare}: the formal proof sums the squared centered triple traces of Lemma~\ref{lem:3-share}(iii) over the $27$ triples, instead of projecting onto the octet of the pair.}
\begin{lemma}[The share in the normal form]\label{lem:4-share}
For unit quaternions $q_m$ satisfying \eqref{eq:4-auto}, the triple \eqref{eq:4-normal} has share
\begin{equation}\label{eq:4-share}
  \sh=\tfrac13\sum_{m<n}\bigl(x_mx_n+y_my_n\bigr)=\frac{3+\sigma_2}6 .
\end{equation}
\end{lemma}

\begin{proof}
The calculation uses~\eqref{eq:4-auto} only to ensure that the bases are pairwise unbiased (Lemma~\ref{lem:4-normal}), so their frames $F,G,H$ have pairwise orthogonal planes. The first two frames $F,G$ are complex, so their eight-dimensional
octet $O_{FG}$ is all of $\Hz{\CC}$. Let $\pi\colon\Herm{\HH}\to\Herm{\CC}$ take the
$\CC$-part of each entry. This map preserves the trace. If $x\in\Herm{\CC}$ and $\pi(y)=0$, the diagonal
entries of $xy$ lie in $\CC j$, so $\ip xy=0$. Thus $\pi$ is the orthogonal projection onto $\Herm{\CC}$,
and $P_O=\pi$ on $V$.

Write $r_k=p_k-\tfrac13e$ for the centered elements of the third frame $H$. By the identity after~\eqref{eq:3-centered},
$P_H=\sum_kr_k\ip{r_k}\cdot$, since the sum acts as the identity on $U_H$ and vanishes on $U_H^\perp$.
Each term of $\Tr(P_H\pi)$ therefore gives $\ip{r_k}{\pi(r_k)}=\norm{\pi(r_k)}^2$.
By~\eqref{eq:4-octet}, with $\pi(e)=e$ and $\tr\pi(p_k)=1$,
\[
  \sh=\tfrac12\Tr(P_H\pi)=\tfrac12\sum_k\norm{\pi(r_k)}^2=\tfrac12\sum_k\Bigl(\norm{\pi(p_k)}^2-\tfrac13\Bigr).
\]
In $\norm{\pi(p_k)}^2$, the sum of squared entry moduli, the three diagonal entries $\tfrac13$
account for the $\tfrac13$ subtracted here. For $m\ne n$ the entry $(m,n)$ of $p_k$ is $\tfrac13q_m\omega^{(m-n)k}\bar q_n$.
Since $\bar q_n=\bar a_n-j\bar b_n$ and $j\zeta j=-\bar\zeta$ for $\zeta\in\CC$, the $\CC$-part of
$q_m\zeta\bar q_n$ is $a_m\bar a_n\zeta+b_m\bar b_n\bar\zeta$. Hence
\[
  9\,\card{\pi(p_k)_{mn}}^2=x_mx_n+y_my_n+2\re\bigl(a_m\bar a_nb_n\bar b_m\,\omega^{2(m-n)k}\bigr),
\]
and the last term sums to zero over $k\in\FF_3$ because $\sum_k\omega^{2(m-n)k}=0$ for $m\ne n$. Hence
$\sh=\tfrac1{18}\sum_{m\neq n}3(x_mx_n+y_my_n)=\tfrac13\sum_{m<n}(x_mx_n+y_my_n)$. Finally
$x_mx_n+y_my_n=\tfrac12(1+z_mz_n)$, and summing over the three pairs gives $(3+\sigma_2)/6$.
\end{proof}

The function $\sigma_2$ is affine in each $z_m$ separately, so its minimum over the cube $[-1,1]^3$ is
attained at a vertex, where $\sigma_2$ is $-1$ or $3$. Hence $\sh\ge\tfrac13$ for every pairwise unbiased triple, by
\eqref{eq:4-share} alone. This is below the average of $\tfrac25$ that seven planes need, and the two
conditions~\eqref{eq:4-auto} raise it.

\subsection{The quaternionic lower bound}\label{sec:4-floor}

\leannote{details}{\leandecl{quaternionicFloor}, with \leandecl{attainmentPhases_formula} for \eqref{eq:4-attain}; normal forms with reordered columns: \leandecl{quaternionicFloor_equality_withPermutations}, which also gives the converse. Self-contained statement: \leandecl{Challenge.Quaternionic.quaternionicLowerBound}.}
\begin{theorem}[The quaternionic lower bound]\label{thm:floor}
Every three pairwise unbiased bases of $\HH^3$ have share
\begin{equation}\label{eq:floor}
  \sh\ \ge\ 1-\frac1{\sqrt3}.
\end{equation}
Equality holds for the triple \eqref{eq:4-normal} with the quaternions $q_m$ of
\eqref{eq:4-attain} below. In every case of equality, for every normal form \eqref{eq:4-normal} of the triple, the numbers
$(z_0,z_1,z_2)$ are, up to order,
$(\mu,0,-\mu)$ with $\mu^2=2\sqrt3-3$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:4-normal} the triple has a representative of the form \eqref{eq:4-normal} satisfying \eqref{eq:4-auto}, with the same share. Since $\sh=(3+\sigma_2)/6$ by \eqref{eq:4-share}, it suffices to show $\sigma_2\ge3-2\sqrt3$.
Each of the two conditions~\eqref{eq:4-auto} says that three complex numbers add to zero, so their moduli are the
side lengths of a triangle, and by Heron's formula the squared area of a triangle is a quartic form: in the
$\card{a_m}^2$ for the first condition, in the $\card{b_m}^2$ for the second. Written in the balances
$z_m\in[-1,1]$, the two inequalities that result bound $\sigma_2$ from below, and the share depends only on $\sigma_2$.

For $\xi_0,\xi_1,\xi_2\ge0$ put
\[
  \Delta(\xi)=4\sigma_1(\xi)\sigma_3(\xi)-\sigma_2(\xi)^2
  =2\xi_0\xi_1\xi_2(\xi_0+\xi_1+\xi_2)-(\xi_0^2\xi_1^2+\xi_1^2\xi_2^2+\xi_2^2\xi_0^2),
\]
with $\sigma_k(\xi)$ the elementary symmetric functions of $\xi$. If $\ell_0,\ell_1,\ell_2$ are the side lengths
of a possibly degenerate triangle of area $\mathcal A$, Heron's formula gives
$16\mathcal A^2=2\sum_{m<n}\ell_m^2\ell_n^2-\sum_m\ell_m^4$. The three terms of the first sum in
\eqref{eq:4-auto} add to zero, so their moduli $\sqrt{x_1x_0}$, $\sqrt{x_0x_2}$, $\sqrt{x_2x_1}$ are the
side lengths of such a triangle. Substituting these lengths gives $16\mathcal A^2=\Delta(x)$. The second
sum gives $\Delta(y)$ in the same way. Hence
\[
  \Delta_+=\Delta\bigl(\tfrac{1+z_0}2,\tfrac{1+z_1}2,\tfrac{1+z_2}2\bigr)\ge0,\qquad
  \Delta_-=\Delta\bigl(\tfrac{1-z_0}2,\tfrac{1-z_1}2,\tfrac{1-z_2}2\bigr)\ge0 .
\]
Writing $\sigma_k$ for $\sigma_k(z)$, the substitution $\xi_m=\tfrac12(1\pm z_m)$, for which
$\sigma_1(\xi)=\tfrac12(3\pm\sigma_1)$, $\sigma_2(\xi)=\tfrac14(3\pm2\sigma_1+\sigma_2)$ and
$\sigma_3(\xi)=\tfrac18(1\pm\sigma_1+\sigma_2\pm\sigma_3)$ with the signs taken together, and a direct expansion give
\begin{equation}\label{eq:4-heron}
  16\Delta_\pm=4\sigma_1\sigma_3-\sigma_2^2+6\sigma_2+3\pm4(\sigma_1+3\sigma_3).
\end{equation}
To bound $\sigma_2$, take the smaller of the two
expressions in~\eqref{eq:4-heron}. It is nonnegative, so
$4\sigma_1\sigma_3-\sigma_2^2+6\sigma_2+3\ge4\card{\sigma_1+3\sigma_3}$. Thus
\begin{equation}\label{eq:4-quadratic}
  \sigma_2^2-6\sigma_2-3\ \le\ 4\bigl(\sigma_1\sigma_3-\card{\sigma_1+3\sigma_3}\bigr)\ \le\ 0 .
\end{equation}
For the second inequality, there is nothing to prove if $\sigma_1\sigma_3\le0$. If $\sigma_1\sigma_3>0$, then
$\sigma_1$ and $\sigma_3$ have the same sign, $\card{\sigma_1+3\sigma_3}=\card{\sigma_1}+3\card{\sigma_3}$, and
$\sigma_1\sigma_3-\card{\sigma_1+3\sigma_3}=\card{\sigma_1}(\card{\sigma_3}-1)-3\card{\sigma_3}<0$ because
$0<\card{\sigma_3}\le1$. The roots of $\sigma_2^2-6\sigma_2-3$ are $3\pm2\sqrt3$, so $\sigma_2\ge3-2\sqrt3$, and
Lemma~\ref{lem:4-share} gives $\sh\ge(6-2\sqrt3)/6=1-1/\sqrt3$.

Equality forces both triangles to be degenerate. In an equality case, $\sigma_2^2-6\sigma_2-3=0$, so both
inequalities in~\eqref{eq:4-quadratic} are equalities. The argument above shows $\sigma_1\sigma_3\le0$, and
then $\sigma_1\sigma_3=0$ and $\sigma_1+3\sigma_3=0$, so $\sigma_1=\sigma_3=0$. One $z_m$ vanishes, the
other two are opposite, and $\sigma_2=-\mu^2=3-2\sqrt3$. Substitution in~\eqref{eq:4-heron} gives
$\Delta_+=\Delta_-=0$.

The three terms of each sum in~\eqref{eq:4-auto} are therefore real multiples of one complex number.
To attain equality, take all six to be real multiples of $\omega^2$. Choose
$\card{a_m}^2=\tfrac12(1+z_m)$ and $\card{b_m}^2=\tfrac12(1-z_m)$ at $z=(\mu,0,-\mu)$ with $\mu>0$.
Let $\rho=3^{1/4}$ and
\[
  A=\tfrac12\Bigl(\rho+\tfrac{\rho^2-1}{\sqrt2}\Bigr),\qquad
  C=\tfrac12\Bigl(\rho-\tfrac{\rho^2-1}{\sqrt2}\Bigr),\qquad B_0=\tfrac1{\sqrt2}.
\]
Then $A^2+C^2=\tfrac14\bigl(\rho^4+1\bigr)=1$ and $AC=\tfrac14\bigl(\rho^2-\tfrac12(\rho^2-1)^2\bigr)=\tfrac12(\sqrt3-1)=B_0(A-C)$.
Take
\begin{equation}\label{eq:4-attain}
  q_0=A+Cj,\qquad q_1=\omega^2B_0(1-j),\qquad q_2=-\omega(C+Aj).
\end{equation}
These are unit quaternions, with $a=(A,\omega^2B_0,-\omega C)$ and $b=(C,-\omega^2B_0,-\omega A)$. The two
sums in \eqref{eq:4-auto} are $\omega^2(AB_0-AC-CB_0)$ and $\omega^2(-B_0C-AC+AB_0)$, both zero, so
Lemma~\ref{lem:4-normal} gives an unbiased triple. Its balances are $z=(A^2-C^2,0,C^2-A^2)$, and
$(A^2-C^2)^2=\rho^2(\rho^2-1)^2/2=2\sqrt3-3$. So $\sigma_2=3-2\sqrt3$ and equality holds.
\end{proof}

\begin{center}
\begin{minipage}{0.8\linewidth}\centering
\begin{tikzpicture}[x=3cm,y=3cm,line width=0.8pt,line cap=butt]
\tikzset{first/.style={},second/.style={dash pattern=on 3pt off 1.6pt},
  dot/.style={circle,fill=black,inner sep=0pt,minimum size=4pt},
  sq/.style={rectangle,draw=black,line width=0.6pt,inner sep=0pt,minimum size=7pt}}
\begin{scope}
\draw[first] (0,0)--(-0.5,0.866025);
\fill[shift={(-0.250000,0.433013)},rotate=120] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\draw[first] (-0.5,0.866025)--(-1,0);
\fill[shift={(-0.750000,0.433013)},rotate=-120] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\draw[first] (-1,0)--(0,0);
\fill[shift={(-0.500000,0.000000)},rotate=0] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\node[dot] at (0,0) {}; \node[dot] at (-0.5,0.866025) {}; \node[dot] at (-1,0) {};
\node[sq] at (0,0) {};
\node[right=3pt,font=\small] at (-0.25,0.45) {$\omega$};
\node[left=3pt,font=\small] at (-0.75,0.45) {$\omega^2$};
\node[below=2pt,font=\small] at (-0.5,0) {$1$};
\end{scope}
\begin{scope}[shift={(1.35,0.433)}]
\draw[first] (-0.017321,0.010000)--(-0.341479,-0.551457);
\fill[shift={(-0.218298,-0.338103)},rotate=-120] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\draw[first] (-0.306837,-0.571457)--(-0.123824,-0.254470);
\fill[shift={(-0.215331,-0.412963)},rotate=60] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\draw[first] (-0.123824,-0.254470)--(0.017321,-0.010000);
\fill[shift={(-0.053252,-0.132235)},rotate=60] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\draw[second] (-0.017321,0.010000)--(0.123824,0.254470);
\fill[shift={(0.053252,0.132235)},rotate=60] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\draw[second] (0.123824,0.254470)--(0.306837,0.571457);
\fill[shift={(0.215331,0.412963)},rotate=60] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\draw[second] (0.341479,0.551457)--(0.017321,-0.010000);
\fill[shift={(0.218298,0.338103)},rotate=-120] (2.8pt,0pt)--(-2.8pt,1.7pt)--(-2.8pt,-1.7pt)--cycle;
\node[dot] at (0,0) {}; \node[dot] at (-0.324158,-0.561457) {}; \node[dot] at (-0.141145,-0.244470) {};
\node[sq] at (0,0) {}; \node[sq] at (0.141145,0.244470) {}; \node[sq] at (0.324158,0.561457) {};
\node[left=4pt,font=\small] at (-0.162,-0.27) {$AB_0$};
\node[right=6pt,font=\small] at (-0.232,-0.418) {$AC$};
\node[right=6pt,font=\small] at (-0.07,-0.137) {$CB_0$};
\node[left=4pt,font=\small] at (0.0706,0.137) {$CB_0$};
\node[left=4pt,font=\small] at (0.2327,0.418) {$AC$};
\node[right=6pt,font=\small] at (0.162,0.266) {$AB_0$};
\end{scope}
\node[font=\small] at (-0.5,-0.38) {$\sh=1$};
\node[font=\small] at (1.35,-0.38) {$\sh=1-1/\sqrt3$};
\end{tikzpicture}

\smallskip
\begin{minipage}{\linewidth}\small The terms of the two sums in~\eqref{eq:4-auto}, placed head to tail: first sum solid with
filled circles, second sum dashed with open squares. Left, complex $q_m$, with $a=(1,\omega,\omega)$ and $b_m=0$: the first
sum gives an equilateral triangle of side $1$, and the terms of the second are zero. Right, the
example~\eqref{eq:4-attain}: both triangles are degenerate, with $AB_0=AC+CB_0$, and a side that runs
back along another is drawn beside it. The labels are the terms at the left and their moduli at the right.
\end{minipage}
\end{minipage}
\end{center}

The proof uses only a presentation of the triple in the form \eqref{eq:4-normal} with \eqref{eq:4-auto}, so the
description of equality holds for every such presentation. It holds for every ordering of the three bases as
well, since the share is symmetric (Lemma~\ref{lem:3-share}(i)) and Lemma~\ref{lem:4-normal} gives a normal
form of the reordered triple.

\subsection{At most five unbiased bases in \texorpdfstring{$\HH^3$}{H3}}\label{sec:4-consequences}

\leannote{formal}{\leandecl{quaternionicNoSeven}.}
\begin{corollary}\label{cor:no-seven}
The algebra $\Herm{\HH}$ contains no seven pairwise unbiased Jordan frames. Equivalently, $\HH^3$ contains no seven
pairwise unbiased orthonormal bases, and $\Hz{\HH}$ contains no seven pairwise orthogonal planes: the
cubic of $\Hz{\HH}$ has no orthogonal decomposition into closed subspaces of dimension two.
\end{corollary}

\begin{proof}
Frames are the frames of orthonormal bases (Lemma~\ref{lem:4-spectral}(iii)), and planes are frame planes,
orthogonal exactly when the frames are unbiased (Proposition~\ref{prop:frame}); this gives the equivalent
forms. Fix two of seven pairwise unbiased frames, $F$ and $G$. The seven planes would fill
the $14$-dimensional $\Hz{\HH}$, so the projections of the other five would sum to $1-P_F-P_G$.
The octet contains both planes and has dimension eight, so by~\eqref{eq:4-octet} the five shares
sum to $\tfrac12\Tr((1-P_F-P_G)P_O)=\tfrac12(8-2-2)=2$, as in Theorem~\ref{thm:sum-rule}.
Yet each share is at least $1-1/\sqrt3$ by Theorem~\ref{thm:floor}, and $5-5/\sqrt3$ exceeds $2$
because $3\sqrt3>5$.
\end{proof}

For a complete set of $d+1$ unbiased bases of $\CC^d$ the corresponding identity with a unit vector $x$ in
place of a plane is $\sum_y\card{\langle x,y\rangle}^4=2$, the sum over all $d(d+1)$ basis vectors $y$. It
follows from the theorem of Klappenecker and R\"otteler that such a set is a complex projective
$2$-design~\cite[Thm.~3, p.~4, with Thm.~1(2), p.~3]{KlappeneckerRoetteler2005}.

Without Theorem~\ref{thm:floor}, the count of dimensions gives seven as the bound. Chterental and {\DJ}okovi\'c proved
that $\HH^n$ contains at most $2n+1$ pairwise unbiased bases for $n\ge2$, by the same count of orthogonal
subspaces of the traceless Hermitian matrices~\cite[Thm.~5.1]{ChterentalDokovic2007}. Applying the quadratic
polynomial used by Levenshtein~\cite[p.~1305, before Eq.~(12)]{Levenshtein1982} in the linear programming bound
of Boyvalenkov and Danev~\cite[Thm.~2.1, p.~18]{BoyvalenkovDanev1998} gives the same number in quaternionic
projective space. These bounds left open whether seven bases exist in $\HH^3$. Cohn, Kumar and Minton mark the
row for quaternionic mutually unbiased bases in their table of tight codes, to which the corresponding 21-point
code would belong, with a question mark~\cite[Table~2.3, p.~14 (journal Table~3, p.~1306)]{CohnKumarMinton2013}, and a recent
review describes a complete set of seven bases in $\HH^3$ as expected but
elusive~\cite[\S9.3, pp.~65--66]{McNultyWeigert2024}. Corollary~\ref{cor:no-seven} shows that it does not exist. Buckley and Waldron report that Hoggar~\cite[Ex.~3, p.~243, and Ex.~21, p.~247]{Hoggar1982} gave five pairwise unbiased bases of $\HH^2$ and nine of $\HH^4$, so that the bound $2n+1$ is attained for $n=2$ and $n=4$, and they determine reflection groups preserving the five bases of $\HH^2$~\cite[\S1, p.~2, and \S\S2--4]{BuckleyWaldron2025}.

\leannote{details}{\leandecl{quaternionicSixFrameCompletion}.}
\begin{proposition}[Completion]\label{prop:completion}
For any six pairwise unbiased Jordan frames of $\Herm{\HH}$ there is a seventh frame unbiased to all six.
\end{proposition}

\begin{proof}
Let $x,y$ be an orthonormal basis of the complement in $V=\Hz{\HH}$ of the six planes. A common
orthonormal eigenbasis for $x$ and $y$ would identify the complement as a frame plane. To obtain one,
it suffices to show that the squared norm of the commutator $[x,y]$ vanishes.

Write $z^2=z\jb z$. By bilinearity the sum of squares over an orthonormal basis of a subspace
is unchanged by an orthogonal change of basis. For $V$ the sum is $\tfrac{14}3e$ (Example~\ref{ex:2-cartan}).
For a frame $(p_a)$, let $u,v$ be an orthonormal basis of its plane.
Then $u,v,e/\sqrt3$ and $p_1,p_2,p_3$ are orthonormal bases of the same space, so
$u^2+v^2+\tfrac13e=\sum_ap_a^2=e$. Subtracting the six contributions $\tfrac23e$ gives
\begin{equation}\label{eq:4-squares}
  x^2+y^2=\tfrac23e .
\end{equation}

By Example~\ref{ex:2-cartan}, $\tr z^4=\tfrac12(\tr z^2)^2$ on $V$, so $\tr x^4=\tr y^4=\tfrac12$.
Squaring~\eqref{eq:4-squares} and taking the trace gives $1+2\tr(x^2y^2)=\tfrac43$.
Now put $z=x+ty$ in the quartic identity. Since $x,y$ are orthonormal, $\tr z^2=1+t^2$.
Of the six products with two $x$'s and two $y$'s in $z^4$, four have trace $\tr(x^2y^2)$ and two have trace
$\tr(xyxy)$ by cyclicity of the real trace. Comparing coefficients of $t^2$ gives
$4\tr(x^2y^2)+2\tr(xyxy)=1$, so
\begin{equation}\label{eq:4-equal}
  \tr(x^2y^2)=\tr(xyxy)=\tfrac16 .
\end{equation}
The commutator $[x,y]$ is skew-Hermitian, so the sum of the squared norms of its entries is
$-\tr([x,y]^2)=2\tr(x^2y^2)-2\tr(xyxy)=0$, and $xy=yx$. By Lemma~\ref{lem:4-spectral}(ii) there is an
orthonormal basis in which $x$ and $y$ are both real diagonal. Their span is the plane of the frame of that
basis, orthogonal to the six given planes, so by Proposition~\ref{prop:frame} this frame is
unbiased to all six.
\end{proof}

Proposition~\ref{prop:completion} is an analogue of Weiner's theorem that $n$ pairwise unbiased bases of $\CC^n$ extend to
$n+1$~\cite[Cor.~3.4]{Weiner2013}. The argument is different and uses the quartic trace identity of
traceless $3\times3$ matrices.

In $\CC^6$, OpenAI's preprint on exact Fourier certificates excludes seven pairwise unbiased bases. Weiner's completion theorem then gives an upper bound of five~\cite[Thm.~1.2 and the paragraph following]{OpenAI2026Fourier}. Yang, Liu, Li and Deng also deduce the bound of five by completion after excluding seven~\cite[Thm.~2]{YangLiuLiDeng2026}. Sun reports the Fourier certificate~\cite[\S1.3, p.~4]{Sun2026}.
A separate computer-assisted preprint by OpenAI reports a maximum of three in $\CC^6$, using the complete run documented there under its binary64 arithmetic and compiler assumptions~\cite[Thm.~1.1]{OpenAI2026MUB6}.

\leannote{formal}{\leandecl{QuaternionicMUB.quaternionicFiveBound}. Self-contained statement: \leandecl{Challenge.Quaternionic.quaternionicFiveBound}.}
\begin{corollary}[Theorem~B]\label{cor:five}
Every set of pairwise unbiased bases of $\HH^3$ has at most five members.
\end{corollary}

\begin{proof}
Seven are excluded by Corollary~\ref{cor:no-seven}. Six would extend to seven by
Proposition~\ref{prop:completion}.
\end{proof}

In particular $\Herm{\HH}$ contains no six pairwise unbiased frames, and Proposition~\ref{prop:completion},
which holds vacuously, is used only to pass from Corollary~\ref{cor:no-seven} to Corollary~\ref{cor:five}.

Sets of four exist. The four unbiased bases of $\CC^3$~\cite{Ivanovic1981,WoottersFields1989} are unbiased in $\HH^3$, and Chterental and
{\DJ}okovi\'c give two families of four bases in $\HH^3$ and report that they are
unextendible~\cite[Exs.~5.5--5.6, pp.~27--28]{ChterentalDokovic2007}. The review of McNulty and Weigert records an unextendible quadruple depending on
three real parameters~\cite[\S9.3, p.~65]{McNultyWeigert2024}. Thus the arguments here leave four or five as possible maxima.

Fix two of five hypothetical pairwise unbiased bases. The three remaining frame planes would be
orthogonal to each other and to the chosen pair, so by~\eqref{eq:4-octet} their shares would total at most
$\tfrac12(8-2-2)=2$. The lower bound from Theorem~\ref{thm:floor} is only $3-\sqrt3\approx1.27$.
The author's later paper excludes five~\cite[Cor.~8]{MacGregor2026four}.

Chterental and {\DJ}okovi\'c asked for all maximal sets of unbiased bases in
$\HH^3$~\cite[Problem~6.3]{ChterentalDokovic2007}, and McNulty and Weigert report no construction of more than four~\cite[\S9.3, pp.~65--66]{McNultyWeigert2024}.
 \section{Thirteen planes in the Albert algebra}\label{sec:thirteen}

This section writes down thirteen pairwise orthogonal planes of $\Hz\OO$ and the cubic in their coordinates.
The existence of thirteen pairwise unbiased frames in $\Alb$ is due to Cohn, Kumar and Minton, who call
their configuration ``a system of 13 mutually unbiased bases''~\cite[\S8.2, Thm.~8.3 and p.~1352]{CohnKumarMinton2013}.
Here the planes come from Tits's second construction of the Albert algebra: four of them are the planes of the
four unbiased bases of $\CC^3$ inside an octet, and the other nine are real planes coming from the complex
spans of the nine displacement matrices on $\CC^3$ defined below. The explicit formulas of Section~\ref{sec:5-tits} can be skipped on first
reading.

\subsection{Unbiased bases of \texorpdfstring{$\CC^3$}{C3} and Tits's coordinates}\label{sec:5-tits}

Put $\omega=e^{2\pi i/3}$. On $\CC^3$ let $\mathsf Xe_m=e_{m+1}$ (shift) and $\mathsf Ze_m=\omega^me_m$ (clock),
indices modulo $3$, and for $v=(a,b)\in\FF_3^2$ put $D_v=\omega^{-ab}\mathsf X^a\mathsf Z^b$ (the displacement
matrices, or generalized Pauli matrices). From $\mathsf Z\mathsf X=\omega\mathsf X\mathsf Z$,
\begin{equation}\label{eq:5-weyl}
  D_vD_w=\omega^{[v,w]}D_{v+w},\qquad [v,w]=v_1w_2-v_2w_1 .
\end{equation}
Hence, with $I_3$ the identity matrix and $\tr$ the ordinary matrix trace, $D_v^3=I_3$, $D_v^*=D_{-v}$ and $\tr D_v=0$ for $v\ne0$, so $\tr(D_vD_w)=3\delta_{v+w,0}$. For $v\ne0$ the eigenvalues of $D_v$ are
$1,\omega,\omega^2$, so $D_v=\sum_a\omega^ap_{v,a}$ for the frame of $\Herm\CC$ formed by its eigenprojections
$p_{v,a}$ (its \emph{eigenframe}). Since $\sum_ap_{v,a}=I_3$, the plane of this frame is spanned by the traceless Hermitian matrices
$D_v+D_v^*$ and $i(D_v-D_v^*)$. The matrices $D_v$ and $D_{-v}=D_v^*$ have the same eigenframe, so the eight
matrices $D_v$, $v\ne0$, give four frames. Their planes are pairwise orthogonal, since $\tr(D_vD_{\pm w})=0$
for $w\ne\pm v$, so by Proposition~\ref{prop:frame} the four frames are pairwise unbiased; the eigenframes of $\mathsf Z$
and $\mathsf X$ are the diagonal and the Fourier frame. These four bases are the standard unbiased bases of
$\CC^3$, also used by Cohn, Kumar and Minton~\cite[\S8.2]{CohnKumarMinton2013}. In $M_3(\CC)$ with the product
$\tfrac12(xy+yx)$, \eqref{eq:5-weyl} gives
\begin{equation}\label{eq:5-weyl-jordan}
  D_v\jb D_w=D_{v+w}\ \ (v,w\text{ dependent}),\qquad
  D_v\jb D_w=-\tfrac12D_{v+w}\ \ (v,w\text{ independent}),
\end{equation}
because $\tfrac12(\omega^{t}+\omega^{-t})=-\tfrac12$ for $t\ne0$.

In the complex matrix triples below, label the triple with $D_v$ in position $n$ and zeros elsewhere by $(v,n)\in\FF_3^3$. Up to a nonzero scalar the Jordan product adds labels, and the trace form pairs opposite labels (Lemma~\ref{lem:5-tits}), so the cubic has contributions only from triples of labels that sum to zero.

For $x=(a_0,a_1,a_2)$ and $y=(b_0,b_1,b_2)$ in $M_3(\CC)^3$, put $e=(I_3,0,0)$, $T(x)=\tr a_0$,
$T(x,y)=\tr(a_0b_0)+\tr(a_1b_2)+\tr(a_2b_1)$, and
$a\#b=ab+ba-(\tr a)b-(\tr b)a+\bigl(\tr a\tr b-\tr(ab)\bigr)I_3$, so that $\tfrac12a\#a$ is the adjugate of
$a$. In the product $x\jb y=(c_0,c_1,c_2)$ each pair $a_n,b_{n'}$ contributes only to $c_{n+n'}$, with indices read modulo $3$. The formulas are
\begin{equation}\label{eq:5-tits}
\begin{aligned}
  c_0&=\tfrac12(a_0b_0+b_0a_0)-\tfrac12(a_1b_2+b_1a_2)+\tfrac12\tr(a_1b_2+b_1a_2)\,I_3,\\
  c_1&=\tfrac12a_2\#b_2-\tfrac12(a_0b_1+b_0a_1)+\tfrac12(\tr a_0)b_1+\tfrac12(\tr b_0)a_1,\\
  c_2&=\tfrac12a_1\#b_1-\tfrac12(a_2b_0+b_2a_0)+\tfrac12(\tr a_0)b_2+\tfrac12(\tr b_0)a_2 .
\end{aligned}
\end{equation}
Let $\sigma(a_0,a_1,a_2)=(a_0^*,a_2^*,a_1^*)$, and let $J_T$ be the real algebra of fixed points
$(A,B,B^*)$, $A$ Hermitian, with the form $T(x,y)=\tr A A'+2\re\tr(BB'^*)$, which is positive definite.

\leannote{formal}{\leandecl{nativeCompactTitsEquiv_product}, \leandecl{nativeCompactTitsEquiv_one}, \leandecl{nativeCompactTitsEquiv_trace}, for an isometry of $\Alb$ onto $J_T$.}
\begin{quoted}[Tits]\label{thm:tits}
$J_T$ is a Jordan algebra isomorphic to $\Alb$, by an isomorphism carrying the trace $T(x)$ to the trace,
and hence the trace form $T(x,y)$ to $\ip{\,}{\,}$.
\end{quoted}

Over $\CC$, \eqref{eq:5-tits} is Tits's first construction of the Albert algebra from $M_3(\CC)$ with parameter
$\mu=1$~\cite[\S1.4; \S2.1, Thms.~3(i), 4(i)]{MoranPumplun2024}\,\cite[\S5, Eqs.~(10)--(15)]{BaezPumplun2026}\,\cite[p.~412]{Jacobson1968}
(the last as cited in~\cite[Rem.~6.5]{ElduqueKochetov2010F4}). Over $\RR$, $J_T$ is Tits's second construction
for $M_3(\CC)$ with conjugate transposition and parameters $(p,\mu)=(I_3,1)$~\cite[\S9.2, Rem.~9.3 and
Thm.~9.4(2)--(5), p.~20]{Petersson2012}. McCrimmon gives both constructions and the involution
$\sigma$ relating them~\cite[\S5, Thms.~6--7 and p.~509]{McCrimmon1969}.

A commutative product is determined by its squares, so it suffices to compare squares.
For $x=(A,B,B^*)\in J_T$,
\eqref{eq:5-tits} gives
\[
  x\jb x=\bigl(A^2-BB^*+\tr(BB^*)I_3,\ ((\tr A)I_3-A)B+\operatorname{adj}(B)^*,\ \ast\bigr),
\]
the third entry being the adjoint of the second. An earlier AI-generated paper of the author writes $\Alb$ in coordinates
$x\mapsto(a,B)\in\Herm{\CC}\oplus M_3(\CC)$ in which the unit is $(I_3,0)$, the trace is $\tr a$, the trace form
is $T$, and the square has the same two entries~\cite[\S4.2, Eqs.~(10)--(11), proved in
App.~A.1]{MacGregor2026tight}. Yokota gives the decomposition in coordinates $A+M$, with $B=-M^*$ in the
formula above~\cite[\S2.12]{Yokota2009Exceptional}.
Hence $(A,B,B^*)\mapsto(A,B)$ identifies $J_T$ with $\Alb$.
The elements $(A,0,0)$ form a copy of $\Herm\CC$, by \eqref{eq:5-tits}. Write $\iota_n(a)$ for the triple with
$a$ in position $n$ and zeros elsewhere.

The product in Lemma~\ref{lem:5-tits} is Griess's after negating the labels and rescaling the basis
vectors by cube roots of unity~\cite[(2.9), (4.3), (4.6)]{Griess1990}. Elduque gives the product with
the exponent $[v,w](n'-n)$ used here and credits the choice of basis to Racine~\cite[slides~30--33]{Elduque2011}.

\leannote{details}{\leandecl{titsLemma}, clause (ii); clauses (i) and (iii) also cover the automorphisms and grading described below.}
\begin{lemma}\label{lem:5-tits}
For $g=(v,n)\in\FF_3^2\times\FF_3=\FF_3^3$ put $u_g=\iota_n(D_v)$, so $u_0=e$. Then $\sigma u_g=u_{-g}$,
  $T(u_g,u_h)=3\delta_{g+h,0}$, $u_g\jb u_h=u_{g+h}$ when $g,h$ are dependent, and
  \[
    u_g\jb u_h=-\tfrac12\,\omega^{[v,w](n'-n)}\,u_{g+h}\qquad\text{for independent }g=(v,n),\ h=(w,n').
  \]
\end{lemma}

\begin{proof}
The first two assertions follow from $D_v^*=D_{-v}$ and $\tr(D_vD_w)=3\delta_{v+w,0}$. For the
products, put $a=D_v$ in position $n$ and $b=D_w$ in position $n'$; in each case only the
component $c_m$ of \eqref{eq:5-tits} at position $m=n+n'$ is nonzero. For $n=n'=0$ it is $D_v\jb D_w$, given by \eqref{eq:5-weyl-jordan}. For $n=0$,
$n'=1$ it is $c_1=\tfrac12(\tr D_v)D_w-\tfrac12D_vD_w$, which is $D_w$ if $v=0$ and
$-\tfrac12\omega^{[v,w]}D_{v+w}$ if $v\ne0$. For $n=0$, $n'=2$ it is
$c_2=\tfrac12(\tr D_v)D_w-\tfrac12D_wD_v$, which is $D_w$ if $v=0$ and
$-\tfrac12\omega^{-[v,w]}D_{v+w}$ if $v\ne0$, with exponent $-[v,w]=2[v,w]$.

For $n=n'=1$ the component is $c_2=\tfrac12D_v\#D_w$. When $v=w$ it is
$\operatorname{adj}(D_v)=D_{2v}$, since $D_v^3=I_3$ and $\det D_v=1$.
For $v\ne w$ it is $-\tfrac12D_{v+w}$. When $v=0\ne w$, $I_3\#D_w=-D_w$.
For nonzero $v,w$ the formula reduces to
$D_v\jb D_w-\tfrac12\tr(D_vD_w)I_3$. This gives $-\tfrac12D_{v+w}$ for independent $v,w$
by~\eqref{eq:5-weyl-jordan}, and $\tfrac12(2-3)I_3$ for $w=-v$.

For $n=1$, $n'=2$ the component is
$c_0=-\tfrac12D_vD_w+\tfrac12\tr(D_vD_w)I_3$, which is $I_3$ if $w=-v$ and $-\tfrac12\omega^{[v,w]}D_{v+w}$
otherwise. In each case $g,h$ are dependent exactly when the coefficient is $1$, and the exponent is
$[v,w](n'-n)$. The case $n=n'=2$ follows from $n=n'=1$ by $\sigma$, which by \eqref{eq:5-tits} satisfies
$\sigma(x\jb y)=\sigma x\jb\sigma y$ and is conjugate-linear, the coefficients for $n=n'=1$ being real, and the remaining cases by commutativity.
\end{proof}

The exponent $[v,w](n'-n)$ does not change under permutations of a triple $g,h,k$ with
$g+h+k=0$: exchanging $g$ and $h$ gives $[w,v](n-n')$, and replacing $h$ by $k=(-v-w,-n-n')$ gives
$[v,-v-w](-2n-n')=[v,w](n'-n)$. It changes sign when the triple is replaced by $-g,-h,-k$.

\subsection{The thirteen planes and the cubic}\label{sec:5-cubic}

A point $p=\{g,-g\}$ of the projective plane $\PG(2,3)$ is a pair of opposite nonzero vectors of $\FF_3^3$, and
there are thirteen. The two-dimensional subspaces of $\FF_3^3$ give the thirteen projective lines, each with
four points, and three distinct points are collinear when they lie on a projective line. Each collinear triple determines its line, giving $13\binom43=52$ triples.
Representatives of three distinct collinear points satisfy a unique linear relation up to scale.
All three coefficients are nonzero, hence $\pm1$ in $\FF_3$. For a fixed ordering this gives exactly two
choices of representatives with zero sum, $(g,h,k)$ and $(-g,-h,-k)$. Choose a representative $g_p$ of each point, and for $\zeta\in\CC$ put
\[
  x_p(\zeta)=\tfrac1{\sqrt6}\bigl(\zeta u_{g_p}+\bar\zeta u_{-g_p}\bigr),\qquad U_p=\{x_p(\zeta):\zeta\in\CC\}.
\]
By Lemma~\ref{lem:5-tits}, $\sigma$ fixes $x_p(\zeta)$, so $U_p$ lies in $J_T$, and
$T(x_p(\zeta),x_q(\eta))=\delta_{pq}\re(\zeta\bar\eta)$, and $T(e,x_p(\zeta))=0$. So the $U_p$ are thirteen
pairwise orthogonal two-dimensional subspaces of the traceless part $J_T^0$, which they fill, and $\zeta$ is
an orthonormal complex coordinate on $U_p$. Replacing $g_p$ by $-g_p$ replaces $\zeta$ by $\bar\zeta$ and does
not change $U_p$. The four points of the projective line $n=0$ give the planes
$\{(\lambda D_v+\bar\lambda D_v^*,0,0):\lambda\in\CC\}$ of the four unbiased bases of $\CC^3$ in the octet of
elements $(A,0,0)$ with $\tr A=0$. With representatives $g_p=(v,1)$, the other nine planes are
$\{(0,\lambda D_v,\bar\lambda D_v^*):\lambda\in\CC\}$ for $v\in\FF_3^2$, where $D_0=I_3$. Projection to the
middle matrix identifies each with the complex line $\CC D_v$.

\leannote{formal}{\leandecl{thirteenPlaneCubicFull}, its last clause, whose product on $J_T$ is the polarized square; \leandecl{AlbertGrading.coordinates_product} identifies it with \eqref{eq:5-tits}. For any $\FF_3^3$-action by real Jordan automorphisms with a one-dimensional complex eigenspace for each character, the declaration gives the expansion in generators satisfying $u^2=\sigma u$, $u\jb\sigma u=e$, with phases in $\FF_3$.}
\begin{proposition}\label{prop:5-cubic}
Write $X=\sum_px_p(\zeta_p)\in J_T^0$, and put $\zeta_g=\zeta_p$ for $g=g_p$ and $\zeta_g=\bar\zeta_p$ for
$g=-g_p$. The cubic rescaled to eikonal constant $1$, $W=\sqrt6\,T(X\jb X,X)$, is
\begin{equation}\label{eq:W13}
  W=\sum_{p}\re\zeta_p^3\ -\ 3\sum_{\{p,q,r\}}\re\bigl(\omega^{\varphi_{ghk}}\zeta_g\zeta_h\zeta_k\bigr),
\end{equation}
the second sum over the $52$ collinear triples, with $g\in p$, $h\in q$, $k\in r$, $g+h+k=0$ and
$\varphi_{ghk}=[v,w](n'-n)$ for $g=(v,n)$, $h=(w,n')$. The term of a triple is the same for both choices of
$g,h,k$.
\end{proposition}

\begin{proof}
Since $X=\tfrac1{\sqrt6}\sum_{g\ne0}\zeta_g u_g$, each ordered term in $W$ has the common
factor $\sqrt6(1/\sqrt6)^3=1/6$. By Lemma~\ref{lem:5-tits} the product adds labels and the trace form
pairs opposite labels, so $T(u_g\jb u_h,u_k)$ vanishes unless $g+h+k=0$.

If two labels agree, say $g=h$, then $k=-2g=g$ in characteristic three. Here
$T(u_g\jb u_g,u_g)=T(u_{-g},u_g)=3$, so the two labels of a point $p$ contribute
$3(\zeta_p^3+\bar\zeta_p^3)/6=\re\zeta_p^3$.

Otherwise $g,h,k$ represent three distinct collinear points, since opposite labels would force the
third to be zero. For independent $g,h$ and $k=-g-h$, Lemma~\ref{lem:5-tits} gives
$T(u_g\jb u_h,u_k)=-\tfrac32\omega^{\varphi_{ghk}}$, unchanged under permutations.
Each of the six orders of $(g,h,k)$ therefore contributes
$-\tfrac14\omega^{\varphi_{ghk}}\zeta_g\zeta_h\zeta_k$. Negating all three labels reverses the sign of
$\varphi_{ghk}$ and conjugates the coordinates. The six opposite terms are thus the conjugates of
the first six, giving $-3\re(\omega^{\varphi_{ghk}}\zeta_g\zeta_h\zeta_k)$ in all, independent of
the choice of representatives with zero sum.
\end{proof}

Burichenko gives a model of the Dickson form on $27$ coordinates~\cite[English transl., \S\S1, 2.2--2.3, 7]{Burichenko1991}.
To obtain~\eqref{eq:W13} in the notation of Kostrikin and Tiep~\cite[\S14.1A--B, F]{KostrikinTiep1994},
take $\omega$ as their primitive cube root and represent each label $g$ by $(g,0)$ in the loop.
On their real subspace with $a_0=0$ and $a_{-g}=\bar a_g$, set $a_{-g}=\zeta_g/\sqrt6$ for $g\ne0$.
Negating the labels changes the exponent $(n-n')[v,w]$ to $\varphi_{ghk}$.
After relabelling, their trilinear form $\vartheta$ has coefficients $-2$ on equal labels and
$\omega^{\varphi_{ghk}}$ on distinct labels of sum zero, so $W=-(3\sqrt6/2)\vartheta(a,a,a)$.

By \eqref{eq:W13} the cubic restricts to $\re\zeta_p^3$ on $U_p$, and its other terms each contain three
different fields, so by~\eqref{eq:2-three-field} the thirteen subspaces $U_p$ are closed. They are pairwise
orthogonal planes of $J_T^0$, and through Theorem~\ref{thm:tits} and Proposition~\ref{prop:frame} they are the
planes of thirteen pairwise unbiased frames of $\Alb$. The cubic $W$ has eikonal constant $1$ (Example~\ref{ex:2-cartan}).
By Lemma~\ref{lem:3-share}(ii), after factoring out $-3$ the share is the sum of squared coefficient
moduli inside the real part, using monomials with at most one conjugated factor.
For a collinear triple in~\eqref{eq:W13} there is a single coefficient of modulus one. If two or three
factors are conjugated, conjugate the whole term inside the real part. Thus $\sh_{pqr}=1$.
A triple that is not collinear has no term, so $\sh_{pqr}=0$. In the terms of
Section~\ref{sec:seven}, the octet of any two of the four planes with $n=0$ consists of the triples $(A,0,0)$ with $A$ traceless Hermitian. Each of the nine planes $\{(0,\lambda D_v,\bar\lambda D_v^*)\}$ projects to zero there, so~\eqref{eq:4-octet} gives the same zero shares.

Write $\mathrm{Ad}_Y$ for conjugation of all three entries by $Y$.
The automorphisms $\mathrm{Ad}_{\mathsf Z}$, $\mathrm{Ad}_{\mathsf X^{-1}}$ and
$(a_0,a_1,a_2)\mapsto(a_0,\omega a_1,\omega^2a_2)$ of Tits's construction (each
preserves every term of \eqref{eq:5-tits} and commutes with $\sigma$) multiply $u_{(a,b,n)}$ by
$\omega^a$, $\omega^b$ and $\omega^n$, so the lines $\CC u_g$ are the components of a grading of the
complexified Albert algebra by $\FF_3^3$ with one-dimensional components, and $U_p$ is the $\sigma$-fixed real subspace of $\CC u_{g_p}\oplus\CC u_{-g_p}$. The $u_g$, including $u_0=e$, form a joint eigenbasis of $J_T\otimes_\RR\CC$.

Over $\CC$ this is the fine nontoral grading, constructed by Griess from a Moufang
loop~\cite[(4.3)--(4.6)]{Griess1990} and described by Draper and Mart\'in Gonz\'alez and by Elduque and
Kochetov~\cite[\S3.4]{DraperMartinGonzalez2009}\,\cite[\S4.1; \S4.5, Thm.~4.8]{ElduqueKochetov2010Weyl}. Here fine means that no other grading refines it, and nontoral that it comes from no torus of automorphisms. The image in $F_4(\CC)$ of the group generated by the three automorphisms represents the conjugacy class of the Jordan subgroup of
Alekseevskii, Griess, and An, Dietrich and Litterick~\cite{Alekseevskii1974}\,\cite[Thm.~(7.4), p.~278]{Griess1991}\,\cite[Prop.~6.1]{AnDietrichLitterick2023}.
Complex $\ffour$ has an orthogonal decomposition into thirteen Cartan subalgebras~\cite[p.~2]{KantorNote}, and
Elduque obtains one from its grading by $\FF_3^3$ with two-dimensional components, as the sums of the components
of $\alpha$ and $-\alpha$~\cite[\S1, Eqs.~(1.1)--(1.2), Table~1, and Thm.~3.5]{Elduque2009}.
 \section{The proof of Theorem~A}\label{sec:octets}\label{sec:proofA}

The hypothesis on couplings in Theorem~A makes each coordinate plane closed. The identification
of the cubic from these planes (Theorem~\ref{thm:2b-ident}) uses Theorem~\ref{thm:2b-general}, which
re-proves Cartan's classification of harmonic eikonal cubics in dimension $N\ge3$ from a unit
idempotent, Hurwitz's theorem (Theorem~\ref{thm:hurwitz}) and the normal form of Appendix~\ref{app:peirce}.
The proof is independent of the quoted classification (Theorem~\ref{thm:cartan}).

\leannote{formal}{\leandecl{radial_polynomial_isRound}.}
\begin{lemma}\label{lem:6-fields}
Let $m\ge1$ and $W(z)=\sum_{i=1}^m\re z_i^3+\sum_{i<j<k}T_{ijk}(z_i,z_j,z_k)$ on $\CC^m=\RR^{2m}$, with each
$T_{ijk}\colon\CC^3\to\RR$ trilinear over $\RR$ (conjugates allowed), and suppose that the length of the real
gradient $\nabla W(z)$ depends only on $\norm z$. Then $W$ is eikonal with $c=1$ and harmonic, and the
coordinate planes form an orthogonal decomposition of $\RR^{2m}$ into planes.
\end{lemma}

\begin{proof}
By~\eqref{eq:2-three-field}, where $T_{ijk}$ is $6d$ restricted to the three coordinate planes, the coordinate planes are closed; they are orthogonal and fill $\RR^{2m}$. The
energy is a quartic form that depends only on $\norm z$, so it is $\kappa\norm z^4$. At a point of the
first coordinate plane every three-field term has zero gradient, because at least two of its three fields
vanish there, so the energy is that of $\re z_1^3$ and $\kappa=9$. Each $\re z_i^3$ is harmonic, and each
$T_{ijk}$ is linear in the coordinates of each plane, hence harmonic.
\end{proof}

\leannote{formal}{\leandecl{field_polynomial_count_and_model}; both values occur: \leandecl{four_and_thirteen_radial_field_polynomials}. Self-contained statements: \leandecl{Challenge.fields_classification}, \leandecl{Challenge.fields_realizations}.}
\begin{theorem}[Theorem~A]\label{thm:6-fields}
For a cubic $W$ as in Lemma~\ref{lem:6-fields} whose energy depends only on $\norm z$, $m$
is $1$, $4$ or $13$. For $m=4$ and $m=13$ there is a linear isometry $\Phi$ of $\RR^{2m}$ onto $\Hz\CC$ and
$\Hz\OO$, respectively, with $W(z)=\sqrt6\,\tr\bigl((\Phi z)^3\bigr)$ (Cartan's cubic rescaled to constant $1$ for the trace form
$\ip XY=\tr(X\jb Y)$), and both values occur.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:6-fields}, $W$ is eikonal with constant $1$ and the coordinate planes form an orthogonal
decomposition into planes. Theorem~\ref{thm:count} gives $m\in\{1,4,13\}$, the quaternionic case $m=7$
having been excluded in Section~\ref{sec:seven} because the five shares for each pair would total more than two.
For $m>1$,
Theorem~\ref{thm:2b-ident} identifies $W$ with the rescaled matrix cubic by the isometry $\Phi$.

For existence, the cubics $W_4$ of~\eqref{eq:W4} and $W$ of~\eqref{eq:W13} have the required single-field
and three-field terms. For $W_4$, \eqref{eq:2-W4-matrix} gives $\tr H(z)^2=6\norm z^2$ and $\tr H(z)^3=6W_4(z)$,
so $\Phi(z)=H(z)/\sqrt6$ is the required isometry.

For~\eqref{eq:W13} compose the isometry
$\zeta\mapsto\sum_px_p(\zeta_p)$ from $\CC^{13}$ onto $J_T^0$ (Section~\ref{sec:5-cubic}) with the
trace-preserving Jordan isomorphism of the quoted Theorem~\ref{thm:tits} restricted to $J_T^0$.
The resulting isometry $\Phi$ onto $\Hz\OO$ gives $W=\sqrt6\,\tr\bigl((\Phi\zeta)^3\bigr)$
by Proposition~\ref{prop:5-cubic}. Thus both cubics have
energy $9\norm z^4$ by the eikonal identity of Example~\ref{ex:2-cartan}, which rests on the facts (J1)--(J2)
about $\Herm\KK$ quoted there.
\end{proof}
 \section{No orthogonal decomposition of compact \texorpdfstring{$\spl(3)$}{sp(3)} into Cartan subalgebras}\label{sec:cartan}

The planes of Sections~\ref{sec:sum-rule}--\ref{sec:thirteen} also arise from Lie algebras. The compact Lie
algebras $\su(3)$, $\spl(3)$ and $\ffour$ are the derivation algebras of $\Herm\CC$, $\Herm\HH$ and $\Herm\OO$.
This section proves that the subspaces of $V$ killed by the
summands of an orthogonal decomposition of $\su(3)$ or $\spl(3)$ into Cartan subalgebras form an orthogonal decomposition
of $V$ into planes, and deduces that compact $\spl(3)$ has no such decomposition. The
Casimir operator of each summand on $V$ is a constant, the same for all, times the projection onto the orthogonal
complement of the subspace it kills, and these operators add up to a scalar; by a count of dimensions the
projections onto the killed subspaces then add up to $1$, so their images are orthogonal
(Lemma~\ref{lem:casimir}).

\subsection{Orthogonal decompositions}\label{sec:cartan-od}

Let $J=\Herm\KK$ with $\KK=\CC,\HH,\OO$, with Jordan product $\jb$, and $V=\Hz\KK$ with $\ip xy=\tr(x\jb y)$. Let $G_{\CC}=\SU(3)$ and let $G_{\HH}=\Sp(3)$, the quaternionic unitary group on $\HH^3$. Both act on $J$ by
$X\mapsto gXg^*$. Let $G_{\OO}=\Ffour=\Aut(J)$. Each $g\in G_\KK$ is an automorphism of $J$ preserving the trace, visibly for $\SU(3)$ and $\Sp(3)$,
and for $\Ffour$ because every automorphism of $\Alb$ does~\cite[Lemma~2.2.1(2)]{Yokota2009Exceptional}. So
$g$ preserves $V$ and $\ip\cdot\cdot$.

Let $\mathfrak k_\KK$ be the space of operators $X\mapsto[A,X]$ on $J$ with $A$ in $\su(3)$ or $\spl(3)$ (the
skew-Hermitian matrices, traceless for $\CC$) for $\KK=\CC,\HH$, and the space of derivations of $J$ skew for the
trace form for $\KK=\OO$. Its elements are derivations of $J$, skew for the trace form, and kill $e$. They are
regarded as skew operators on $V$, with the inner product
\[
  \ip DE_{\mathfrak k}=-\Tr_V(DE).
\]
In Lie theory $\mathfrak k_\KK$ is the Lie algebra $\su(3)$, $\spl(3)$, compact $\ffour$ of $G_\KK$; it is all of
$\Der(J)$, of dimension $8$, $21$, $52$~\cite[\S4.2, Eq.~(19)]{Baez2001}\,\cite[Thms.~2.3.2, 2.3.8, 2.10.2]{Yokota2009Exceptional},
and $\ip\cdot\cdot_{\mathfrak k}$ is a positive multiple of minus the Killing form, since $\mathfrak k_\KK$ is simple. A
\emph{Cartan subalgebra} of $\mathfrak k_\KK$ is a maximal commutative subalgebra; all have the same dimension
$\ell=2,3,4$, the rank (for $\ffour^{\CC}$ by Yokota~\cite[Thm.~2.6.1]{Yokota2009Exceptional}, and complexification preserves rank), and any two are conjugate
under $G_\KK$~\cite[Thm.~3.6, p.~16]{Knapp1997Structure}.

For a subspace $\mathfrak s$ of skew operators on a Euclidean space $V$, with an orthonormal basis $X_1,\dots,X_k$
for the inner product $-\Tr(XY)$, put $\Omega_{\mathfrak s}=-\sum_aX_a^2$, a positive semidefinite symmetric
operator independent of the basis. When $\mathfrak s$ is a Lie algebra, this is its Casimir operator for this inner product, with the sign that makes it positive. For a subspace $\mathfrak t$ let $V^{\mathfrak t}$ be the subspace killed by
$\mathfrak t$ and $P_{\mathfrak t}$ the orthogonal projection onto it. If $\mathfrak t$ is commutative, the
complexification $V_{\CC}=V\otimes_{\RR}\CC$, with the Hermitian extension of the Euclidean metric, is the
orthogonal sum of joint eigenspaces $V_\mu$ on which $H\in\mathfrak t$ acts by $i\mu(H)$, with real
\emph{weights} $\mu\in\mathfrak t^*$, and $\Omega_{\mathfrak t}=-\sum_aX_a^2$ acts on $V_\mu$ by
$\sum_a\mu(X_a)^2=\norm\mu^2$, in the norm on $\mathfrak t^*$ dual to the restriction of the operator trace metric
$-\Tr_V(DE)$. So if every nonzero
weight has squared length $\kappa$, then $\Omega_{\mathfrak t}=\kappa(1-P_{\mathfrak t})$. Taking
traces then gives $\dim\mathfrak t=\kappa(\dim V-\dim V^{\mathfrak t})$, because the basis is orthonormal for $-\Tr(XY)$. When $\dim V^{\mathfrak t}=2$ and $N=\dim V>2$, this gives $\kappa=\ell/(N-2)$ for $\ell=\dim\mathfrak t$.

\begin{definition}\label{def:7-od}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item An \emph{orthogonal decomposition into Cartan subalgebras} of $\mathfrak k_\KK$ is a splitting
  $\mathfrak k_\KK=\mathfrak t_1\oplus\cdots\oplus\mathfrak t_m$ into Cartan subalgebras that are pairwise
  orthogonal for $\ip\cdot\cdot_{\mathfrak k}$, equivalently for the Killing form.
\item A commutative subspace $\mathfrak t\subset\mathfrak k_\KK$ of dimension $\ell$ is of \emph{frame type} if
  $\dim_{\RR}V^{\mathfrak t}=2$ and $\Omega_{\mathfrak t}=\kappa(1-P_{\mathfrak t})$ with $\kappa=\ell/(N-2)$, where
  $N=\dim_{\RR}V$, that is $\tfrac13,\tfrac14,\tfrac16$ for $\KK=\CC,\HH,\OO$. Equivalently the complex zero weight
  space has dimension two and every nonzero weight has squared length $\kappa$.
\end{enumerate}
For a commutative subspace $\mathfrak t$ with $\dim V^{\mathfrak t}=2$, the subspace
$V^{\mathfrak t}$ is the \emph{zero weight plane} of $\mathfrak t$. It is a plane by
Proposition~\ref{prop:7-frames}(a), and its complexification is the zero weight space. Every Cartan subalgebra of
$\mathfrak k_\KK$ is of frame type (Propositions~\ref{prop:7-frames}(c) and~\ref{thm:f4-tori}), so it has one.
\end{definition}

Counting dimensions gives $m=\dim\mathfrak k/\ell$, which is $8/2=4$, $21/3=7$ and $52/4=13$. Kostrikin, Kostrikin
and Ufnarovskii formulated the problem for complex simple Lie algebras~\cite[\S1, p.~526]{KKU1981}; the monograph of Kostrikin and Tiep collects the
theory~\cite[pp.~1--3]{KostrikinTiep1994}. Definition~\ref{def:7-od}(a) is its analogue for the compact form. The
smallest case is classical in another language: Boykin, Sitharam, Tiep and Wocjan showed that orthogonal
decompositions of $\mathfrak{sl}_n(\CC)$ into Cartan subalgebras closed under the conjugate transpose correspond to complete
sets of $n+1$ mutually unbiased bases of $\CC^n$~\cite[arXiv version, \S5, Thms.~5.1 and~5.2, pp.~7--8]{BoykinSitharamTiepWocjan2007}.
On $\mathfrak{sl}_n(\CC)$ the compact conjugation is $X\mapsto-X^*$, so by
Lemma~\ref{lem:7-complex} below these are the complexifications of the orthogonal decompositions of compact
$\su(n)$ into Cartan subalgebras, the form in which Kramer states the correspondence~\cite[arXiv version~3,
pp.~5--6, after Problem~10]{Kramer2023}.

The compact and the complex problems are related as follows. Let $\mathfrak g=\mathfrak k\otimes\CC$ and let
$\sigma$ be the conjugate-linear Lie algebra involution of $\mathfrak g$ with fixed real form $\mathfrak k$ (a
\emph{compact conjugation}). Then
$\eta(x,y)=-B(x,\sigma y)$, with $B$ the Killing form of $\mathfrak g$, is a positive definite Hermitian form.
For any compact semisimple $\mathfrak k$, Cartan subalgebras and orthogonal decompositions into Cartan subalgebras
are defined as for $\mathfrak k_\KK$ (maximal commutative subalgebras; Definition~\ref{def:7-od}(a)), with minus the
Killing form as inner product. In the complex
semisimple algebra $\mathfrak g$ a \emph{Cartan subalgebra} is a nilpotent subalgebra equal to its own normalizer,
equivalently a subalgebra maximal among commutative subalgebras all of whose elements have diagonalizable
adjoint action on $\mathfrak g$~\cite[p.~2]{Knapp1997Structure};
a maximal commutative subalgebra alone need not be one. An \emph{orthogonal decomposition of $\mathfrak g$ into Cartan
subalgebras} is a direct sum of Cartan subalgebras pairwise orthogonal for $B$, the notion of Kostrikin, Kostrikin
and Ufnarovskii.

\leannote{route}{\leandecl{compactCartanOD_complexification}, \leandecl{compactCartanOD_descent}: that the complexified summands are Cartan subalgebras is proved in the development, instead of quoting Knapp.}
\begin{lemma}\label{lem:7-complex}
Let $\mathfrak k$ be compact semisimple. The complexifications of the summands of an orthogonal decomposition of
$\mathfrak k$ into Cartan subalgebras form an orthogonal decomposition of $\mathfrak g$ into Cartan subalgebras.
Conversely, if $\sigma$ permutes the summands of an orthogonal decomposition
$\mathfrak g=\mathfrak h_1\oplus\cdots\oplus\mathfrak h_m$ into Cartan subalgebras, then it fixes each of them, and
$\mathfrak k=\bigoplus_r(\mathfrak h_r\cap\mathfrak k)$ is an orthogonal decomposition of $\mathfrak k$ into Cartan
subalgebras.
\end{lemma}

\begin{proof}
The complexification of a maximal commutative subalgebra of a compact Lie algebra is a Cartan subalgebra of its
complexification~\cite[\S3, pp.~16--17]{Knapp1997Structure}. The Killing form of $\mathfrak g$ is the complex
bilinear extension of that of $\mathfrak k$, so orthogonality and the dimension count carry over.

Conversely, suppose $\sigma\mathfrak h_r=\mathfrak h_s$ with $s\ne r$. For $0\ne x\in\mathfrak h_r$ this gives
$B(x,\sigma x)=0$, against $\eta(x,x)>0$. So $\sigma\mathfrak h_r=\mathfrak h_r$, and $\mathfrak h_r=(\mathfrak
h_r\cap\mathfrak k)\oplus i(\mathfrak h_r\cap\mathfrak k)$. The intersection $\mathfrak h_r\cap\mathfrak k$ is commutative of real dimension
$\dim_\CC\mathfrak h_r=\operatorname{rank}\mathfrak k$, hence a Cartan subalgebra of $\mathfrak k$. These parts are pairwise orthogonal, and
their dimensions add up to $\dim\mathfrak k$.
\end{proof}

\subsection{The Casimir lemma}\label{sec:cartan-casimir}

\leannote{formal}{\leandecl{fixedSpaces_orthSplit_of_casimir}.}
\begin{lemma}[Casimir lemma]\label{lem:casimir}
Let $V$ be a Euclidean space of dimension $N$ and $\mathfrak k$ a space of skew operators on $V$ with
$\Omega_{\mathfrak k}=\lambda\cdot1$. Let $\mathfrak k=\mathfrak t_1\oplus\cdots\oplus\mathfrak t_m$ be a splitting
into pairwise orthogonal subspaces, and let $\kappa>0$ with $\Omega_{\mathfrak t_r}=\kappa(1-P_r)$ for every $r$,
where $P_r=P_{\mathfrak t_r}$. If $\sum_r\dim V^{\mathfrak t_r}=N$, the spaces $V^{\mathfrak t_r}$ are pairwise
orthogonal and $V=V^{\mathfrak t_1}\oplus\cdots\oplus V^{\mathfrak t_m}$.
\end{lemma}

\begin{proof}
The orthonormal bases of the $\mathfrak t_r$ together form an orthonormal basis of $\mathfrak k$, so
$\lambda\cdot1=\sum_r\Omega_{\mathfrak t_r}=\kappa\bigl(m\cdot1-\sum_rP_r\bigr)$. Hence
$\sum_rP_r=(m-\lambda/\kappa)\cdot1$. Taking traces and using the dimension hypothesis gives
$N=\sum_r\dim V^{\mathfrak t_r}=(m-\lambda/\kappa)N$, so $\sum_rP_r=1$ for $N>0$.
For $N=0$ there is nothing to prove.

For $x$ in the image of $P_r$, taking the inner product of $\sum_sP_sx=x$ with $x$ gives
$\sum_s\norm{P_sx}^2=\norm x^2$. The term $s=r$ accounts for the whole sum, so
$P_sx=0$ for $s\ne r$. The images are therefore pairwise orthogonal, and $\sum_rP_r=1$ shows that they span $V$.
\end{proof}

In their orthogonal-decomposition proof outside types $A$ and $C$, Thiel and Williams split the quadratic
Casimir for the normalized complex Killing form into Cartan contributions. Comparing traces gives the mean
squared weight length, counted with multiplicity~\cite[\S\S2, 6.1, pp.~2--3, 12--13]{ThielWilliams2018}.
Lemma~\ref{lem:casimir} uses the operators $\Omega_{\mathfrak t_r}$ to recover their kernels. For
$\mathfrak k=\mathfrak k_\KK$, the positive Casimir operator for the operator trace metric is scalar by the next lemma.

\leannote{route}{\leandecl{complex_scalar_commutant}, \leandecl{quaternionJordan_commuting_eq_smul_id}, \leandecl{albertJordan_commuting_eq_smul_id}, for every operator, symmetric or not; the Casimir: \leandecl{complex_full_casimir}, \leandecl{quaternionFullCasimir}, \leandecl{albertFullCasimir}: the commutant is computed on the diagonal with sign changes and permutations, instead of irreducibility and H\"ohn's invariant ring.}
\begin{lemma}\label{lem:7-invariant}
Every symmetric operator $S$ on $V$ commuting with $G_\KK$ is a multiple of the identity. In particular
$\Omega_{\mathfrak k_\KK}=(\dim\mathfrak k_\KK/N)\cdot1$.
\end{lemma}

\begin{proof}
For $\SU(3)$ and $\Sp(3)$, $V$ is irreducible: it is the adjoint representation of the simple algebra $\su(3)$,
respectively a real form of $\Lambda^2_0\CC^6$, the $14$-dimensional irreducible kernel of symplectic
contraction on $\Lambda^2\CC^6$~\cite[\S17.1 and \S17.2, Thm.~17.5]{FultonHarris1991}. The eigenspaces of $S$ are
invariant, so $S$ has a single eigenvalue. For $\Ffour$, $x\mapsto\ip{Sx}x$ is an invariant quadratic form,
and by the spectral theorem, as H\"ohn records in Lemma~5.1~\cite[pp.~20--21]{Hohn2026}, the $\Ffour$-invariant polynomials on $V$ are generated by
$\tr(x^2)$ and $\tr(x^3)$, so this form is a multiple of $\norm x^2$ and $S$ is scalar.

The group $G_\KK$ normalizes $\mathfrak k_\KK$ and preserves $\ip\cdot\cdot_{\mathfrak k}$, so it maps orthonormal
bases to orthonormal bases and commutes with $\Omega_{\mathfrak k_\KK}$. The scalar is fixed by
$\Tr_V\Omega_{\mathfrak k}=\sum_a\ip{X_a}{X_a}_{\mathfrak k}=\dim\mathfrak k$.
\end{proof}

\makeatletter\PFln@needspace{3.6in}\makeatother
\subsection{Zero weight planes and compact \texorpdfstring{$\spl(3)$}{sp(3)}}\label{sec:cartan-planes}

\leannote{route}{(a) \leandecl{complex_fixedSubalgebra_and_framePlane}, \leandecl{quaternion_fixedSubalgebra_and_framePlane}, \leandecl{albert_fixedSubalgebra_and_framePlane}, for every subspace; (b) \leandecl{conjugate_frameType_fixed}, for every orthogonal $g$; (c) \leandecl{complexOperatorCartan_conjugateStandard}, \leandecl{complexOperatorCartan_frameType}, \leandecl{quaternionicOperatorCartan_conjugateStandard}, \leandecl{quaternionicOperatorCartan_frameType}: the conjugacy to $\mathfrak t_0$ is proved by simultaneous diagonalization, instead of quoting Knapp.}
\begin{proposition}\label{prop:7-frames}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For every commutative subspace $\mathfrak t\subset\mathfrak k_\KK$, $\RR e\oplus V^{\mathfrak t}$ is a
  subalgebra of $J$; if $\dim V^{\mathfrak t}=2$, then $V^{\mathfrak t}$ is a plane (Definition~\ref{def:closed}),
  the plane of a Jordan frame.
\item If $\mathfrak t$ is of frame type and $g\in G_\KK$, then $g\mathfrak tg^{-1}$ is of frame type, with
  $V^{g\mathfrak tg^{-1}}=gV^{\mathfrak t}$.
\item For $\KK=\CC,\HH$, every Cartan subalgebra of $\mathfrak k_\KK$ is $g\mathfrak t_0g^{-1}$ with $g\in G_\KK$,
  where $\mathfrak t_0$ consists of the maps $[A,\cdot\,]$ with $a\in\RR^3$ and $A=i\operatorname{diag}(a)$,
  $\sum_sa_s=0$ (for $\CC$), or $A=\operatorname{diag}(a_1i,a_2i,a_3i)$ with $i$ a standard quaternion unit (for
  $\HH$); and every Cartan subalgebra is of frame type.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A derivation killing $x$ and $y$ kills $x\jb y$, and derivations kill $e$; so the common kernel in
$J$, which is $\RR e\oplus V^{\mathfrak t}$, is a subalgebra, and $V^{\mathfrak t}$ is closed under the traceless
product. A plane is a frame plane by Proposition~\ref{prop:frame}.

(b) Conjugation by $g$ preserves $\ip\cdot\cdot_{\mathfrak k}$, so $\Omega_{g\mathfrak tg^{-1}}=g\Omega_{\mathfrak
t}g^{-1}$, and $V^{g\mathfrak tg^{-1}}=gV^{\mathfrak t}$.

(c) The space $\mathfrak t_0$ is commutative of dimension $\ell=2,3$, the common dimension of all Cartan
subalgebras, so it is contained in a Cartan subalgebra and equals it. Any two Cartan subalgebras are conjugate
under $G_\KK$ (Section~\ref{sec:cartan-od}), and conjugation by $g$ carries $[A,\cdot\,]$ to $[gAg^*,\cdot\,]$.

By (b) it remains to show that $\mathfrak t_0$ is of frame type. For $\CC$, $[i\operatorname{diag}(a),\cdot\,]$
multiplies the entry in place $(s,t)$ by $i(a_s-a_t)$. For $\HH$, write an off-diagonal entry as $x=z+wj$ with
$z,w\in\RR+\RR i$; from $wji=-iwj$,
\[
  a_si\,x-x\,a_ti=(a_s-a_t)\,iz+(a_s+a_t)\,iw\,j .
\]
So $V^{\mathfrak t_0}=V_0$, the traceless real diagonal. For $s<t$, the nonzero weights of the
$\mathfrak t_0$-action are the functionals $\delta_a\mapsto\pm(a_s-a_t)$ and, for $\HH$, also
$\delta_a\mapsto\pm(a_s+a_t)$, where $\delta_a=[A,\cdot\,]$. Each of these weights has multiplicity one, so a pair $\pm\mu$ contributes
$2\mu(\delta_a)\mu(\delta_b)$ to $-\Tr_V(\delta_a\delta_b)$. Thus $\ip{\delta_a}{\delta_b}_{\mathfrak k}$ is
$2\sum_{s<t}(a_s-a_t)(b_s-b_t)=6\sum_sa_sb_s$ for $\CC$ and
$2\sum_{s<t}\bigl((a_s-a_t)(b_s-b_t)+(a_s+a_t)(b_s+b_t)\bigr)=8\sum_sa_sb_s$ for $\HH$.

\needspace{5\baselineskip}
In the norm dual to $\sum_sa_sb_s$ these weights have squared length $2$.
For $\CC$ the restriction to $\sum_s a_s=0$ leaves this unchanged, since $e_s-e_t$ already lies in that hyperplane.
Scaling a form divides squared dual lengths by the same factor, so each weight has squared length
$2/6=\tfrac13$, respectively $2/8=\tfrac14$, the value $\ell/(N-2)$ of Definition~\ref{def:7-od}(b).
\end{proof}

For $\KK=\OO$ the same holds, with a Cartan subalgebra of the Lie algebra of the pointwise stabilizer of the
diagonal Jordan frame, $\mathrm{Spin}(8)$, in place of the diagonal matrices.

\leannote{route}{\leandecl{compactF4Tori_frameType}, \leandecl{nativeAlbertCartan_frameType}: frame type is proved for one Cartan subalgebra, \leandecl{nativeGradedCartan_frameType}, and carried to every other one by a conjugacy proved in the development, instead of from the weights of $\mathrm{Spin}(8)$.}
\begin{proposition}\label{thm:f4-tori}
Every Cartan subalgebra of compact $\ffour$ is of frame type.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:7-frames}(b) and the conjugacy of Cartan subalgebras (Section~\ref{sec:cartan-od}) it
suffices to treat one Cartan subalgebra. The automorphisms fixing $E_{11},E_{22},E_{33}$ form
$\mathrm{Spin}(8)$~\cite[Thms.~1.16.2, 2.7.1]{Yokota2009Exceptional}. Its action on the three off-diagonal
octonion spaces is the sum of the vector representation and the two half-spin
representations~\cite[\S2.4 and \S3.4, Eq.~(7)]{Baez2001}. Its Lie algebra is a copy of
$\so(8)$~\cite[Prop.~2.3.7]{Yokota2009Exceptional}, of rank four by the standard rotation Cartan
subalgebra~\cite[\S3, p.~16]{Knapp1997Structure}, so a Cartan subalgebra $\mathfrak t$ of this $\so(8)$ is commutative of
dimension $4=\operatorname{rank}\ffour$ and is a Cartan subalgebra of $\ffour$. It kills the traceless real diagonal
$V_0$. In standard coordinates on $\mathfrak t$, with $\epsilon_s$ the coordinate functionals of its four rotation
blocks, the weights on the three entries are the eight weights $\pm\epsilon_s$
of the vector representation and the sixteen weights $\tfrac12(\pm\epsilon_1\pm\epsilon_2\pm\epsilon_3\pm\epsilon_4)$
of the half-spin representations, split between the two half-spin modules by parity of minus
signs~\cite[\S20.1, Prop.~20.15]{FultonHarris1991}, none zero, so $V^{\mathfrak t}=V_0$ is two-dimensional. The restriction of
$\ip\cdot\cdot_{\mathfrak k}$ to the simple algebra $\so(8)$ is invariant, hence a multiple of the standard form, for
which all $24$ weights have the same length. So $\Omega_{\mathfrak t}=\kappa(1-P_{\mathfrak t})$
(Section~\ref{sec:cartan-od}), and taking traces, $\Tr\Omega_{\mathfrak t}=\dim\mathfrak t=4$ equals $24\kappa$,
so $\kappa=\tfrac16$, the value in Definition~\ref{def:7-od}.
\end{proof}

\leannote{formal}{\leandecl{complex_operatorOD_fixedPlanes}, \leandecl{quaternion_frameTypeSplitting_fixedPlanes}, \leandecl{albert_frameTypeSplitting_fixedPlanes}; last sentence: \leandecl{complex_cartanOD_fixedPlanes}, \leandecl{quaternionicOperatorCartan_frameType}.}
\begin{theorem}\label{thm:cartan-planes}
Let $\mathfrak k_\KK=\mathfrak t_1\oplus\cdots\oplus\mathfrak t_m$ ($m=4,7,13$) be a splitting into pairwise
orthogonal commutative subspaces of frame type. Then the subspaces $U_r=V^{\mathfrak t_r}$ are pairwise orthogonal
planes, $V=U_1\oplus\cdots\oplus U_m$, and their Jordan frames are pairwise unbiased. For $\KK=\CC,\HH$,
that is for $\su(3)$ and $\spl(3)$, every orthogonal decomposition into Cartan subalgebras is such a splitting.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:7-invariant} makes $\Omega_{\mathfrak k}$ scalar, frame type gives
$\Omega_{\mathfrak t_r}=\kappa(1-P_r)$ with one $\kappa$, and $\sum_r\dim U_r=2m=N$. Lemma~\ref{lem:casimir} gives
the orthogonal splitting, Proposition~\ref{prop:7-frames}(a) makes each $U_r$ a plane, and orthogonal frame
planes belong to unbiased frames by Proposition~\ref{prop:frame}. The last sentence is
Proposition~\ref{prop:7-frames}(c).
\end{proof}

For $\su(3)$, under the commutator realization, multiplying the matrices that represent $\mathfrak t_r$ by
$i$ gives $U_r$, so the theorem restates the decomposition. It has content for $\spl(3)$ and $\ffour$, where $V$ is not the adjoint representation. For $\ffour$ too every orthogonal decomposition into Cartan subalgebras is such a splitting, by Proposition~\ref{thm:f4-tori}; this is Corollary~6.1 of the companion. The theorem needs the
summands to fill $\mathfrak k_\KK$, which enters through $\sum_r\dim U_r=N$: two orthogonal Cartan subalgebras can
fix the same plane. In the example below, conjugation rotates the imaginary unit from $i$ to $j$ while fixing the real diagonal pointwise.

\begin{example}\label{ex:7-same-plane}
In $\spl(3)$ let $\mathfrak t_u$ consist of the maps $[A,\cdot\,]$ with $A=\operatorname{diag}(a_1u,a_2u,a_3u)$,
$a\in\RR^3$, for $u=i$ and $u=j$. Each is a Cartan subalgebra, conjugate to $\mathfrak t_i$ by
$\operatorname{diag}(q,q,q)$ for a unit quaternion $q$ with $qiq^{-1}=j$. They are orthogonal: on each off-diagonal entry the two act by
$x\mapsto a_six-xa_ti$ and $x\mapsto b_sjx-xb_tj$, and the composites $x\mapsto ijx$, $ixj$, $jxi$, $xji$ have
trace $0$ on $\HH$, since the real trace of $x\mapsto pxq$ is $4\re(p)\re(q)$ for $p,q\in\HH$ and $\re(ij)=0$. An
off-diagonal entry $x$ fixed by $\mathfrak t_u$ satisfies $a_sux-xa_tu=0$ for all $a$; taking $a_s=1$ and $a_t=0$ gives
$ux=0$, so $x=0$. Hence both fix the same plane $V_0$.
\end{example}

\leannote{formal}{\leandecl{no_compactSp3_cartanOD}; second sentence: \leandecl{no_sp6C_OD_permuted_by_compactConjugation}.}
\begin{corollary}\label{cor:sp3}
Compact $\spl(3)$ \textup{(}type $C_3$, dimension $21$\textup{)} has no orthogonal decomposition into Cartan
subalgebras. Equivalently, no orthogonal decomposition of $\spl_6(\CC)$ \textup{(}type $C_3$\textup{)} into Cartan
subalgebras has its set of seven summands preserved by a compact conjugation.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:cartan-planes} an orthogonal decomposition of $\spl(3)$ into Cartan subalgebras would split
$\Hz\HH$ into seven pairwise orthogonal planes, which Corollary~\ref{cor:no-seven} excludes.

The complexification of $\spl(3)$ is $\spl_6(\CC)$.
By Lemma~\ref{lem:7-complex}, an orthogonal decomposition of $\spl(3)$ into Cartan subalgebras would complexify to one with each summand stable under
the corresponding compact conjugation. In the other direction, if a compact conjugation preserves the set of
summands of a complex orthogonal decomposition into Cartan subalgebras, the lemma gives such a decomposition
of its fixed real form. This real form is conjugate to $\spl(3)$ by an inner
automorphism~\cite[Cor.~(c) to Thm.~4.2, p.~21]{Knapp1997Structure}, which preserves the Killing form and Cartan
subalgebras and so carries the decomposition to $\spl(3)$.
\end{proof}

Kostrikin, Kostrikin and Ufnarovskii conjectured that the complex simple Lie algebra of type $C_n$ has an
orthogonal decomposition into Cartan subalgebras exactly when $n$ is a power of two~\cite[\S1, Thm.~1 and
Hypothesis~1, p.~526]{KKU1981}\,\cite[Conj.~2.1.1, p.~56]{KostrikinTiep1994}.
Kantor records this conjecture and lists types $A_5$ and $C_3$ as open~\cite[p.~2]{KantorNote}. For complex $C_3$, Torstensson excluded decompositions containing the standard diagonal Cartan subalgebra and
admitting a basis of invertible diagonal-times-permutation matrices in each summand~\cite[\S3 and final theorem]{Torstensson2000}. Tiep excluded decompositions whose group of Lie algebra automorphisms preserving the set
of summands acts irreducibly on the complex Lie algebra~\cite[English transl., Main theorem, p.~258, and \S6, p.~271]{Tiep1989}\,\cite[Thm.~4.5.1, p.~125]{KostrikinTiep1994}. Corollary~\ref{cor:sp3} excludes decompositions of
complex $C_3$ whose set of summands is stable under a compact conjugation. The argument leaves the general complex case undecided. Kramer asks which compact semisimple Lie algebras are orthogonal sums of
Cartan subalgebras~\cite[arXiv version~3, Problem~10]{Kramer2023}. Corollary~\ref{cor:sp3} answers this for
compact $\spl(3)$.
 \appendix
\section{Cartan's normal form at an idempotent}\label{app:peirce}

This appendix shows that the orthogonal multiplication of Section~\ref{sec:peirce} determines the cubic, and
computes it for Cartan's cubics; the proof of Theorem~\ref{thm:2b-general} uses both lemmas. Cartan gives the
trilinear term and the resulting cubic~\cite[p.~341, Eqs.~(16)--(17)]{Cartan1939Isoparametric}. Tkachev derives
the corresponding quadratic-form identities~\cite[\S3, Eqs.~(17)--(19)]{Tkachev2010Eiconal}. Throughout, $W$ is eikonal
with constant $1$, and unit idempotents are those of the cubic product of $W$. Recall from Lemma~\ref{lem:2b-peirce} that $\Vm$ and $\Vh$ are the eigenspaces of $L_a x=a\jp x$ for $-1$ and $1/2$.

\leannote{details}{\leandecl{roundSlot_normalForm}.}
\begin{lemma}[Normal form at an idempotent]\label{lem:2b-normal}
Let $a$ be a unit idempotent, $b\in\Vm$ a unit vector, and $S_1,S_2,S_3$, $\phi$ as in
Lemma~\ref{lem:2b-slots}. For $x=\alpha a+\beta b+u+y_2+y_3$ with $u\in S_1$, $y_2\in S_2$, $y_3\in S_3$,
\begin{equation}\label{eq:2b-normal}
  W(x)=\alpha^3-3\alpha\bigl(\beta^2+\norm u^2\bigr)+\tfrac32\alpha\bigl(\norm{y_2}^2+\norm{y_3}^2\bigr)
  +\tfrac{3\sqrt3}2\beta\bigl(\norm{y_3}^2-\norm{y_2}^2\bigr)+3\sqrt3\,\ip{\phi(u,y_2)}{y_3}.
\end{equation}
\end{lemma}

\begin{proof}
Write $x=\alpha a+v+y$ with $v=\beta b+u\in\Vm$ and $y=y_2+y_3\in\Vh$. The terms with $a$ are
$\alpha^3+3\alpha\ip{L_a(v+y)}{v+y}$. By Lemma~\ref{lem:2b-peirce}(ii), a nonzero term in the
remaining expansion needs one factor from $\Vm$ and two from $\Vh$, leaving only $3\,d(v,y,y)$.
By Lemma~\ref{lem:2b-slots}(ii)--(iii),
$d(b,y,y)=\ip{L_by}y=\tfrac{\sqrt3}2(\norm{y_3}^2-\norm{y_2}^2)$.
Since $L_u$ maps each of the orthogonal spaces $S_2,S_3$ into the other, the diagonal pairings vanish. Thus
$d(u,y,y)=2\,d(u,y_2,y_3)=\sqrt3\,\ip{\phi(u,y_2)}{y_3}$, since $\phi(u,y_2)=\tfrac2{\sqrt3}\,u\jp y_2$.
\end{proof}

The models are Cartan's cubics in the normalization $c=1$. On $V_\KK=\Hz\KK$ with the trace form $\ip XY=\tr(X\jb Y)$ put
$d_\KK(X,Y,Z)=\sqrt6\,\tr\bigl((X\jb Y)\jb Z\bigr)$ and $W_\KK(X)=\sqrt6\,\tr X^3$, eikonal with constant $1$
by Example~\ref{ex:2-cartan}. As before Theorem~\ref{thm:2b-general}, write
$\iota_{ij}(p)=(pE_{ij}+\bar pE_{ji})/\sqrt2$ for $i<j$. The cubic
product of $d_\KK$ is $\sqrt6\,X\jp Y$, with $X\jp Y$ the traceless part of the Jordan product; in this
appendix $L_X$, unit idempotents, joint eigenspaces and $\phi_\KK$ in $V_\KK$ refer to this product. Thus
$a'=(3E_{11}-e)/\sqrt6$ below is a rescaled, centered Jordan idempotent, not a Jordan idempotent.

\leannote{details}{\leandecl{realCartan_modelAtDiagonal}, \leandecl{complexCartan_modelAtDiagonal}, \leandecl{quaternionCartan_modelAtDiagonal}, \leandecl{nativeCartan_modelAtDiagonal}.}
\begin{lemma}[The models]\label{lem:2b-model}
In $V_\KK$ the matrix $a'=\tfrac1{\sqrt6}\operatorname{diag}(2,-1,-1)$ is a unit idempotent of the cubic
product $\sqrt6\,X\jp Y$ of $d_\KK$ and
$b'=\tfrac1{\sqrt2}\operatorname{diag}(0,1,-1)$ a unit vector of $\Vm$. Their joint eigenspaces are
$S'_1=\iota_{23}(\KK)$, $S'_2=\iota_{13}(\KK)$, $S'_3=\iota_{12}(\KK)$, and their orthogonal multiplication is
\[
  \phi_\KK\bigl(\iota_{23}(p),\iota_{13}(q)\bigr)=\iota_{12}(q\bar p).
\]
So $W_\KK$ is given by~\eqref{eq:2b-normal} with $\phi_\KK$.
\end{lemma}

\begin{proof}
For a real diagonal $D$ and $Z$ supported at $(i,j)$ and $(j,i)$, $D\jb Z=\tfrac12(D_i+D_j)Z$; with the factor
$\sqrt6$ of $d_\KK$ this gives the eigenvalues of $L_{a'}$ and $L_{b'}$ in Lemma~\ref{lem:2b-slots}(ii) on the
three positions, and $\sqrt6\,a'\jp a'=a'$, $\sqrt6\,a'\jp b'=-b'$ are diagonal computations. For
$u=\iota_{23}(p)$ and $y=\iota_{13}(q)$, the $(1,2)$ entry of $u\jb y$ comes from $y_{13}u_{32}/2=q\bar p/4$. Hence
$u\jb y=\tfrac{\sqrt2}4\,\iota_{12}(q\bar p)$, which is traceless, so $\tfrac2{\sqrt3}\sqrt6\,u\jp y=\iota_{12}(q\bar p)$.
Only products of two entries occur, so no associativity of $\KK$ is used. Lemma~\ref{lem:2b-normal} applies.
\end{proof}

Cartan gives the corresponding form of his cubics in his Eq.~(17)~\cite[p.~341]{Cartan1939Isoparametric}.
Albert gives the corresponding identity, unscaled, for the off-diagonal entries of the real octonionic
model~\cite[p.~373, Eq.~(3)]{Albert1950}.
 \section{Formalization}\label{app:formalization}

The accompanying Lean~4 development (\leanrepo; Palomar registry entry PALOMAR-2026-11-27-000073) proves every numbered theorem, proposition, lemma and corollary
of this paper; examples and remarks are outside this claim. Each proof is checked by the Lean kernel and depends
only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The development is built
with Lean~\cite{deMouraUllrich2021} version 4.36.0 on Mathlib~\cite{Mathlib2020} at commit \texttt{fc4f59e},
unmodified. A margin note identifies the Lean declarations for the adjacent statement by the last components of their names
(\texttt{round} and \texttt{radial} mean eikonal). The repository's file \texttt{docs/PAPER-COVERAGE.tsv}
gives the full names and lists each statement with its number in this paper, in the companion and in version~2.

A note begins with \emph{Formalized}, with \emph{Formalized, different route} where the formal proof departs from the printed one, or with \emph{Formalized, details in Lean} where the printed proof summarizes computations that the formal proof carries out (in the companion also \emph{Formalized, stronger}, where the formal statement assumes less). It identifies any restriction of the setting.
The notes beside the three quoted theorems say what the development proves of them.
The development also proves the statements of the companion.
For thirteen selected results across the two papers the notes point to the self-contained statements in
\texttt{CartanCubicPlanes.Challenge}, which imports only Mathlib modules. The development proves those
statements exactly as given there.

The development builds on code from the package on sequential ideal measurements~\cite{MacGregor2026sequential,MacGregor2026sequentiallean} (which adapts the
octonions and Albert algebra of~\cite{MacGregor2026recognition} and the composition-algebra library of
Ehrlich~\cite{Ehrlich2026composition}), from the formalizations of split Albert frame
triples~\cite{MacGregor2026split} and of the tight $39$-point code~\cite{MacGregor2026tight,MacGregor2026tightlean},
from earlier unpublished developments of the author, and from the TauCeti library~\cite{TauCeti2026}; the repository's
file \texttt{THIRD\_PARTY\_NOTICES.md} gives the license and source of each borrowed file.

\Needspace{9\baselineskip}

\Needspace{10\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{4}{24 December 2026} The discussion of Theorem~B distinguishes the bound of five proved here from the later sharp bound of four. Section~\ref{sec:4-consequences} compares the two preprints on bases in $\CC^6$.
Section~\ref{sec:thirteen} derives~\eqref{eq:W13} by relabelling and rescaling Burichenko's model of the Dickson form on the real subspace described by Kostrikin and Tiep.
Lemma~\ref{lem:5-tits} credits Griess for the product and cites Elduque's formula in a basis attributed by Elduque to Racine.
The note to Proposition~\ref{prop:5-cubic} specifies both conditions on the generators, $u^2=\sigma u$ and $u\jb\sigma u=e$.

\PFversion{3}{29 November 2026} Divided version~2 into this paper and a companion.
Theorem~A(i) became Theorem~A here and A(ii) became Theorem~C there.
Lemma~\ref{lem:5-tits} and Proposition~\ref{prop:5-cubic} retain the parts used for
Theorem~A. The companion gives the full statements as Lemma~3.4 and Proposition~3.5
and includes the other results omitted here.
\par
Corrected two products in the proof of Lemma~7.5 of version~2
(Lemma~\ref{lem:5-tits} here). For $(n,n')=(0,2)$, the component printed as $D_wD_v$
is $c_2=\tfrac12(\tr D_v)D_w-\tfrac12D_wD_v$. This gives $D_w$ for $v=0$ and
$-\tfrac12\omega^{-[v,w]}D_{v+w}$ otherwise. For $(n,n')=(1,2)$ and $w=-v$,
the component $c_0$ is the matrix $I_3$ where the proof gave the unit $e$.
The product formula in the statement, including its exponent, is unchanged.
Rewrote the proofs of Lemmas~\ref{lem:4-normal} and~\ref{lem:4-share},
moved the list of quoted results from Appendix~C to Section~\ref{sec:intro},
revised the references and renumbered the statements.

\PFversion{2}{27 November 2026} The main conclusions are unchanged. In
Proposition~\ref{prop:5-cubic}, the phase $\varphi_{ghk}=[v,w](n'-n)$ uses the
representatives $u_g=\iota_n(D_v)$ of Lemma~\ref{lem:5-tits}, left unspecified in
version~1. At $c=1$, the sum of squared coefficient moduli gives nine times the
share before the factor $-3$ is removed and the share after it is removed
(Lemma~\ref{lem:3-share}(ii)).
\par
The equations of motion require initial velocity in the closed subspace
(Section~3 of version~2). Cartan's isoparametric description and the proof at
an idempotent require $N\ge3$ (Sections~\ref{sec:round} and~\ref{sec:octets}).
Changing unit representatives conjugates the quaternionic cyclic product and
preserves its real part (Section~\ref{sec:sum-rule}). Corollary~\ref{cor:five}
bounds the size of a maximal set by five. Problem~6.3 of Chterental and
{\DJ}okovi\'c asks for all maximal sets.
\par
Two corrections to version~1 now appear in the companion. After Proposition~3.5,
the gradient of $W$ changed from $3\,x\jp x$ to $3\sqrt6\,x\jp x$. In Appendix~A.3,
the limit of $\kappa$ changed from $C$ to $\operatorname{sgn}(g(0))C$ for
$\varepsilon>0$, $g(0)\ne0$ and $t(0)>0$. Definition~11.4 of version~2 changed
the pencil from the family $d_t$ to the span of $\Dc$ and $\Mc$, with normalized
members $d_t$. Pages~102--103 of that version list the added hypotheses,
definitions and changes to proofs, attributions and references.

\PFversion{1}{27 November 2026} First public version.
\par\endgroup
\end{document}